\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5b9aebd14e4f9758ddbbbb0f36536bb17b9e54882b50c2354c091011ef57ffe5}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fro}[1]{\lVert #1\rVert^2}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\range}{range}
\DeclareMathOperator{\ncrk}{ncrk}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\chr}{char}
\DeclareMathOperator{\MulChar}{MulChar}

\newcommand{\pair}[2]{\langle #1\mid #2\rangle}
\newcommand{\chn}[1]{\lVert #1\rVert^2}
\newcommand{\qf}[1]{\mathcal E(#1)}
\newcommand{\blocks}[1]{B_{#1}}
\newcommand{\pmap}[1]{c_{#1}}
\newcommand{\smap}[1]{\sigma_{#1}}
\newcommand{\drep}[2]{D_{#1,#2}}
\newcommand{\crep}[1]{\rho_{#1}}
\newcommand{\msc}[2]{#1_{#2}}
\newcommand{\tw}[1]{\mathcal T_{#1}}
\newcommand{\scl}[1]{\mathcal D_{#1}}
\newcommand{\cmat}{E}
\newcommand{\blk}[2]{#1\otimes\id_{#2}}
\newcommand{\gs}[2]{G(#1,#2)}

\newcommand{\Tc}[1]{T_{#1}}
\newcommand{\hs}[3]{f_{#1,#2,#3}}
\newcommand{\cpart}[2]{\mathrm P_{#1}(#2)}
\newcommand{\cs}[1]{\widehat{#1}}
\newcommand{\cchar}[1]{C_{#1}}
\newcommand{\fib}[1]{Z_{#1}}
\newcommand{\gr}[1]{\Gamma(#1)}
\newcommand{\gfam}[1]{\Gamma_{#1}}
\newcommand{\sgr}[2]{S_{#1,#2}}

\title{Rank uncertainty principles for finite group actions and families of linear maps}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rank uncertainty principles for finite group actions}

\hypersetup{
  pdftitle={Rank uncertainty principles for finite group actions and families of linear maps},
  pdfauthor={Yifeng Li},
  pdfsubject={For a finite family of linear maps M\_i between finite-dimensional vector spaces over a field K, with noncommutative rank nu and rank sum S, and pairwise distinct homomorphisms chi\_i of a finite group G into the multiplicative group of K, S sum\_g rk(sum\_i chi\_i(g) M\_i) >= |G| nu\textasciicircum 2, with equality for identity maps and suitable characters of a group of order m whenever K contains a primitive m-th root of unity; a bound for the average dimension of gA cap H under a possibly reducible linear action; an uncertainty inequality for combinations with Gauss sums as coefficients; a half-rank bound for complex Heisenberg convolution operators with nonzero central shifts and arbitrary matrix coefficients on the two axes; a lower bound for the expected rank under bounded, weakly correlated complex random coefficients},
  pdfkeywords={uncertainty principle, noncommutative rank, matrix spaces, group representations, orbit intersections, Gauss sums, Heisenberg group, operator scaling, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $M_i\colon X\to Y$ ($i\in\iota$) be a finite family of linear maps between finite-dimensional
vector spaces over a field $K$, let $\nu$ be its noncommutative rank and put $S=\sum_i\rk M_i$. For a
finite group $G$ and pairwise distinct homomorphisms $\chi_i\colon G\to K^\times$ we prove the
inequality
\[
S\sum_{g\in G}\rk\Bigl(\sum_i\chi_i(g)M_i\Bigr)\ge\card G\,\nu^2,
\]
which is sharp: equality holds for identity maps and suitable characters of a group of order $m$
whenever $K$ contains a primitive $m$-th root of unity. The proof uses a bound for the average
dimension of $gA\cap H$ over $g\in G$ for two subspaces $A,H$ of a space on which $G$ acts linearly,
possibly reducibly. Related filtration arguments give an uncertainty inequality for combinations
with Gauss sums as coefficients and a half-rank bound for complex convolution operators on the
Heisenberg group over a finite field whose kernels consist of nonzero central shifts with diagonal
$b\times b$ coefficients and arbitrary $b\times b$ matrix coefficients on the two coordinate axes.
Over the complex numbers, a separate operator scaling argument gives a lower bound for the expected
rank under bounded, weakly correlated random coefficients. The results are formalised in Lean~4.
\end{abstract}

\keywords{uncertainty principle, noncommutative rank, matrix spaces, group representations, orbit
intersections, Gauss sums, Heisenberg group, operator scaling, formal verification}

\section{Introduction}\label{sec:intro}

\subsection{Uncertainty principles and the noncommutative rank}\label{sec:intro-context}

For a finite abelian group $G$ and a nonzero function $f\colon G\to\C$, the uncertainty principle
of Donoho and Stark \cite{DonohoStark1989}, as Wigderson and Wigderson state and attribute it, is the
inequality $\card{\supp f}\,\card{\supp\hat f}\ge\card G$ \cite[Theorem~3.1,
p.~11]{WigdersonWigderson2021}. Meshulam proves that $\card{\supp f}\,\mu(f)\ge\card G$ for every
finite group $G$ and every nonzero $f\colon G\to\C$ \cite[Theorem~1(a), p.~402]{Meshulam1992}, where
$\mu(f)=\sum_i\dim V_i\cdot\rk\hat f(\rho_i)$, the sum running over the irreducible representations
$\rho_i$ of $G$ on spaces $V_i$, and he shows that $\mu(f)$ is the rank of the operator $T_f$ of
multiplication by $\sum_xf(x)x$ on the group algebra $\C[G]$ \cite[Proposition~1,
p.~401]{Meshulam1992}. Goldstein, Guralnick and Isaacs prove that $\card{\supp v}\dim\langle v\rangle\ge\card\Omega$ for every finite
transitive $G$-set $\Omega$, every field $K$ and every nonzero $v$ in the permutation module $K[\Omega]$, where
$\langle v\rangle$ is the submodule generated by $v$ \cite[Theorem~B, p.~3]{GoldsteinGuralnickIsaacs2005}.
Borello, Willems and Zini prove $\card{\supp f}\cdot\rk_KT_f\ge\card G$ for
every field $K$, every finite group $G$ and nonzero $f$ in the group algebra $KG$, with
$T_f\colon v\mapsto fv$ \cite[Theorem~2.4, p.~5]{BorelloWillemsZini2022}. In each of these
inequalities the coefficients $f(x)$ are scalars.

This paper proves inequalities of the same shape in which the coefficients are linear maps
$M_i\colon X\to Y$ between finite-dimensional vector spaces over a field $K$, with the noncommutative
rank
\[
\nu(M)=\min_{U\le X}\Bigl(\dim X-\dim U+\dim\sum_iM_i(U)\Bigr)
\]
of \cref{def:ncrank} and the sum $S(M)=\sum_i\rk M_i$. In the map-valued inequality the sum of the
coefficient ranks replaces the support size, while the square of the noncommutative rank measures the
effective dimension of the family. Fortin and Reutenauer prove that a linear matrix of size
$n\times p$ has rank at most $r<\min(n,p)$ in the free field, which equals its inner rank, if and only
if it is $r$-decomposable, that is, after multiplication by invertible matrices on both sides it has
a zero block of size $(n-i)\times(p-j)$ with $i+j=r$ \cite[Theorem~1, p.~4]{FortinReutenauer2004};
\cref{def:ncrank} takes the minimum over $U$ above as the definition. For scalar coefficients,
$X=Y=K$ and $M_i=a_i\cdot\id$, \cref{thm:characters,thm:gauss} below become inequalities of the scalar shape
(\cref{sec:characters-special} and \cref{cor:scalar-gauss}).

Operator scaling relates the noncommutative rank to analysis. Gurvits' theorem, as Franks, Soma and
Goemans state it, says that for square matrices $A_1,\dots,A_p\in\C^{n\times n}$ the following are
equivalent: the noncommutative rank of their span is $n$; the completely positive map
$X\mapsto\sum_iA_iXA_i^*$ has an $\varepsilon$-doubly stochastic scaling for every $\varepsilon>0$; and its
capacity, defined with logarithms, is greater than $-\infty$ \cite[Theorem~2.3 and (2.5),
pp.~9--10]{FranksSomaGoemans2023}, \cite{Gurvits2004}. For scalar matrices, Barak, Dvir, Wigderson and
Yehudayoff prove that a Hermitian $n\times n$ matrix $A$ with $a_{ii}\ge L$ for every $i$ and
$\abs{a_{ij}}\le\ell$ for $i\ne j$, where $0<\ell<L$ are integers, has
$\rk A\ge n/(1+n(\ell/L)^2)\ge n-(n\ell/L)^2$, by the inequality $(\tr A)^2\le\rk A\cdot\fro A$
\cite[Lemma~3.8, p.~10]{BarakDvirWigdersonYehudayoff2011}, and they combine it with the scaling of
matrices to bound the rank of design matrices. Dvir, Garg, Oliveira and Solymosi extend this to
matrices whose entries are $r\times c$ blocks: if each row has at most $q$ nonzero blocks, the blocks
of each column form a well-spread family of $k$ matrices and two columns share at most $t$ nonzero
positions, the rank is at least $cn-cn/(1+kr/(ct(q-1)))$; the proof scales block matrices
\cite[Definitions~1.1 and~1.2 and Theorem~1.4, pp.~2--3]{DvirGargOliveiraSolymosi2018}.

The third ingredient concerns averages of intersections of subspaces under a group action. Jezernik
and \v{S}penko prove that for an irreducible unitary representation $\rho$ of a compact group $\mathcal K$ on
$V=\C^N$ and subspaces $U,W\le V$ there is $g\in\mathcal K$ with $\dim(W\cap\rho(g)U)\le\dim U\dim W/N$
\cite[Theorem~2.2, p.~7]{JezernikSpenko2026}; their proof computes the integral over $\mathcal K$ of
$\tr(P_W\rho(g)P_U\rho(g)^{-1})$, where $P_U,P_W$ are the orthogonal projections, as $\dim U\dim W/N$, and
bounds $\dim(W\cap\rho(g)U)$ by this trace \cite[Lemma~2.1, p.~6, and p.~7]{JezernikSpenko2026}.
Vrana and Zuiddam prove that for a finite group $G$ acting irreducibly on a nonzero vector space $V$
over an arbitrary field and subspaces $U,W\le V$,
\[
\frac1{\card G}\sum_{g\in G}\dim(U\cap gW)\le\frac{\dim W}{\dim V}\dim U
\]
\cite[Lemma~1.4, p.~10, and Lemma~3.6, pp.~23--24]{VranaZuiddam2026}. Their proof shows that the
function $X\mapsto\dim V\sum_g\dim(X\cap gW)-\card G\dim W\dim X$ on subspaces is supermodular and
$G$-invariant and vanishes at $0$ and $V$, that its largest maximiser is therefore invariant, and
concludes by irreducibility \cite[p.~24]{VranaZuiddam2026}.

Finally, Tyagi proves that a nonzero space $V$ of real or
complex $m\times n$ matrices of dimension $s$ satisfies $\ncrk(V)\le(2s/(s+1))\rk(V)$, and that for
every odd $s$ some space of dimension $s$ attains equality \cite[Theorem~1.1, p.~2]{Tyagi2026}, and extends the inequality to every field of
characteristic zero \cite[Corollary~3.7, p.~14]{Tyagi2026}; the method combines operator scaling
with a comparison of fourth moments.

\subsection{Main results}\label{sec:intro-results}

The first theorem is an uncertainty principle for a family of linear maps and pairwise distinct
characters of a finite group, over every field, together with the statement that its constant is
attained.

\begin{theorem}\label{thm:characters}
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a field, $X$ and $Y$ finite-dimensional vector spaces over $K$, $G$ a finite group,
  $\iota$ a finite type, $\chi=(\chi_i)_{i\in\iota}$ an injective family of group homomorphisms
  $\chi_i\colon G\to K^\times$ and $M=(M_i)_{i\in\iota}$ a family of linear maps $M_i\colon X\to Y$.
  Then, in $\N$,
  \[
  \card G\,\nu(M)^2\le\Bigl(\sum_{i\in\iota}\rk M_i\Bigr)\sum_{t\in G}\rk\Bigl(\sum_{i\in\iota}\chi_i(t)M_i\Bigr).
  \]
\item Let $K$ be a field, $m,r\in\N$ with $m>0$ and $\zeta\in K$ a primitive $m$-th root of unity. There
  are a finite group $G$ with $\card G=m$ and an injective family $\chi\colon\nset m\to\Hom(G,K^\times)$
  of group homomorphisms such that every family $M\colon\nset m\to\End(K^r)$ with $M_i=\id$ for every
  $i$ satisfies $\nu(M)=r$ and
  \[
  \card G\,\nu(M)^2=\Bigl(\sum_{i\in\nset m}\rk M_i\Bigr)\sum_{t\in G}\rk\Bigl(\sum_{i\in\nset m}\chi_i(t)M_i\Bigr).
  \]
\end{enumerate}
\end{theorem}

The proof of part~(b) takes for $G$ the group $\mu_m(K)$ of $m$-th roots of unity in $K$ with the
characters $t\mapsto t^j$. \Cref{sec:characters-special} states part~(a) for this group and, for
$X=Y=K$ and every finite group $G$, the inequality
$\card G\le\card{\{i:a_i\ne0\}}\cdot\card{\{t\in G:\sum_i\chi_i(t)a_i\ne0\}}$ for every nonzero
$a\in K^\iota$; for the additive group of a finite field part~(a) gives an inequality for matrix
convolution operators (\cref{cor:additive-convolution}).

The second theorem replaces the characters by random coefficients whose second moments are close to
$1$ and whose correlations are small.

\begin{theorem}\label{thm:incoherent}
Let $k,l,m\in\N$, let $M=(M_i)_{i\in\nset m}$ be complex matrices $M_i\in\C^{l\times k}$, $\nu=\nu(M)$ and
$S=\sum_i\rk M_i$. Let $(\Omega,P)$ be a probability space, $d_i\colon\Omega\to\C$ ($i\in\nset m$)
measurable functions and $\eta,\mu\in\R$ with $\mu\ge0$, such that $\abs{d_i(\omega)}\le1$ for all $i$
and $\omega$, $\E\abs{d_i}^2\ge1-\eta$ for every $i$, and $\abs{\E d_i\overline{d_j}}\le\mu$ for all
$i\ne j$. Then
\[
\frac{(1-\eta)\nu^2}S-\mu\nu\le\E\rk\Bigl(\sum_{i\in\nset m}d_iM_i\Bigr),
\]
where $x/0=0$.
\end{theorem}

\Cref{cor:random-signs} states the cases of a choice of signs and of independent uniform phases, where the
bound becomes $\nu^2/S$.

The mechanism behind \cref{thm:characters} is an inequality for the average dimension of the
intersections $gA\cap H$ when a finite group acts linearly, possibly reducibly, on a vector space.

\begin{theorem}\label{thm:orbit}
Let $K$ be a field, $V$ a finite-dimensional vector space over $K$, $G$ a finite group, $\rho$ a
representation of $G$ on $V$ and $A,H\le V$. Write
\[
\alpha=\frac1{\card G}\sum_{g\in G}\dim(gA\cap H)\in\R .
\]
\begin{enumerate}[label=(\alph*)]
\item If $\delta\in\R$ and $\dim(A\cap P)+\dim(H\cap P)-\dim P\le\delta$ for every invariant subspace
  $P\le V$, then $\alpha\le\dim A-(\dim A)^2/\dim V+\delta$.
\item If $gA\cap H=0$ for some $g\in G$, then $\alpha\le\dim A-(\dim A)^2/\dim V$.
\item If $s\in\R$ and $\dim(A\cap P)\le s\dim P$ for every invariant subspace $P\le V$, then
  $\alpha\le s\dim H$.
\end{enumerate}
Here $x/0=0$.
\end{theorem}

The rank bound for Gauss circulants applies the same machinery to the combinations of a family
indexed by the multiplicative characters of a finite field, with Gauss sums as coefficients.

\begin{theorem}\label{thm:gauss}
Let $F$ be a finite field with $q$ elements and $K$ a field such that $\card{\MulChar(F,K)}=q\tm1$, let
$\psi\colon F\to K$ be an additive character with $\psi\ne1$, let $X$ and $Y$ be finite-dimensional
vector spaces over $K$ and $M=(M_\gamma)_{\gamma\in\MulChar(F,K)}$ a family of linear maps
$M_\gamma\colon X\to Y$. Then, in $\R$,
\[
(q-1)^2\,\nu(M)^2\le q\Bigl(\sum_\gamma\rk M_\gamma\Bigr)\sum_t\rk\Bigl(\sum_\gamma\gs{t\gamma}\psi M_\gamma\Bigr),
\]
where $t$ and $\gamma$ run over $\MulChar(F,K)$.
\end{theorem}

The proof of \cref{thm:gauss} is in \cref{sec:gauss}. Over $\C$, \cref{cor:gauss-complex} derives the
inequality also from \cref{thm:incoherent}, with the normalised Gauss sums as random coefficients on
the group of multiplicative characters. For complex matrices, Wigderson and Wigderson prove that
$\card{\supp v}\,\card{\supp Av}\ge k$ for every nonzero $v\in\C^n$ when every entry of
$A\in\C^{m\times n}$ has absolute value at most $1$ and $\nrm{A^*Av}_\infty\ge k\nrm v_\infty$ for all $v$
\cite[Definition~2.2, p.~8, and Theorem~3.2, p.~11]{WigdersonWigderson2021}.

The last main theorem concerns convolution matrices on the Heisenberg group $F^3$ over a finite
field (\cref{def:heisenberg}) whose kernel is supported on the centre and the two axes.

\begin{theorem}\label{thm:diagonal}
Let $F$ be a finite field with $q$ elements.
\begin{enumerate}[label=(\alph*)]
\item For every $b\in\N$, every $c\colon\nset b\to F$ with $c_i\ne0$ for every $i$ and all
  $A,B\colon F\to\C^{b\times b}$,
  \[
  q^3b\le2\rk\Tc{\hs cAB}.
  \]
\item Let $\chr F=2$ and $c\in F$ with $c\ne0$. For $b=1$, $c_0=c$, $A^0_x=-\ind{x=0}\in\C^{1\times1}$
  ($x\in F$) and $B=0$,
  \[
  2\rk\Tc{\hs c{A^0}0}=q^3.
  \]
\end{enumerate}
\end{theorem}

In part~(b) the kernel is $\delta_{(0,0,c)}-\delta_{(0,0,0)}$. The proof of part~(a) works over every
field $K$ with an additive character $\psi\colon F\to K$ such that $\psi\ne1$ and $(q:K)\ne0$
(\cref{thm:diagonal-field}), through an exact formula for $\rk\Tc{\hs cAB}$ (\cref{thm:rank-formula}).
From \cref{thm:diagonal-field} we obtain the bound $q^3b\le2\rk\Tc{\hs cAB}$ for every field $K$ whose
characteristic differs from that of $F$ (\cref{cor:half-any-characteristic}). The constant of part~(a) is
optimal for every $F$ (\cref{cor:half-optimal}), and for $\chr F=2$ the kernel of part~(b) gives the same rank over
every field (\cref{prop:central-kernels}).

\subsection{Relation to earlier work}\label{sec:intro-earlier}

\Cref{thm:characters} has the shape of the inequalities of Donoho and Stark, Meshulam, and Borello,
Willems and Zini recalled in \cref{sec:intro-context}, and its scalar case
(\cref{sec:characters-special}) is an inequality over every field of that shape. Those inequalities
have a scalar function as input; in \cref{thm:characters} the input is a family of linear maps. The
theorem holds over every field and for every finite group and uses one-dimensional characters
$\chi_i\colon G\to K^\times$.

For irreducible actions on a nonzero space, \cref{cor:irreducible} is the inequality of Vrana and Zuiddam with $U=H$ and
$W=A$, which holds over every field.
The proof of \cref{thm:orbit}(c) is the supermodular argument of Vrana and Zuiddam with the slope $s$ in
place of $\dim A/\dim V$ and invariant subspaces in place of irreducibility. In \cref{thm:orbit} the
action may be reducible: part~(a) allows a defect $\delta$, part~(b) is a disjointness criterion, and the
quadratic term $(\dim A)^2/\dim V$ comes from peeling off invariant subspaces of largest slope one after
another and applying the Cauchy--Schwarz inequality along the resulting filtration. The proof of
\cref{thm:characters} applies \cref{thm:orbit}(a) to the action of $G$ through the characters $\chi_i$
on $\prod_i\range M_i$, which may be reducible.

The proof of \cref{thm:incoherent} follows, for families of matrices, the method of Barak, Dvir,
Wigderson and Yehudayoff for scalar matrices: balance by scaling, bound the rank from below by the
square of a trace over a squared Frobenius norm, and subtract the off-diagonal terms. The scaling is
operator scaling, obtained here from a minimiser on the closure of an orbit: the block factors of a
rectangular extension of the family are balanced (\cref{prop:balanced-point,prop:balanced-extension}),
and the total absolute Gram correlation of the products is bounded by the mass $\nu$ of the original
factors. Tyagi's bound concerns a different question, the largest rank attained in a matrix space
compared with its noncommutative rank; \cref{thm:incoherent} concerns prescribed coefficient
distributions and depends on the sum of the ranks of the maps $M_i$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0120}{\texttt{B0120}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:characters,thm:incoherent,thm:orbit,thm:gauss,thm:diagonal} are the results
\texttt{R0287}, \texttt{R0286}, \texttt{R0289}, \texttt{R0288} and \texttt{R0290}, and in
the Lake project \href{https://github.com/yifen9/math/tree/main/papers/P0041/lean}{\texttt{papers/P0041/lean}}
of \cite{li2026math}.

\section{Notation}\label{sec:defs}

This section fixes the conventions of the paper and defines the noncommutative rank. All other
objects are defined in the sections that use them.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$. For
$a,b\in\N$ we write $a\tm b=\max(a-b,0)$ for truncated subtraction; where $b\le a$ we write $a-b$.
In $\R$ we put $x/0=0$ for every $x$, and in every field $0^{-1}=0$. The cardinality of a finite set
$A$ is $\card A$. For a proposition $p$, $\ind p$ is $1$ if $p$ holds and $0$ otherwise.

A field is denoted $K$ (or $F$ for a finite field), and $K^\times$ is its group of units. For a finite
field $F$ we write $q=\card F$. The characteristic of a field $K$ is $\chr K$, in Lean
\texttt{ringChar K}; thus $\chr F=2$ and $\chr K\ne2$ are \texttt{ringChar F = 2} and
\texttt{ringChar K \(\ne\) 2}. For a natural number $n$, $(n:K)$ is its image in $K$.

For a vector space $V$ over $K$, $\Sub(V)$ is the lattice of its subspaces, with $A\cap B$ the
intersection, $A+B$ the sum and $0$ the zero subspace. We write $\dim V$ for the dimension of a
finite-dimensional space (\texttt{Module.finrank}). For a linear map $f$ and $W\le V$, $f(W)$ is the
image of $W$; $\range f$ and $\ker f$ are the range and the kernel, and $\rk f=\dim\range f$. For a
matrix $A$, $\rk A$ is its rank (\texttt{Matrix.rank}), the dimension of the span of its columns. A
matrix $A\in K^{\Lambda\times\Gamma}$ with finite $\Gamma$ acts by $v\mapsto Av$ from
$K^\Gamma=(\Gamma\to K)$ to $K^\Lambda$, $(Av)_x=\sum_{\gamma}A_{x\gamma}v_\gamma$; this is the linear map
\texttt{A.mulVecLin}, and $\rk A$ is the rank of this map. Matrices of size $b\times b$ are indexed by
$\nset b$, and $K^{b\times b}$ is the algebra of these matrices. $\Hom(X,Y)$ is the space of linear
maps $X\to Y$ and $\End(X)=\Hom(X,X)$; $\id$ is the identity map. For finite $\Lambda$ and subspaces
$A_x\le V$ ($x\in\Lambda$), $\prod_xA_x=\{v\colon\Lambda\to V : v(x)\in A_x\text{ for every }x\}$
(\texttt{Submodule.pi Set.univ A}), and $U^\Lambda=\prod_{x\in\Lambda}U$ for $U\le V$. For $x\in\Lambda$
and $w\in V$, $e_x\otimes w\colon\Lambda\to V$ is the function with value $w$ at $x$ and $0$
elsewhere.

A representation of a group $G$ on $V$ is a homomorphism $\rho\colon G\to\End(V)$ of monoids
(\texttt{Representation K G V}). For $g\in G$ and $W\le V$ we write $gW=\rho(g)(W)$. A subspace
$P\le V$ is invariant if $\rho(g)(P)\le P$ for every $g\in G$.

A multiplicative character of a finite field $F$ with values in $K$ is a homomorphism
$\gamma\colon F\to K$ of multiplicative monoids with $\gamma(0)=0$ (\texttt{MulChar F K}; since $0$ is
the only nonunit of $F$, every multiplicative character, the trivial one included, vanishes at
$0$). The multiplicative characters form a group $\MulChar(F,K)$ under pointwise multiplication, and
$t\gamma$ denotes the product of $t,\gamma\in\MulChar(F,K)$. The hypothesis that $F$ has $q-1$
multiplicative characters with values in $K$ is $\card{\MulChar(F,K)}=q\tm1$ (\texttt{Fintype.card
(MulChar F K) = Fintype.card F - 1}); since $q\ge2$ it says $\card{\MulChar(F,K)}=q-1$. An additive
character is a homomorphism $\psi\colon F\to K$ from the additive group of $F$ to the multiplicative
monoid of $K$ (\texttt{AddChar F K}), and $\psi\ne1$ means that $\psi$ is not the constant function
$1$. For $\gamma\in\MulChar(F,K)$ the Gauss sum is
\[
\gs\gamma\psi=\sum_{x\in F}\gamma(x)\psi(x)=\sum_{x\in F^\times}\gamma(x)\psi(x)
\]
(\texttt{gaussSum}; the two sums agree because $\gamma(0)=0$).

For complex numbers, $\abs z$ is the absolute value and $\overline z$ the complex conjugate. For a
complex matrix $A$, $A^*$ is the conjugate transpose, and for $v,w\in\C^n$,
$\langle v,w\rangle=\sum_a\overline{v_a}w_a$. On a probability space $(\Omega,P)$, a random variable is
a measurable function $\Omega\to\C$, and $\E X=\int X\,dP$ is the Bochner integral.

\subsection{Noncommutative rank}\label{sec:defs-ncrank}

\begin{definition}\label{def:ncrank}
Let $X$ and $Y$ be finite-dimensional vector spaces over $K$, $\iota$ a type and
$M=(M_i)_{i\in\iota}$ a family of linear maps $M_i\colon X\to Y$. For $U\le X$, $\sum_{i\in\iota}M_i(U)$
is the smallest subspace of $Y$ that contains every $M_i(U)$. The \emph{noncommutative rank} of $M$ is
the natural number
\[
\nu(M)=\ncrk(M)=\min_{U\in\Sub(X)}\Bigl((\dim X-\dim U)+\dim\sum_{i\in\iota}M_i(U)\Bigr),
\]
the least of these values, which exists since they are natural numbers. For a family $M=(M_i)$ of
matrices $M_i\in\C^{l\times k}$ we write $\nu(M)$ for the noncommutative rank of the maps $v\mapsto M_iv$
from $\C^k$ to $\C^l$. For a family $M$ we put $S(M)=\sum_i\rk M_i$ when $\iota$ is finite.
\end{definition}

\section{Noncommutative rank}\label{sec:ncrank}

This section collects the properties of the noncommutative rank $\nu$ of \cref{def:ncrank} that
\cref{sec:characters}, \cref{sec:gauss} and \cref{sec:incoherent} use. Throughout, $X$ and $Y$ are
finite-dimensional vector spaces over $K$, $\iota$ is a type and $M=(M_i)_{i\in\iota}$ is a family of
linear maps $X\to Y$.

By \cref{def:ncrank}, $\nu(M)\le(\dim X-\dim U)+\dim\sum_iM_i(U)$ for every $U\le X$, with equality for
some $U$, and every $n\in\N$ with $n\le(\dim X-\dim U)+\dim\sum_iM_i(U)$ for all $U\le X$ satisfies
$n\le\nu(M)$. The value at $U=X$ gives $\nu(M)\le\dim\sum_i\range M_i$, and for every linear map $f$
from a finite-dimensional space and every subspace $P$ of its domain, rank and nullity of the
restriction of $f$ to $P$ give $\dim f(P)+\dim(P\cap\ker f)=\dim P$.

The noncommutative rank of a family can exceed the rank of every linear combination of its members.

\begin{proposition}\label{prop:skew-three}
Let $K$ be a field, $E_{jk}\in K^{3\times3}$ the matrix units and $M_1=E_{12}-E_{21}$, $M_2=E_{13}-E_{31}$,
$M_3=E_{23}-E_{32}$, acting on $K^3$. Then $\nu(M)=3$, and $\rk(a_1M_1+a_2M_2+a_3M_3)\le2$ for every $a\in K^3$.
\end{proposition}

\begin{proof}
For $v\in K^3$, $M_1v=(v_2,-v_1,0)$, $M_2v=(v_3,0,-v_1)$ and $M_3v=(0,v_3,-v_2)$. The value at $U=K^3$ gives
$\nu(M)\le3$. For the converse let $U\le K^3$. If $U=0$ the value at $U$ is $3$. If $U\ne0$, pick $v\in U$ with
$v\ne0$; two of the vectors $M_1v$, $M_2v$, $M_3v$ are linearly independent (if $v_1\ne0$ the first two, if
$v_1=0\ne v_2$ the first and the third, and if $v_1=v_2=0$ the last two), so $\dim\sum_iM_i(U)\ge2$, and the value
at $U$ is at least $3$ when $\dim U\le2$. If $U=K^3$, then $M_1e_2=e_1$, $M_1e_1=-e_2$ and $M_2e_1=-e_3$, so
$\sum_iM_i(U)=K^3$ and the value is $3$. Hence $\nu(M)=3$. For $a\in K^3$ the vector $w=(a_3,-a_2,a_1)$ satisfies
$\sum_ia_iM_iw=0$ by the formulas above; if $a\ne0$ then $w\ne0$, so the kernel of $\sum_ia_iM_i$ is nonzero and its
rank is at most $2$, and if $a=0$ the rank is $0$.
\end{proof}

For $U\le X$ put $W_U=\sum_{j\in\iota}M_j(U)\le Y$. Every $M_i$ maps $U$ into $W_U$, so it induces the
\emph{restriction} $M_i|_U\colon U\to W_U$, $M_i|_U(x)=M_i(x)$, and the \emph{quotient map}
$\overline M_i\colon X/U\to Y/W_U$, $\overline M_i(x+U)=M_i(x)+W_U$. We write $\pi_U\colon X\to X/U$ and
$\pi_W\colon Y\to Y/W$ for the quotient maps, and $M|_U=(M_i|_U)_{i\in\iota}$ and
$\overline M=(\overline M_i)_{i\in\iota}$ for the two families; their noncommutative ranks are defined by
\cref{def:ncrank}, since $U$, $W_U$, $X/U$ and $Y/W_U$ are finite-dimensional.

\begin{lemma}\label{lem:restrict-quotient}
Let $\iota$ be finite, $U\le X$ and $c\colon\iota\to K$. Then
\[
\rk\Bigl(\sum_{i\in\iota}c_i\,M_i|_U\Bigr)+\rk\Bigl(\sum_{i\in\iota}c_i\,\overline M_i\Bigr)
\le\rk\Bigl(\sum_{i\in\iota}c_iM_i\Bigr).
\]
\end{lemma}

\begin{proof}
Put $N=\sum_ic_iM_i$ and $W=W_U$. Then $N$ maps $U$ into $W$, and its restriction $N|_U\colon U\to W$ and
its quotient map $\overline N\colon X/U\to Y/W$ are $\sum_ic_iM_i|_U$ and $\sum_ic_i\overline M_i$. The
range of $N|_U$ is $N(U)$, seen in $W$, so $\rk N|_U=\dim N(U)$. Since $\overline N\circ\pi_U=\pi_W\circ N$
and $\pi_U$ is onto, $\range\overline N=\pi_W(\range N)$, and rank and nullity for $\pi_W$ on $\range N$,
with $\ker\pi_W=W$, give $\rk\overline N=\rk N-\dim(\range N\cap W)$. Finally
$N(U)\le\range N\cap W$, so $\rk N|_U+\rk\overline N\le\rk N$.
\end{proof}

At a subspace that attains $\nu(M)$ the two families have the largest noncommutative ranks that the
dimensions allow.

\begin{proposition}\label{prop:split}
Let $U\le X$ with $\nu(M)=(\dim X-\dim U)+\dim W_U$.
\begin{enumerate}[label=(\alph*)]
\item If $\iota$ is finite, then $\nu(M|_U)=\dim W_U$.
\item $\nu(\overline M)=\dim(X/U)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The value of $\nu(M|_U)$ at $U$ itself is $\dim\sum_iM_i(U)=\dim W_U$, so $\nu(M|_U)\le\dim W_U$.
Conversely let $U''\le U$, and let $\tilde U\le X$ be $U''$ seen in $X$. The inclusion $W_U\to Y$ maps
$\sum_iM_i|_U(U'')$ onto $\sum_iM_i(\tilde U)$, so the value of $\nu(M)$ at $\tilde U$ and the hypothesis
give $(\dim X-\dim U)+\dim W_U\le(\dim X-\dim U'')+\dim\sum_iM_i|_U(U'')$, that is,
$\dim W_U\le(\dim U-\dim U'')+\dim\sum_iM_i|_U(U'')$, the value of $\nu(M|_U)$ at $U''$.

(b) The value of $\nu(\overline M)$ at the zero subspace is $\dim(X/U)$, so $\nu(\overline M)\le\dim(X/U)$.
Conversely let $U'\le X/U$, $\tilde U=\pi_U^{-1}(U')\ge U$ and $Z=\sum_iM_i(\tilde U)\ge W_U$. Rank and
nullity for $\pi_U$ on $\tilde U$ and for $\pi_{W_U}$ on $Z$ give $\dim\tilde U=\dim U'+\dim U$ and
$\dim Z=\dim\pi_{W_U}(Z)+\dim W_U$, and $\pi_{W_U}(Z)=\sum_i\overline M_i(U')$ because
$\overline M_i\circ\pi_U=\pi_{W_U}\circ M_i$ and $\pi_U(\tilde U)=U'$. The value of $\nu(M)$ at $\tilde U$
and the hypothesis give
$(\dim X-\dim U)+\dim W_U\le(\dim X-\dim U'-\dim U)+\dim\sum_i\overline M_i(U')+\dim W_U$, and with
$\dim(X/U)=\dim X-\dim U$ this is
$\dim(X/U)\le(\dim(X/U)-\dim U')+\dim\sum_i\overline M_i(U')$, the value of $\nu(\overline M)$ at $U'$.
\end{proof}

\section{Invariant defects and orbit intersections}\label{sec:orbit}

This section proves \cref{thm:orbit} and \cref{cor:irreducible}. On a lattice of subspaces closed under
sums and intersections, a supermodular function with finitely many values has a largest maximiser,
and for the function used in \cref{prop:one-slope}, which the group leaves unchanged, the largest
maximiser is an invariant subspace.
Applied to the sum over the group of $\dim(gA\cap W)$, corrected by a multiple of $\dim W$, this gives
an orbit bound with one slope (\cref{prop:one-slope}), which is part~(c) of \cref{thm:orbit}.
Iterating it along invariant subspaces of maximal slope gives \cref{prop:slope-filtration}, from
which parts~(a) and~(b) follow. The layered form \cref{prop:layered} is used in \cref{sec:gauss}.

Throughout, $K$ is a field. We use the Grassmann identity $\dim(S+T)+\dim(S\cap T)=\dim S+\dim T$
for subspaces $S,T$ of a finite-dimensional space without further mention, and dimensions are
compared in $\N$ or in $\R$ as the statement requires. Two of its consequences are used repeatedly.
For subspaces $X,A,B$ of a finite-dimensional space, the Grassmann identity for $X\cap A$ and
$X\cap B$, whose sum lies in $X\cap(A+B)$, gives
\[
\dim(X\cap A)+\dim(X\cap B)\le\dim(X\cap(A+B))+\dim(X\cap A\cap B),\tag{G1}
\]
and for $P_1\le P$ the modular law $(A+P_1)\cap P=P_1+(A\cap P)$ gives
\[
\dim((A+P_1)\cap P)+\dim(A\cap P_1)=\dim(A\cap P)+\dim P_1.\tag{G2}
\]

\subsection{Largest maximisers}

Let $V$ be a finite-dimensional vector space over $K$, $\mathcal L$ a nonempty set of subspaces of $V$
with $A+B\in\mathcal L$ and $A\cap B\in\mathcal L$ for all $A,B\in\mathcal L$, and $f\colon\Sub(V)\to\R$
a function such that $f(\mathcal L)$ is finite and $f(A)+f(B)\le f(A+B)+f(A\cap B)$ for all
$A,B\in\mathcal L$. Then there is $W\in\mathcal L$ with $f(A)\le f(W)$ for every $A\in\mathcal L$ and
$A\le W$ for every $A\in\mathcal L$ with $f(A)=f(W)$. Indeed, $f(\mathcal L)$ has a largest element
$m$; among the $W\in\mathcal L$ with $f(W)=m$ choose one of largest dimension. If $A\in\mathcal L$ and
$f(A)=m$, then $2m\le f(A+W)+f(A\cap W)\le f(A+W)+m$, so $f(A+W)=m$, hence $\dim(A+W)\le\dim W$ and
$A\le W$. The finiteness hypothesis holds whenever $f(W)=g(u(W),v(W))$ for functions $u,v$ with values
in $\{0,\dots,N\}$ and a function $g$ of two natural numbers, since $f$ then takes its values in the
image under $g$ of a finite set. We refer to this as the largest-maximiser argument.

\subsection{Orbit bounds}

In this subsection $G$ is a group, $V$ a finite-dimensional vector space over $K$ and $\rho$ a representation of $G$ on
$V$; as in \cref{sec:conventions}, $gW=\rho(g)(W)$, and $P\le V$ is invariant if $gP\le P$ for every
$g\in G$. Sums over $g\in G$ are taken when $G$ is finite. Every $\rho(g)$ is bijective, with inverse
$\rho(g^{-1})$. Hence $\dim gW=\dim W$, $g(A\cap W)=gA\cap gW$ and $(gh)A=g(hA)$, and every invariant $P$ satisfies
$gP=P$. For finite $G$, reindexing by $g\mapsto hg$ gives $\sum_g\dim(gA\cap hW)=\sum_g\dim(gA\cap W)$,
and if moreover $W$ is invariant, then $gA\cap W=g(A\cap W)$ for every $g$, so $\sum_g\dim(gA\cap W)=\card G\dim(A\cap W)$.

\begin{proposition}\label{prop:one-slope}
Let $G$ be finite and $V$ finite-dimensional, let $B,A,H\le V$ with $B$ invariant, $B\le A$ and
$B\le H$, and let $s\in\R$ be such that
\[
\dim(A\cap R)-\dim B\le s\,(\dim R-\dim B)\qquad\text{for every invariant }R\le V\text{ with }B\le R.
\]
Then
\[
\sum_{g\in G}\dim(gA\cap H)\le\card G\,\bigl(\dim B+s\,(\dim H-\dim B)\bigr).
\]
\end{proposition}

\begin{proof}
Put $c=\card G$ and, for $W\le V$,
\[
u(W)=\sum_{g\in G}\dim(gA\cap W)\in\N,\qquad f(W)=u(W)-c\,s\dim W\in\R .
\]
Let $\mathcal L=\{W\le V : B\le W\}$; it contains $B$ and is closed under sums and intersections.
Since $u(W)\le c\dim V$ and $\dim W\le\dim V$, $f(\mathcal L)$ is finite. By (G1) for $gA$, $X$, $Y$,
summed over $g$, $u(X)+u(Y)\le u(X+Y)+u(X\cap Y)$; with the Grassmann identity for $X$ and $Y$, $f$ is
supermodular on $\mathcal L$. Let $W\in\mathcal L$ be given by the largest-maximiser argument.

The subspace $W$ is invariant. Let $g\in G$. Then $B=gB\le gW$, so $gW\in\mathcal L$, and
$f(gW)=f(W)$, since $u(gW)=u(W)$ by reindexing and $\dim gW=\dim W$. By the choice of $W$, $gW\le W$.

Hence $f(W)=c\dim(A\cap W)-c\,s\dim W$. The hypothesis at the invariant subspace $W\supseteq B$,
multiplied by $c\ge0$, gives $c\,(\dim(A\cap W)-\dim B)\le c\,s\,(\dim W-\dim B)$. Since
$H\in\mathcal L$, $f(H)\le f(W)$, and so
\[
\sum_{g\in G}\dim(gA\cap H)-c\,s\dim H\le c\dim(A\cap W)-c\,s\dim W\le c\dim B-c\,s\dim B ,
\]
which is the claim.
\end{proof}

\begin{proposition}\label{prop:layered}
Let $G$ be finite and $V$ finite-dimensional. Let $P\colon\N\to\Sub(V)$ be monotone, $s\colon\N\to\R$
and $r\in\N$, with $P_0=0$, $P_r=V$, every $P_j$ invariant and $s_{j+1}\ge0$ for every $j\in\N$. Let
$Y,H\le V$ be such that for every $j\in\N$ and every invariant $R\le V$ with $P_j\le R\le P_{j+1}$,
\[
\dim(Y\cap R)-\dim(Y\cap P_j)\le s_{j+1}\,(\dim R-\dim P_j).
\]
Then
\[
\sum_{g\in G}\dim(gY\cap H)\le\card G\sum_{j=0}^{r-1}s_{j+1}\bigl(\dim(H\cap P_{j+1})-\dim(H\cap P_j)\bigr).
\]
\end{proposition}

\begin{proof}
We first show a bound for one layer: for invariant subspaces $B\le P$ and all $Y,H\le V$ and $g\in G$,
\begin{equation*}\tag{$\ast$}
\dim(gY\cap H\cap P)+\dim B\le\dim\bigl(g((Y\cap P)+B)\cap((H\cap P)+B)\bigr)+\dim(gY\cap H\cap B).
\end{equation*}
Put $X=gY\cap H$. Since $gP=P$, $X\cap P\le gY\cap gP=g(Y\cap P)$, so $X\cap P\le g((Y\cap P)+B)$; also
$X\cap P\le H\cap P$, and $B=gB$ lies in $g((Y\cap P)+B)$ and in $(H\cap P)+B$. Hence
$(X\cap P)+B\le g((Y\cap P)+B)\cap((H\cap P)+B)$. Since $B\le P$, $(X\cap P)\cap B=X\cap B$, and the
Grassmann identity for $X\cap P$ and $B$ gives ($\ast$).

Fix $j\in\N$; then $P_j\le P_{j+1}$. Put
\[
A_j=(Y\cap P_{j+1})+P_j,\qquad H_j=(H\cap P_{j+1})+P_j .
\]
We apply \cref{prop:one-slope} to $B=P_j$, $A_j$, $H_j$ and $s=s_{j+1}$. Let $R$ be invariant with
$P_j\le R$, and put $R'=R\cap P_{j+1}$, which is invariant and satisfies $P_j\le R'\le P_{j+1}$. Since
$A_j\le P_{j+1}$, $A_j\cap R=A_j\cap R'$, and (G2) for $Y\cap P_{j+1}$ and $P_j\le R'$, with
$(Y\cap P_{j+1})\cap P_j=Y\cap P_j$ and $(Y\cap P_{j+1})\cap R'=Y\cap R'$, gives
$\dim(A_j\cap R')+\dim(Y\cap P_j)=\dim(Y\cap R')+\dim P_j$. With the hypothesis at $R'$ and
$\dim R'\le\dim R$, $s_{j+1}\ge0$,
\[
\dim(A_j\cap R)-\dim P_j=\dim(Y\cap R')-\dim(Y\cap P_j)\le s_{j+1}(\dim R'-\dim P_j)\le s_{j+1}(\dim R-\dim P_j).
\]
So \cref{prop:one-slope} gives
$\sum_g\dim(gA_j\cap H_j)\le\card G\,(\dim P_j+s_{j+1}(\dim H_j-\dim P_j))$. The Grassmann identity for
$H\cap P_{j+1}$ and $P_j$, whose intersection is $H\cap P_j$, gives
$\dim H_j-\dim P_j=\dim(H\cap P_{j+1})-\dim(H\cap P_j)$. By ($\ast$) for $B=P_j$ and $P=P_{j+1}$,
$\dim(gY\cap H\cap P_{j+1})-\dim(gY\cap H\cap P_j)\le\dim(gA_j\cap H_j)-\dim P_j$ for every $g$.
Summing over $g$,
\[
\sum_{g\in G}\bigl(\dim(gY\cap H\cap P_{j+1})-\dim(gY\cap H\cap P_j)\bigr)
\le\card G\,s_{j+1}\bigl(\dim(H\cap P_{j+1})-\dim(H\cap P_j)\bigr).
\]
Finally, for every $g$ the sum over $j<r$ of $\dim(gY\cap H\cap P_{j+1})-\dim(gY\cap H\cap P_j)$
telescopes to $\dim(gY\cap H)$, because $P_r=V$ and $P_0=0$. Exchanging the sums over $g$ and $j$ and
adding the last display over $j<r$ gives the claim.
\end{proof}

The next proposition carries the quadratic term of \cref{thm:orbit}(a).

\begin{proposition}\label{prop:slope-filtration}
Let $G$ be finite and $V$ finite-dimensional, and let $n\in\N$. Let $B,A,H\le V$ with
$\dim V-\dim B\le n$, $B$ invariant, $B\le A$ and $B\le H$, and let $\sigma\in\R$, $\sigma\ge0$, be such
that
\[
\dim(A\cap P)-\dim B\le\sigma\,(\dim P-\dim B)\qquad\text{for every invariant }P\le V\text{ with }B\le P.
\]
Then there is a real number $Q\ge0$ with
\begin{enumerate}[label=(Q\arabic*)]
\item $(\dim A-\dim B)^2\le Q\,(\dim V-\dim B)$, and
\item for every $\delta\in\R$ such that $\dim(A\cap P)+\dim(H\cap P)-\dim P-\dim B\le\delta$ for every
  invariant $P\le V$ with $B\le P$,
  \[
  \sum_{g\in G}\dim(gA\cap H)\le\card G\,(\dim A-Q+\sigma\delta).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Induction on $n$, for all $B,A,H,\sigma$ at once. If $B=V$, then $A=H=V$ and $Q=0$ works: (Q1) reads
$0\le0$; the hypothesis of (Q2) at $P=V$ gives $\delta\ge0$, and
$\sum_g\dim(gV\cap V)=\card G\dim V\le\card G(\dim V+\sigma\delta)$. This covers $n=0$. Let $n\ge1$,
$B\ne V$ and $b=\dim B$. On the set of invariant $P>B$, which contains $V$, the slope
$\operatorname{sl}(P)=(\dim(A\cap P)-b)/(\dim P-b)$ takes finitely many values, since it is a function of
$\dim(A\cap P)$ and $\dim P$; let $P_1$ maximise it, $s_1=\operatorname{sl}(P_1)$ and
$x=\dim P_1-b>0$. Then $a_1-b=s_1x$ with $a_1=\dim(A\cap P_1)\ge b$, so $s_1\ge0$; the hypothesis at
$P_1$ gives $s_1\le\sigma$; and $\dim(A\cap P)-b\le s_1(\dim P-b)$ for every invariant $P\ge B$, by the
choice of $P_1$ if $P\ne B$ and since both sides are $0$ if $P=B$.

For every invariant $R\ge B$, the last bound at $P_1\cap R$ and $s_1\ge0$ give
$\dim((A\cap P_1)\cap R)-b\le s_1(\dim R-b)$, so \cref{prop:one-slope} for $B$, $A\cap P_1$, $H\cap P_1$
and $s_1$ gives, with $h_1=\dim(H\cap P_1)$,
\[
\sum_{g\in G}\dim\bigl(g(A\cap P_1)\cap(H\cap P_1)\bigr)\le\card G\,\bigl(b+s_1(h_1-b)\bigr).
\]
For every invariant $P\ge P_1$, (G2) and the slope bound at $P$ give, with $p_1=\dim P_1$,
$\dim((A+P_1)\cap P)-p_1=\dim(A\cap P)-a_1\le s_1(\dim P-p_1)$. Since $\dim V-p_1\le n-1$, the
induction hypothesis for $P_1$, $A+P_1$, $H+P_1$ and $s_1$ gives $Q'\ge0$ with $k'^2\le Q'y$, where
$k'=\dim(A+P_1)-p_1$ and $y=\dim V-p_1$, and the bound (Q2) for these data.

(Q1). Put $Q=s_1^2x+Q'\ge0$. The Grassmann identity for $A$ and $P_1$ gives $\dim A-b=s_1x+k'$, and
$\dim V-b=x+y$. Let $E=s_1^2y+Q'-2s_1k'$. If $y>0$, then $yE=(s_1y-k')^2+(Q'y-k'^2)\ge0$; if $y=0$, then
$k'=0$ and $E=Q'$. So $E\ge0$, and $(s_1^2x+Q')(x+y)-(s_1x+k')^2=xE+(Q'y-k'^2)\ge0$ is (Q1).

(Q2). Let $\delta$ satisfy the hypothesis; at $P=B$ it gives $\delta\ge0$. By (G2) for $A$ and for $H$,
the data $P_1$, $A+P_1$, $H+P_1$ satisfy the hypothesis of (Q2) with
$\delta'=\delta-(a_1+h_1-p_1-b)$, so
$\sum_g\dim(g(A+P_1)\cap(H+P_1))\le\card G(\dim(A+P_1)-Q'+s_1\delta')$. For each $g$, $gP_1=P_1$, so
$gA\cap H\cap P_1=g(A\cap P_1)\cap(H\cap P_1)$ and $(gA\cap H)+P_1\le g(A+P_1)\cap(H+P_1)$, and the
Grassmann identity for $gA\cap H$ and $P_1$ gives
\[
\dim(gA\cap H)+p_1\le\dim\bigl(g(A\cap P_1)\cap(H\cap P_1)\bigr)+\dim\bigl(g(A+P_1)\cap(H+P_1)\bigr).
\]
Summing over $g$ and inserting the two bounds, $\sum_g\dim(gA\cap H)$ is at most $\card G$ times
$b+s_1(h_1-b)+\dim(A+P_1)-Q'+s_1\delta'-p_1$. With $\dim(A+P_1)=\dim A+p_1-a_1$, $a_1-b=s_1x$ and
$p_1-a_1=x-s_1x$ this equals $\dim A-Q+s_1\delta$, which is at most $\dim A-Q+\sigma\delta$ since
$s_1\le\sigma$ and $\delta\ge0$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:orbit}}{the orbit intersection theorem}}\label{sec:orbit-proof}

\begin{proof}[Proof of \cref{thm:orbit}]
Let $K$, $V$, $G$, $\rho$, $A$ and $H$ be as in \cref{thm:orbit}. Since $G$ is a finite group,
$\card G>0$.

(a) Apply \cref{prop:slope-filtration} with $n=\dim V$, $B=0$ and $\sigma=1$. The zero subspace is
invariant and contained in $A$ and $H$, $\dim V-0\le n$, and the slope hypothesis
$\dim(A\cap P)\le\dim P$ holds for every $P$. We obtain $Q\ge0$ with $(\dim A)^2\le Q\dim V$, and,
since the hypothesis on $\delta$ in \cref{thm:orbit}(a) is the hypothesis of (Q2) for $B=0$,
$\sum_g\dim(gA\cap H)\le\card G\,(\dim A-Q+\delta)$. Moreover $(\dim A)^2/\dim V\le Q$: if $\dim V=0$
the left side is $0$ (with $x/0=0$), and otherwise this is $(\dim A)^2\le Q\dim V$ divided by
$\dim V$. Dividing by $\card G>0$,
\[
\frac1{\card G}\sum_{g\in G}\dim(gA\cap H)\le\dim A-Q+\delta\le\dim A-\frac{(\dim A)^2}{\dim V}+\delta .
\]

(b) Let $g_0\in G$ with $g_0A\cap H=0$. We apply (a) with $\delta=0$. Let $P$ be invariant. Since
$g_0P=P$, $\dim(A\cap P)=\dim g_0(A\cap P)=\dim(g_0A\cap P)$. The subspaces $g_0A\cap P$ and $H\cap P$ of
$P$ meet in a subspace of $g_0A\cap H=0$, so by the Grassmann identity
$\dim(g_0A\cap P)+\dim(H\cap P)=\dim((g_0A\cap P)+(H\cap P))\le\dim P$. Hence
$\dim(A\cap P)+\dim(H\cap P)-\dim P\le0$, and (a) with $\delta=0$ is the claim.

(c) Apply \cref{prop:one-slope} with $B=0$: the zero subspace is invariant and contained in $A$ and
$H$, and the hypothesis of \cref{thm:orbit}(c) is the slope hypothesis for $B=0$. This gives
$\sum_g\dim(gA\cap H)\le\card G\,s\dim H$; divide by $\card G>0$.
\end{proof}

For $A=H=V$ the bounds (a) and (c) are attained. Every $g$ gives $gV\cap V=V$, so $\alpha=\dim V$. In (a), at
every invariant subspace $P$ the left side of the hypothesis is $\dim P$, so $\delta=\dim V$ satisfies it, every
admissible $\delta$ satisfies $\delta\ge\dim V$ (take $P=V$), and
$\alpha=\dim V=\dim V-(\dim V)^2/\dim V+\dim V$. In (c), $s=1$ satisfies the hypothesis and $\alpha=1\cdot\dim H$.

For an irreducible action part~(c) takes the following form.

\begin{corollary}\label{cor:irreducible}
Let $K$ be a field, $V$ a finite-dimensional vector space over $K$, $G$ a finite group and $\rho$ a
representation of $G$ on $V$ whose only invariant subspaces are $0$ and $V$. For all $A,H\le V$,
\[
\frac1{\card G}\sum_{g\in G}\dim(gA\cap H)\le\frac{\dim A\cdot\dim H}{\dim V},
\]
where $x/0=0$.
\end{corollary}

\begin{proof}
Apply \cref{thm:orbit}(c) with $s=\dim A/\dim V$. The hypothesis is needed for $P=0$, where it reads
$0\le0$, and for $P=V$, where it reads $\dim A\le(\dim A/\dim V)\dim V$: if $\dim V\ne0$ this is an
equality, and if $\dim V=0$ then $\dim A=0$. The conclusion $s\dim H$ is the right side.
\end{proof}

\section{Matrix-valued uncertainty for finite groups and characters}\label{sec:characters}

This section proves \cref{thm:characters}. The block model of \cref{def:block-model} expresses the rank
of the combination $\sum_i\chi_i(t)M_i$ as $\rk\pmap M-\dim\bigl(\drep\chi M(t)(\range\pmap M)\cap\ker\smap M\bigr)$
(\cref{prop:coefficient-spaces}(h), with the factorisation of \cref{prop:coefficient-spaces}(d)). The
injectivity of $\chi$ puts every coordinate $e_i\otimes w_i$ of a vector $w$ of an invariant subspace
of the block space into that subspace (\cref{prop:coefficient-spaces}(e)), and this gives the hypothesis of \cref{thm:orbit}(a) with a defect $\rk\pmap M-\nu(M)$
(\cref{prop:coefficient-spaces}(g)). \Cref{thm:orbit}(a) then proves the inequality for families with
$\nu(M)=\dim X$ and for families with $\nu(M)=\dim Y$ (\cref{lem:source-full}), and the splitting of
\cref{prop:split} reduces the general case to these two. \Cref{sec:characters-sharp} proves the equality
case, and \cref{sec:characters-special} gives the specialisations to the group of $m$-th roots of unity, to scalar
coefficients and to convolutions on a finite field. The dual coefficients of
\cref{prop:coefficient-spaces}(a) are used again in \cref{sec:gauss}.

\subsection{The block model}

In this section $K$ is a field, $X$ and $Y$ are finite-dimensional vector spaces over $K$, $G$ is a
group, $\iota$ is a finite type, $\chi=(\chi_i)_{i\in\iota}$ is a family of group homomorphisms
$\chi_i\colon G\to K^\times$ and $M=(M_i)_{i\in\iota}$ is a family of linear maps $M_i\colon X\to Y$.
Further hypotheses are stated in each item. We write $S=S(M)=\sum_i\rk M_i$.

\begin{definition}\label{def:block-model}
Put $\blocks M=\prod_{i\in\iota}\range M_i$, the space of families $w=(w_i)_{i\in\iota}$ with
$w_i\in\range M_i$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{product map} $\pmap M\colon X\to\blocks M$ is $\pmap M(x)=(M_ix)_{i\in\iota}$.
\item The \emph{sum map} $\smap M\colon\blocks M\to Y$ is $\smap M(w)=\sum_{i\in\iota}w_i$.
\item The \emph{diagonal representation} $\drep\chi M$ of $G$ on $\blocks M$ is
  $\drep\chi M(t)(w)=(\chi_i(t)w_i)_{i\in\iota}$ for $t\in G$.
\end{enumerate}
\end{definition}

We write $e_i\otimes w\in\blocks M$ for the family with entry $w\in\range M_i$ at $i$ and $0$ elsewhere,
and, for finite $G$,
\[
T_\chi(M)=\sum_{t\in G}\dim\bigl(\drep\chi M(t)(\range\pmap M)\cap\ker\smap M\bigr).
\]

\begin{proposition}\label{prop:coefficient-spaces}
\begin{enumerate}[label=(\alph*)]
\item If $G$ is finite and $\chi$ is injective, then for every $i\in\iota$ there is a function
  $a\colon G\to K$ with $\sum_{t\in G}a(t)\chi_j(t)=\ind{j=i}$ for every $j\in\iota$.
\item For $t\in G$, $w\in\blocks M$ and $i\in\iota$, $\bigl(\drep\chi M(t)w\bigr)_i=\chi_i(t)w_i$.
\item For $i\in\iota$ and $w\in\range M_i$, $\smap M(e_i\otimes w)=w$.
\item For every $t\in G$, $\smap M\circ\drep\chi M(t)\circ\pmap M=\sum_{i\in\iota}\chi_i(t)M_i$.
\item Let $G$ be finite and $\chi$ injective, and let $P\le\blocks M$ satisfy $\drep\chi M(t)(P)\le P$ for
  every $t\in G$. Then $e_i\otimes w_i\in P$ for every $w\in P$ and every $i\in\iota$.
\item $\dim\blocks M=S$.
\item Let $G$ be finite and $\chi$ injective, and let $P\le\blocks M$ satisfy $\drep\chi M(t)(P)\le P$ for
  every $t\in G$. Then, in $\R$,
  \[
  \dim(\range\pmap M\cap P)+\dim(\ker\smap M\cap P)-\dim P\le\rk\pmap M-\nu(M).
  \]
\item For every $t\in G$,
  \[
  \rk\Bigl(\sum_i\chi_i(t)M_i\Bigr)=\rk\pmap M-\dim\bigl(\drep\chi M(t)(\range\pmap M)\cap\ker\smap M\bigr).
  \]
\item If $G$ is finite, then in $\R$
  \[
  \sum_{t\in G}\rk\Bigl(\sum_i\chi_i(t)M_i\Bigr)=\card G\,\rk\pmap M-T_\chi(M)
  \qquad\text{and}\qquad T_\chi(M)\le\card G\,\rk\pmap M.
  \]
\item If $G$ is finite and $\chi$ is injective, then $\nu(M)\le\rk\pmap M$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The functions $f_j\colon G\to K$, $t\mapsto\chi_j(t)$, are homomorphisms from $G$ to the
multiplicative monoid of $K$, pairwise distinct because the $\chi_j$ are, so by Dedekind's theorem on
the independence of characters (Mathlib, \texttt{linearIndependent\_monoidHom}) they are linearly
independent in $K^G$. Hence $\Psi\colon K^\iota\to K^G$, $\Psi(b)=\sum_jb_jf_j$, is injective and has a
linear left inverse $\Lambda$. With the unit vectors $e_t\in K^G$, $a(t)=\Lambda(e_t)_i$ works, since
applying $\Lambda$ to $f_j=\sum_tf_j(t)e_t$ gives $\sum_tf_j(t)\Lambda(e_t)=e_j$.

(b) is the definition of $\drep\chi M$. (c) All entries of $e_i\otimes w$ except possibly the entry $w$
are zero. (d) For $x\in X$, $\drep\chi M(t)\pmap M(x)=(\chi_i(t)M_ix)_i$, and $\smap M$ adds the
entries. (e) Let $a$ be given by (a) for $i$. Since $P$ is invariant, $\sum_ta(t)\,\drep\chi M(t)w\in P$,
and by (b) its entry at $j$ is $\bigl(\sum_ta(t)\chi_j(t)\bigr)w_j=\ind{j=i}w_j$, so this element is
$e_i\otimes w_i$. (f) $\blocks M$ is the product of the finite-dimensional spaces $\range M_i$.

(g) Write $c=\pmap M$, $\sigma=\smap M$ and $U=c^{-1}(P)$. Then $\sum_iM_i(U)\le\sigma(P)$: for $x\in U$,
$c(x)\in P$, so $e_i\otimes M_ix\in P$ by (e) and $M_ix=\sigma(e_i\otimes M_ix)$ by (c). By the
definition of $\nu$ (\cref{def:ncrank}), $\nu(M)\le\dim X-\dim U+\dim\sigma(P)$. Rank and nullity
(\cref{sec:ncrank}) give $\dim\sigma(P)+\dim(P\cap\ker\sigma)=\dim P$ and, since
$c(U)=\range c\cap P$ and $\ker c\le U$, $\dim U=\dim(\range c\cap P)+\dim\ker c$; with
$\dim X=\rk c+\dim\ker c$ the bound becomes
$\nu(M)+\dim(\range c\cap P)+\dim(\ker\sigma\cap P)\le\rk c+\dim P$.

(h) By (d), the range of $\sum_i\chi_i(t)M_i$ is $\smap M(A_t)$ with
$A_t=\drep\chi M(t)(\range\pmap M)$. Rank and nullity for $\smap M$ on $A_t$ give
$\dim\smap M(A_t)+\dim(A_t\cap\ker\smap M)=\dim A_t$, and $\dim A_t=\rk\pmap M$ since $\drep\chi M(t)$ is
invertible. (i) Sum (h) over $t\in G$; the inequality is the sum over $t$ of
$\dim(A_t\cap\ker\smap M)\le\dim A_t=\rk\pmap M$. (j) Part~(g) at the invariant subspace $P=0$ reads
$0\le\rk\pmap M-\nu(M)$.
\end{proof}

\subsection{Ranks as orbit intersections}

For finite $G$ we write $R(M)=\sum_{t\in G}\rk\bigl(\sum_i\chi_i(t)M_i\bigr)$.

\begin{lemma}\label{lem:source-full}
Let $G$ be finite and $\chi$ injective, and suppose that (a) $\nu(M)=\dim X$, or (b) $\nu(M)=\dim Y$.
Then, in $\R$,
\[
\card G\,\nu(M)^2\le S\cdot R(M).
\]
\end{lemma}

\begin{proof}
Write $\nu=\nu(M)$, $k=\rk\pmap M$, $T=T_\chi(M)$, $A_0=\range\pmap M$ and $H_0=\ker\smap M$, subspaces of
$\blocks M$, which has dimension $S$ (\cref{prop:coefficient-spaces}(f)). By
\cref{prop:coefficient-spaces}(i) the claim is $\card G\,\nu^2\le S(\card G\,k-T)$, and
$\nu\le k$ by \cref{prop:coefficient-spaces}(j). We apply \cref{thm:orbit}(a) to $\drep\chi M$ on
$\blocks M$ with the following data.

In case (a), $k\le\dim X=\nu$, so $k=\nu$; take $A=A_0$, $H=H_0$ and $\delta=0$. In case (b),
$\nu\le\dim\sum_i\range M_i\le\dim Y=\nu$ (\cref{sec:ncrank}), so $\sum_i\range M_i=Y$; each $\range M_i$
lies in the range of $\smap M$ by \cref{prop:coefficient-spaces}(c), so $\smap M$ is onto and
$\dim H_0=S-\nu$; take $A=H_0$, $H=A_0$ and $\delta=k-\nu$, the roles of source and target exchanged.
In both cases the hypothesis of \cref{thm:orbit}(a) is \cref{prop:coefficient-spaces}(g), whose left
side is symmetric in $A_0$ and $H_0$, and $\sum_t\dim(\drep\chi M(t)A\cap H)=T$: in case (b) reindex by
$t\mapsto t^{-1}$, since $\drep\chi M(t^{-1})H_0\cap A_0=\drep\chi M(t^{-1})\bigl(H_0\cap\drep\chi M(t)A_0\bigr)$
and $\drep\chi M(t^{-1})$ preserves dimensions. Since $\dim A=\nu$ in case (a) and $\dim A=S-\nu$ in case
(b), and $(S-\nu)-(S-\nu)^2/S=\nu-\nu^2/S$ for $S>0$, \cref{thm:orbit}(a) gives in both cases, when
$S>0$,
\[
T\le\card G\,\bigl(\nu-\nu^2/S+\delta\bigr)=\card G\,(k-\nu^2/S).
\]
If $\nu>0$, then $S>0$ ($S\ge k\ge\nu$ in case (a), $S=\nu+\dim H_0$ in case (b)); multiplying by $S$
gives $S\,T\le\card G(Sk-\nu^2)$, which is the claim. If $\nu=0$, the claim is
$0\le S(\card G\,k-T)$, which holds by \cref{prop:coefficient-spaces}(i).
\end{proof}

\begin{lemma}\label{lem:gluing}
Let $a,b,x,y,u,v,c$ be nonnegative real numbers with $cu^2\le ax$ and $cv^2\le by$. Then
$c(u+v)^2\le(a+b)(x+y)$.
\end{lemma}

\begin{proof}
Multiplying the hypotheses gives $(cu^2)(cv^2)\le(ax)(by)$, so
$(2cuv)^2=4(cu^2)(cv^2)\le4(ax)(by)\le(ay+bx)^2$, the last step because
$(ay+bx)^2-4(ay)(bx)=(ay-bx)^2\ge0$. Both $2cuv$ and $ay+bx$ are nonnegative, so
$2cuv\le ay+bx$. Adding $cu^2\le ax$, $cv^2\le by$ and this inequality gives
$c(u+v)^2\le ax+by+ay+bx=(a+b)(x+y)$.
\end{proof}

\subsection{Proof of the inequality}\label{sec:characters-proof}

\begin{proof}[Proof of \cref{thm:characters}(a)]
Let $K$, $X$, $Y$, $G$, $\iota$, $\chi$ and $M$ be as in \cref{thm:characters}(a). By the definition of
$\nu$ (\cref{def:ncrank}), whose minimum is attained, there is $U\le X$ with
$\nu(M)=\dim X-\dim U+\dim W$, where $W=W_U=\sum_jM_j(U)$. Let $M|_U$ and $\overline M$ be the families of
restrictions $U\to W$ and quotient maps $X/U\to Y/W$ of \cref{sec:ncrank}. By \cref{prop:split},
$\nu(M|_U)=\dim W$ and $\nu(\overline M)=\dim(X/U)$, so \cref{lem:source-full}(b) for $M|_U$ and
\cref{lem:source-full}(a) for $\overline M$, with the same $\chi$, give
\[
\card G(\dim W)^2\le S(M|_U)\,R(M|_U),\qquad \card G\bigl(\dim(X/U)\bigr)^2\le S(\overline M)\,R(\overline M).
\]
Since $\dim(X/U)+\dim U=\dim X$, $\nu(M)=\dim W+\dim(X/U)$. \Cref{lem:restrict-quotient} with $c$ the
indicator of $i$ gives $\rk M_i|_U+\rk\overline M_i\le\rk M_i$ for every $i$, and with $c_i=\chi_i(t)$ it
gives the same for the combinations at every $t$; summing, $S(M|_U)+S(\overline M)\le S(M)$ and
$R(M|_U)+R(\overline M)\le R(M)$. \Cref{lem:gluing} with $c=\card G$, $u=\dim W$, $v=\dim(X/U)$,
$a=S(M|_U)$, $x=R(M|_U)$, $b=S(\overline M)$ and $y=R(\overline M)$, all nonnegative, gives
\[
\card G\,\nu(M)^2\le\bigl(S(M|_U)+S(\overline M)\bigr)\bigl(R(M|_U)+R(\overline M)\bigr)\le S(M)\,R(M)
\]
in $\R$. All terms are natural numbers, so the inequality holds in $\N$, which is \cref{thm:characters}(a).
\end{proof}

\subsection{The equality case}\label{sec:characters-sharp}

The group of the equality case is the group $\mu_m(K)=\{u\in K^\times : u^m=1\}$ of $m$-th roots of unity
(\texttt{rootsOfUnity m K}), and the characters are the powers $t\mapsto t^j$.

\begin{proof}[Proof of \cref{thm:characters}(b)]
Let $K$ be a field, $m,r\in\N$ with $m>0$ and $\zeta\in K$ a primitive $m$-th root of unity. Let
$G=\mu_m(K)$; it is a finite group, and $\card G=m$ because $K$ contains the primitive $m$-th root $\zeta$.
For $j\in\nset m$ let $\chi_j\colon G\to K^\times$ be $t\mapsto t^j$, a homomorphism since $G$ is
commutative. The family $\chi$ is injective: if $\chi_j=\chi_{j'}$, then evaluation at $\zeta\in G$ gives
$\zeta^j=\zeta^{j'}$ with $j,j'<m$, so $j=j'$ since $\zeta$ is primitive.

Let $M\colon\nset m\to\End(K^r)$ with $M_j=\id$ for every $j$. We first show $\nu(M)=r$. By
\cref{sec:ncrank}, $\nu(M)\le\dim\sum_j\range M_j\le\dim K^r=r$. Conversely, for every $U\le K^r$ the sum
$\sum_{j\in\nset m}M_j(U)$ is $U$, since $\nset m$ is not empty, so the value of \cref{def:ncrank} at $U$
is $(r-\dim U)+\dim U=r$, and $r\le\nu(M)$.

Next, $\sum_j\rk M_j=mr$. For $t\in G$ we have $\sum_j\chi_j(t)M_j=s_t\cdot\id$ with
$s_t=\sum_{j\in\nset m}t^j\in K$. For $t=1$, $s_t=(m:K)$, which is not $0$: in positive
characteristic $p$, if $p\mid m$, then $X^m-1=(X^{m/p}-1)^p$, contradicting the existence of an element
of order $m$ (Mathlib, \texttt{IsPrimitiveRoot.neZero'}). So $s_1\cdot\id$ is onto and has rank $r$.
For $t\ne1$ the element $x=t\in K$ satisfies $x^m=1$ and $x\ne1$, so $s_t=(x^m-1)/(x-1)=0$ by the sum of
the geometric series, and $s_t\cdot\id$ has rank $0$. Hence
$\sum_{t\in G}\rk\bigl(\sum_j\chi_j(t)M_j\bigr)=r$, and
\[
\card G\,\nu(M)^2=mr^2=(mr)\cdot r=\Bigl(\sum_j\rk M_j\Bigr)\sum_{t\in G}\rk\Bigl(\sum_j\chi_j(t)M_j\Bigr).
\]
This proves \cref{thm:characters}(b), and with \cref{sec:characters-proof} the whole of
\cref{thm:characters}.
\end{proof}

\subsection{Roots of unity and scalar coefficients}\label{sec:characters-special}

Let $K$ contain a primitive $m$-th root of unity $\zeta$, $m>0$. As in the proof of
\cref{thm:characters}(b), $\card{\mu_m(K)}=m$ and the characters $t\mapsto t^j$ ($j\in\nset m$) are
pairwise distinct, so \cref{thm:characters}(a) for $G=\mu_m(K)$ and $\iota=\nset m$ gives, for all
finite-dimensional $X$, $Y$ and $M\colon\nset m\to\Hom(X,Y)$, in $\N$,
\[
m\,\nu(M)^2\le\Bigl(\sum_{j\in\nset m}\rk M_j\Bigr)\sum_{t\in\mu_m(K)}\rk\Bigl(\sum_{j\in\nset m}t^jM_j\Bigr).
\]
For a finite group $G$, an injective family $\chi=(\chi_i)_{i\in\iota}$ of homomorphisms
$\chi_i\colon G\to K^\times$ and $a\colon\iota\to K$ with $a\ne0$, \cref{thm:characters}(a) with $X=Y=K^1$
and $M_i=a_i\cdot\id$ gives
\[
\card G\le\card{\{i\in\iota : a_i\ne0\}}\cdot\Bigl|\Bigl\{t\in G : \sum_i\chi_i(t)a_i\ne0\Bigr\}\Bigr|:
\]
the map $s\cdot\id$ of $K^1$ has rank $0$ if $s=0$ and rank $1$ otherwise,
$\sum_i\chi_i(t)M_i=\bigl(\sum_i\chi_i(t)a_i\bigr)\cdot\id$, and $\nu(M)\ge1$, since for $j$ with $a_j\ne0$
and every $U\le K^1$, $M_j(U)=U$ and the value of \cref{def:ncrank} at $U$ is at least
$(1-\dim U)+\dim U=1$.

For the additive group of a finite field, \cref{thm:characters}(a) gives a rank inequality for
convolutions with matrix coefficients.

\begin{corollary}\label{cor:additive-convolution}
Let $F$ be a finite field with $q$ elements, $K$ a field, $W$ a finite-dimensional vector space over $K$,
$\psi\colon F\to K$ an additive character with $\psi\ne1$ and $(q:K)\ne0$, $N\colon F\to\End(W)$, and $T$
a linear map on $F\to W$ with $(T\eta)(u)=\sum_{y\in F}N_y\,\eta(u+y)$ for all $\eta$ and $u$. Then
\[
q\,\nu(N)^2\le\Bigl(\sum_{y\in F}\rk N_y\Bigr)\rk T .
\]
\end{corollary}

\begin{proof}
The additive Fourier transform of functions $F\to W$, which is invertible since $\psi\ne1$ and
$(q:K)\ne0$, gives $\rk T=\sum_{\sigma\in F}\rk\bigl(\sum_y\psi(\sigma y)N_y\bigr)$. Apply
\cref{thm:characters}(a) to the additive group $G$ of $F$, the index type $\iota=F$, the homomorphisms
$\chi_y\colon a\mapsto\psi(ay)$ and the maps $N_y$. The $\chi_y$ are pairwise distinct: if
$\psi(ay)=\psi(ay')$ for all $a$ and $y\ne y'$, then $\psi(a(y-y'))=1$ for all $a$, and as $a(y-y')$ runs
through $F$, $\psi=1$. So
$q\,\nu(N)^2\le\bigl(\sum_y\rk N_y\bigr)\sum_{a\in F}\rk\bigl(\sum_y\psi(ay)N_y\bigr)=\bigl(\sum_y\rk N_y\bigr)\rk T$.
\end{proof}

\section{Harder--Narasimhan filtrations and a pairing inequality}\label{sec:hn}

This section treats the family degrees, filtrations and pairings defined below. Family degrees are
supermodular and have Harder--Narasimhan filtrations (\cref{lem:hn-exist}); the average pairing of such
a filtration with the members of the family is its squared norm, and two filtrations satisfy a
Cauchy--Schwarz inequality (\cref{lem:pairing}); together these give an inequality for two families of
subspaces whose weighted degrees are bounded by a multiple of the dimension
(\cref{prop:pairing-ineq}). The proposition is used in \cref{sec:gauss}, and \cref{lem:pairing} in
\cref{sec:diagonal}.

Throughout, $K$ is a field, $V$ a finite-dimensional vector space over $K$ and $n=\dim V$.

\begin{definition}\label{def:family-degree}
Let $\iota$ be a finite type and $W=(W_i)_{i\in\iota}$ a family of subspaces of $V$. The \emph{family
degree} of $W$ is the function $\deg_W\colon\Sub(V)\to\R$,
\[
\deg_W(X)=\frac1{\card\iota}\sum_{i\in\iota}\dim(W_i\cap X).
\]
\end{definition}

\begin{definition}\label{def:filtration}
Let $P\colon\N\to\Sub(V)$ and $s\colon\N\to\R$, written $P_j$ and $s_j$.
\begin{enumerate}[label=(\alph*)]
\item $(P,s)$ is a \emph{filtration} if $P_0=0$, $P$ is monotone ($P_j\le P_{j'}$ for $j\le j'$),
  $P_n=V$, $s_{j+2}\le s_{j+1}$ for every $j\in\N$, $s_j\ge0$ for every $j\in\N$, and $s_{n+1}=0$.
\item Let $\deg\colon\Sub(V)\to\R$. A filtration $(P,s)$ is a \emph{Harder--Narasimhan filtration} of
  $\deg$ if for every $j\in\N$
  \[
  \deg(P_{j+1})-\deg(P_j)=s_{j+1}\bigl(\dim P_{j+1}-\dim P_j\bigr)
  \]
  (the layer condition), and for every $j\in\N$ and every subspace $X$ with $P_j\le X$
  \[
  \deg(X)-\deg(P_j)\le s_{j+1}\bigl(\dim X-\dim P_j\bigr)
  \]
  (the slope condition).
\end{enumerate}
\end{definition}

\begin{definition}\label{def:pairing}
For $P\colon\N\to\Sub(V)$, $s\colon\N\to\R$ and $X\in\Sub(V)$, the \emph{pairing}
$\pair{P,s}X$ and the \emph{quadratic functional} $\qf{P,s}$ are the real numbers
\[
\pair{P,s}X=\sum_{j=0}^{n-1}s_{j+1}\bigl(\dim(X\cap P_{j+1})-\dim(X\cap P_j)\bigr),\qquad
\qf{P,s}=\sum_{j=0}^{n-1}s_{j+1}^2\bigl(\dim P_{j+1}-\dim P_j\bigr).
\]
For a filtration $(P,s)$ we write $\chn{P,s}=\qf{P,s}$ and call it the \emph{squared norm} of $(P,s)$.
\end{definition}

For $s\colon\N\to\R$ we write $w_j=s_{j+1}-s_{j+2}$ ($j\in\N$); for a filtration $(P,s)$, $w_j\ge0$.

\begin{lemma}\label{lem:hn-exist}
Let $\iota$ be a finite type and $W=(W_i)_{i\in\iota}$ a family of subspaces of $V$.
\begin{enumerate}[label=(\alph*)]
\item $\deg_W(0)=0$.
\item The function $\deg_W$ takes finitely many values.
\item If $X\le Y$, then $\deg_W(X)\le\deg_W(Y)$.
\item $\deg_W(A)+\deg_W(B)\le\deg_W(A+B)+\deg_W(A\cap B)$ for all $A,B\le V$.
\item Let $\deg\colon\Sub(V)\to\R$ take finitely many values and satisfy $\deg(X)\le\deg(Y)$ whenever
  $X\le Y$. Let $m\in\N$ and $B\le V$ with $\dim V-\dim B\le m$. Then there are $P\colon\N\to\Sub(V)$
  and $s\colon\N\to\R$ such that $P_0=B$; $P$ is monotone; $P_j=V$ for every $j\ge m$;
  $s_{j+2}\le s_{j+1}$, $s_j\ge0$ for every $j$; $s_j=0$ for every $j>m$; $s_{j+1}=0$ for every $j$
  with $P_{j+1}=P_j$; and for every $j\in\N$,
  \[
  \deg(P_{j+1})-\deg(P_j)=s_{j+1}(\dim P_{j+1}-\dim P_j)
  \]
  and $\deg(X)-\deg(P_j)\le s_{j+1}(\dim X-\dim P_j)$ for every $X\le V$ with $P_j\le X$.
\item Every $\deg$ as in (e) has a Harder--Narasimhan filtration.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every $W_i\cap0$ is $0$. (b) Each value $\deg_W(X)$ is $k/\card\iota$ with
$k=\sum_i\dim(W_i\cap X)\le\card\iota\dim V$, an integer in a finite range. (c) Termwise,
$W_i\cap X\le W_i\cap Y$. (d) Average the inequalities (G1) of \cref{sec:orbit} for $W_i$, $A$, $B$ over
$i\in\iota$, the empty family giving $0\le0$.

(e) Induction on $m$, for all $B$ at once. If $B=V$ (in particular if $m=0$), take $P_j=V$ and $s_j=0$
for all $j$. Let $m\ge1$ and $B\ne V$. For $X>B$ put $r(X)=(\deg X-\deg B)/(\dim X-\dim B)$; it is a
function of $\deg X$ and $\dim X$, so it takes finitely many values, and $X=V$ is admissible. Choose
$C>B$ maximising $r$, and set $\bar r=r(C)$, which is $\ge0$ since $\deg$ is monotone. Then
$\deg X-\deg B\le\bar r(\dim X-\dim B)$ for every $X\ge B$ (the maximal-slope inequality), with
equality at $C$. Since $\dim C>\dim B$, $\dim V-\dim C\le m-1$; apply the induction hypothesis with
initial space $C$, obtaining $(P',s')$ with $P'_0=C$. If $P'_1=C$, then $s'_1=0$. Otherwise
$C<P'_1$, and subtracting the equality at $C$ from the maximal-slope inequality at $P'_1$ gives, by the
layer identity of $(P',s')$ at $j=0$,
\[
s'_1(\dim P'_1-\dim C)\le\bar r(\dim P'_1-\dim C).
\]
Hence $s'_1\le\bar r$. Now put $P_0=B$, $P_{j+1}=P'_j$, $s_0=s_1=\bar r$ and $s_{j+2}=s'_{j+1}$
($j\in\N$). At $j=0$ the layer identity and the slope condition are the equality at $C$ and the
maximal-slope inequality, $P_1=C\ne B$, and $s_2=s'_1\le s_1$; at $j\ge1$ every condition is that of
$(P',s')$ at $j-1$.

(f) Apply (e) with $m=\dim V$ and $B=0$. The resulting $(P,s)$ has $P_0=0$, is monotone, has
$P_n=V$, $s_{j+2}\le s_{j+1}$, $s\ge0$ and $s_{n+1}=0$, and satisfies the layer and slope conditions; so
it is a Harder--Narasimhan filtration of $\deg$.
\end{proof}

\begin{lemma}\label{lem:pairing}
\begin{enumerate}[label=(\alph*)]
\item For all $s,f\colon\N\to\R$ and $m\in\N$,
  \[
  \sum_{j=0}^{m-1}s_{j+1}(f_{j+1}-f_j)=\sum_{j=0}^{m-1}(s_{j+1}-s_{j+2})f_{j+1}+s_{m+1}f_m-s_1f_0 .
  \]
\item Let $\iota$ be a finite type, $W=(W_i)_{i\in\iota}$ a family of subspaces of $V$ and $(P,s)$ a
  Harder--Narasimhan filtration of $\deg_W$. Then
  \[
  \frac1{\card\iota}\sum_{i\in\iota}\pair{P,s}{W_i}=\chn{P,s},\qquad \pair{P,s}V=\deg_W(V).
  \]
\item If $(P,s)$ is a filtration, then for every $X\le V$
  \[
  \pair{P,s}X=\sum_{j=0}^{n-1}w_j\dim(X\cap P_{j+1}),
  \]
  and for every finite type $\tau$ and family $R=(R_t)_{t\in\tau}$ of subspaces of $V$
  \[
  \frac1{\card\tau}\sum_{t\in\tau}\pair{P,s}{R_t}=\sum_{j=0}^{n-1}w_j\deg_R(P_{j+1}).
  \]
\item Let $\tau$ be a finite type, $R=(R_t)_{t\in\tau}$ a family of subspaces of $V$ and $(Q,u)$ a
  Harder--Narasimhan filtration of $\deg_R$. Then $\deg_R(X)\le\pair{Q,u}X$ for every $X\le V$.
\item Let $(P,s)$ be a filtration, $u\colon\N\to\R$ and $Q\colon\N\to\Sub(V)$ monotone with $Q_0=0$ and
  $Q_n=V$. Then
  \[
  \Bigl(\sum_{j=0}^{n-1}w_j\,\pair{Q,u}{P_{j+1}}\Bigr)^2\le\chn{P,s}\,\qf{Q,u}.
  \]
\item If $P\colon\N\to\Sub(V)$ is monotone, then $\qf{P,s}\ge0$ for every $s\colon\N\to\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $m$. For $m=0$ both sides are $0$. Passing from $m$ to $m+1$ adds
$s_{m+1}(f_{m+1}-f_m)$ on the left and
$(s_{m+1}-s_{m+2})f_{m+1}+s_{m+2}f_{m+1}-s_{m+1}f_m=s_{m+1}(f_{m+1}-f_m)$ on the right.

(b) Exchange the sums over $i$ and $j$. By the layer condition, the $j$-th term of the average is
$s_{j+1}\bigl(\deg_W(P_{j+1})-\deg_W(P_j)\bigr)=s_{j+1}^2(\dim P_{j+1}-\dim P_j)$, the $j$-th term of
$\chn{P,s}$. For $X=V$, $V\cap P_j=P_j$, so by the layer condition the $j$-th term of $\pair{P,s}V$ is
$\deg_W(P_{j+1})-\deg_W(P_j)$; the sum telescopes to $\deg_W(P_n)-\deg_W(P_0)=\deg_W(V)$ by
\cref{lem:hn-exist}(a).

(c) Apply (a) to $s$ and $f_j=\dim(X\cap P_j)$ with $m=n$: here $s_{n+1}=0$ and $f_0=\dim(X\cap0)=0$.
For the second identity insert the first for each $R_t$, exchange the sums over $t$ and $j$ and use
the definition of $\deg_R$.

(d) Since $Q_n=V$, $Q_0=0$ and $\deg_R(0)=0$,
$\deg_R(X)=\sum_{j=0}^{n-1}\bigl(\deg_R(X\cap Q_{j+1})-\deg_R(X\cap Q_j)\bigr)$, and we compare this
sum with $\pair{Q,u}X$ term by term. Fix $j$, so $Q_j\le Q_{j+1}$, and put $Z=Q_j+(X\cap Q_{j+1})$. For
each $t$, the Grassmann identity for $R_t\cap X\cap Q_{j+1}$ and $R_t\cap Q_j$, whose sum lies in
$R_t\cap Z$ and whose intersection lies in $R_t\cap X\cap Q_j$, gives
$\dim(R_t\cap X\cap Q_{j+1})+\dim(R_t\cap Q_j)\le\dim(R_t\cap Z)+\dim(R_t\cap X\cap Q_j)$. Averaging over
$t\in\tau$, the empty family giving $0\le0$,
\[
\deg_R(X\cap Q_{j+1})-\deg_R(X\cap Q_j)\le\deg_R(Z)-\deg_R(Q_j).
\]
By the slope condition at $Q_j\le Z$, the right side is at most $u_{j+1}(\dim Z-\dim Q_j)$, and the
Grassmann identity for $Q_j$ and $X\cap Q_{j+1}$, whose intersection is $X\cap Q_j$, gives
$\dim Z-\dim Q_j=\dim(X\cap Q_{j+1})-\dim(X\cap Q_j)$. So the $j$-th term of the sum is at most the
$j$-th term of $\pair{Q,u}X$.

(e) For $j,k\in\N$ put
\[
e(j,k)=\dim(P_j\cap Q_{k+1})-\dim(P_j\cap Q_k),\qquad c(j,k)=e(j+1,k)-e(j,k).
\]
The Grassmann identity for $P_j\cap Q_{k+1}$ and $P_{j+1}\cap Q_k$, whose sum lies in
$P_{j+1}\cap Q_{k+1}$ and whose intersection lies in $P_j\cap Q_k$, gives $c(j,k)\ge0$. Since $Q_n=V$
and $Q_0=0$, $\sum_{k=0}^{n-1}e(i,k)=\dim P_i$ for every $i$, so the row sums are
$\sum_{k=0}^{n-1}c(j,k)=\dim P_{j+1}-\dim P_j$. Since $P_n=V$ and $P_0=0$, the column sums are
$\sum_{j=0}^{n-1}c(j,k)=e(n,k)-e(0,k)=\dim Q_{k+1}-\dim Q_k$. Part~(a) for $s$ and $f_j=e(j,k)$, with
$s_{n+1}=0$ and $e(0,k)=0$, gives $\sum_{j=0}^{n-1}s_{j+1}c(j,k)=\sum_{j=0}^{n-1}w_j\,e(j+1,k)$ for every
$k$, and by definition $\pair{Q,u}{P_j}=\sum_{k=0}^{n-1}u_{k+1}e(j,k)$. Hence
\[
\sum_{j=0}^{n-1}w_j\,\pair{Q,u}{P_{j+1}}
=\sum_{k=0}^{n-1}u_{k+1}\sum_{j=0}^{n-1}w_j\,e(j+1,k)
=\sum_{j,k=0}^{n-1}\bigl(\sqrt{c(j,k)}\,s_{j+1}\bigr)\bigl(\sqrt{c(j,k)}\,u_{k+1}\bigr).
\]
By the Cauchy--Schwarz inequality for sums over the pairs $(j,k)$, the square of the right side is at
most the product of $\sum_{j,k}c(j,k)s_{j+1}^2$ and $\sum_{j,k}c(j,k)u_{k+1}^2$. By the row sums the
first is $\chn{P,s}$, and by the column sums the second is $\qf{Q,u}$.

(f) Each term $s_{j+1}^2(\dim P_{j+1}-\dim P_j)$ is a square times a nonnegative number.
\end{proof}

\begin{proposition}\label{prop:pairing-ineq}
Let $\iota$ and $\tau$ be finite types, $W=(W_i)_{i\in\iota}$ and $R=(R_t)_{t\in\tau}$ families of
subspaces of $V$, $(P,s)$ a Harder--Narasimhan filtration of $\deg_W$ and $(Q,u)$ a
Harder--Narasimhan filtration of $\deg_R$. Let $a,b,L,J\in\R$ with $a\ge0$, $b\ge0$,
\[
a\deg_W(U)+b\deg_R(U)\le L\dim U\quad\text{for every }U\le V,
\]
$J\le\frac1{\card\tau}\sum_{t\in\tau}\pair{P,s}{R_t}$ and
$J\le\frac1{\card\iota}\sum_{i\in\iota}\pair{Q,u}{W_i}$. Then
\[
4abJ\le L\,\bigl(a\deg_W(V)+b\deg_R(V)\bigr).
\]
\end{proposition}

\begin{proof}
Write $w'_j=u_{j+1}-u_{j+2}$; both $w_j$ and $w'_j$ are nonnegative. Put
\[
x_1=\frac1{\card\tau}\sum_t\pair{P,s}{R_t},\qquad x_2=\frac1{\card\iota}\sum_i\pair{Q,u}{W_i},\qquad
z=\sum_{j=0}^{n-1}w_j\,\pair{Q,u}{P_{j+1}} .
\]
By \cref{lem:pairing}(b) and (c) at $X=V$,
$\sum_jw_j\dim P_{j+1}=\pair{P,s}V=\deg_W(V)$, and likewise $\sum_jw'_j\dim Q_{j+1}=\deg_R(V)$.

First, $a\chn{P,s}+b\,x_1\le L\deg_W(V)$. Indeed, by \cref{lem:pairing}(b) and (c),
$\chn{P,s}=\frac1{\card\iota}\sum_i\pair{P,s}{W_i}=\sum_jw_j\deg_W(P_{j+1})$ and
$x_1=\sum_jw_j\deg_R(P_{j+1})$, so
\[
a\chn{P,s}+b\,x_1=\sum_{j=0}^{n-1}w_j\bigl(a\deg_W(P_{j+1})+b\deg_R(P_{j+1})\bigr)
\le\sum_{j=0}^{n-1}w_j\,L\dim P_{j+1}=L\deg_W(V),
\]
by the hypothesis at $U=P_{j+1}$ multiplied by $w_j\ge0$. In the same way, with the roles of $(W,P,s,a)$
and $(R,Q,u,b)$ exchanged, $b\chn{Q,u}+a\,x_2\le L\deg_R(V)$.

Second, $x_1\le z$: by \cref{lem:pairing}(c), $x_1=\sum_jw_j\deg_R(P_{j+1})$, and
$\deg_R(P_{j+1})\le\pair{Q,u}{P_{j+1}}$ by \cref{lem:pairing}(d).

Third, $2abz\le a^2\chn{P,s}+b^2\chn{Q,u}$. We use that $2y\le A+B$ for real $y$, $A\ge0$, $B\ge0$
with $y^2\le AB$: indeed $(A+B)^2-4y^2\ge(A+B)^2-4AB=(A-B)^2\ge0$ and $A+B\ge0$. Take $y=abz$,
$A=a^2\chn{P,s}$ and $B=b^2\chn{Q,u}$, which are nonnegative by \cref{lem:pairing}(f); then
$y^2=a^2b^2z^2\le AB$ by \cref{lem:pairing}(e), applied to $(P,s)$ and $Q$, $u$ (for the filtration
$(Q,u)$, $\qf{Q,u}=\chn{Q,u}$).

Finally $ab\ge0$, and $J\le x_1\le z$ and $J\le x_2$ give $abJ\le abx_1$, $abJ\le abx_2$ and
$abJ\le abz$. Adding $a$ times the first inequality and $b$ times its counterpart,
\[
4abJ\le ab\,x_1+ab\,x_2+2abz\le a^2\chn{P,s}+ab\,x_1+b^2\chn{Q,u}+ab\,x_2
\le L\,\bigl(a\deg_W(V)+b\deg_R(V)\bigr).
\]
\end{proof}

If moreover $J\ge0$, the same steps give $abJ^2\le\bigl(L\deg_W(V)-bJ\bigr)\bigl(L\deg_R(V)-aJ\bigr)$. Indeed
$a\chn{P,s}\le L\deg_W(V)-bx_1\le L\deg_W(V)-bJ$ and $b\chn{Q,u}\le L\deg_R(V)-aJ$; from $0\le J\le x_1\le z$ and
\cref{lem:pairing}(e), $J^2\le z^2\le\chn{P,s}\chn{Q,u}$; and $a\chn{P,s}$, $b\chn{Q,u}$ are nonnegative by
\cref{lem:pairing}(f), so $abJ^2\le(a\chn{P,s})(b\chn{Q,u})$ is at most the product of the two bounds.

\section{Gauss circulants}\label{sec:gauss}

This section proves \cref{thm:gauss} and its complex case \cref{cor:gauss-complex}. The Gauss-sum
combinations $\sum_\gamma\gs{t\gamma}\psi M_\gamma$ factor through the character matrix $\cmat$, its
transpose and the twist $\tw1$, and this bounds $\nu(M)$ by the dimension of one twisted intersection plus a
correction (\cref{prop:weighted-gauss}). The scalings $\scl c$ carry this intersection to every twist
$\tw a$ with $a\ne0$, so $q-1$ copies of it are bounded by an orbit sum over the additive group of $F$; the
orbit sum is bounded against a Harder--Narasimhan filtration (\cref{prop:orbit-pairing}), and two such
filtrations are paired by \cref{prop:pairing-ineq}. \Cref{prop:orbit-pairing}(a) is used again in
\cref{sec:diagonal}.

\subsection{Preliminary formulas}

\begin{definition}\label{def:character-rep}
Let $V$ be a vector space over $K$, $G$ a group, $\Lambda$ a finite type and
$\chi=(\chi_x)_{x\in\Lambda}$ a family of group homomorphisms $\chi_x\colon G\to K^\times$. The
\emph{character representation} $\crep\chi$ of $G$ on $V^\Lambda=(\Lambda\to V)$ is
\[
\bigl(\crep\chi(t)v\bigr)(x)=\chi_x(t)\,v(x)\qquad(t\in G,\ v\colon\Lambda\to V,\ x\in\Lambda).
\]
\end{definition}

\begin{definition}\label{def:twist}
Let $F$ be a finite field, $\psi\colon F\to K$ an additive character and $V$ a vector space over $K$.
\begin{enumerate}[label=(\alph*)]
\item For $\sigma\in F$, $\msc\psi\sigma\colon F\to K^\times$ is the homomorphism of the additive group of
  $F$ (as the group \texttt{Multiplicative F}) into $K^\times$ given by $\msc\psi\sigma(a)=\psi(a\sigma)$;
  for $x\in F^\times$, $\msc\psi x$ is the same homomorphism for $\sigma=x$.
\item For $a\in F$, the \emph{twist} $\tw a\colon(F^\times\to V)\to(F^\times\to V)$ is
  $\crep\chi(a)$ for the family $\chi=(\msc\psi x)_{x\in F^\times}$, that is,
  $(\tw av)(x)=\psi(ax)\,v(x)$.
\item For $c\in F^\times$, the \emph{scaling} $\scl c\colon(F^\times\to V)\to(F^\times\to V)$ is the linear
  automorphism $(\scl cv)(x)=v(cx)$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:block-map}
Let $V$ be a vector space over $K$ and $\Lambda$, $\Gamma$ types with $\Gamma$ finite.
\begin{enumerate}[label=(\alph*)]
\item For a matrix $A\in K^{\Lambda\times\Gamma}$, the \emph{block map}
  $\blk AV\colon(\Gamma\to V)\to(\Lambda\to V)$ is
  $\bigl((\blk AV)\varphi\bigr)(x)=\sum_{\gamma\in\Gamma}A_{x\gamma}\varphi(\gamma)$.
\item For a finite field $F$, the \emph{character matrix} $\cmat\in K^{F^\times\times\MulChar(F,K)}$ is
  $\cmat_{x,\gamma}=\gamma(x)$.
\end{enumerate}
\end{definition}

The following facts are used in this section and in \cref{sec:diagonal}. For a type $\Lambda$, a vector space
$V$ and a permutation $e$ of $\Lambda$ we write $e^*\colon(\Lambda\to V)\to(\Lambda\to V)$ for the linear
automorphism $e^*v=v\circ e$ (\texttt{LinearEquiv.funCongrLeft}); the scaling $\scl c$ is $e^*$ for the
permutation $x\mapsto cx$ of $F^\times$.

Products. For $A,B\colon\Lambda\to\Sub(V)$ both sides of $\prod_xA_x\cap\prod_xB_x=\prod_x(A_x\cap B_x)$
consist of the $v$ with $v(x)\in A_x\cap B_x$ for every $x$. For a permutation $e$,
$e^*\bigl(\prod_xA_x\bigr)=\prod_xA_{e(x)}$, and $e^*(e_x\otimes w)=e_y\otimes w$ when $e(y)=x$. For finite
$\Lambda$ and finite-dimensional $V$, $v\mapsto(v(x))_x$ identifies $\prod_xA_x$ with the product of the
spaces $A_x$, so $\dim\prod_xA_x=\sum_x\dim A_x$ and $\dim U^\Lambda=\card\Lambda\dim U$. For homomorphisms
$\chi_x\colon G\to K^\times$ every $\prod_xA_x$ is invariant under $\crep\chi$, since
$(\crep\chi(t)v)(x)=\chi_x(t)v(x)$; the formula of \cref{def:character-rep} needs no finiteness of $\Lambda$.
Conversely, let $\Lambda$ and $G$ be finite, $\chi$ injective and $P\le(\Lambda\to V)$ invariant. For
$v\in P$ and $x\in\Lambda$ take $a\colon G\to K$ from \cref{prop:coefficient-spaces}(a) for $x$; then
$\sum_ta(t)\crep\chi(t)v\in P$ has the value $\bigl(\sum_ta(t)\chi_y(t)\bigr)v(y)=\ind{y=x}v(y)$ at $y$, so it
is $e_x\otimes v(x)$. Hence, with $P_x=\{w : e_x\otimes w\in P\}$,
\[
P=\prod_{x\in\Lambda}P_x,
\]
the inclusion $\ge$ because $v=\sum_xe_x\otimes v(x)$.

Twists. Let $F$ be a field, $\psi\colon F\to K$ an additive character and $\msc\psi\sigma$, $\tw a$, $\scl c$
as in \cref{def:twist}, whose formulas need no finiteness of $F$. Every value of $\psi$ is nonzero, since
$\psi(z)\psi(-z)=\psi(0)=1$. If $\psi\ne1$, then $\sigma\mapsto\msc\psi\sigma$ is injective on $F$, and so
on $F^\times$: take $a_0$ with $\psi(a_0)\ne1$; if $\msc\psi x=\msc\psi y$ with $x\ne y$, then
$a=a_0(x-y)^{-1}$ gives $\psi(ay)\psi(a_0)=\psi(ax)=\psi(ay)$, so $\psi(a_0)=1$. For $a\in F$ and
$c\in F^\times$,
\[
\scl c\circ\tw a=\tw{ac}\circ\scl c,\qquad \tw a\circ\tw{-a}=\id,
\]
since $\psi(acx)v(cx)$ is the value of both sides of the first identity at $x$ and $\psi(ax)\psi(-ax)=1$. A linear
automorphism $e$ of a finite-dimensional space with $e(Y)\le Y$ has $e(Y)=Y$, as $\dim e(Y)=\dim Y$. Hence, if
$F$ is finite, $V$ finite-dimensional and $Y,H\le(F^\times\to V)$ are $\scl c$-stable for every $c\in F^\times$,
then for $a,b\in F$ and $c\in F^\times$ with $ac=b$
\[
\dim(\tw aY\cap H)=\dim(\tw bY\cap H),
\]
because the injective map $\scl c$ carries $\tw aY\cap H$ onto $\tw{ac}\scl c(Y)\cap\scl c(H)=\tw bY\cap H$.
Applying the injective map $\tw1$ gives $\dim(\tw{-1}B\cap A)=\dim(B\cap\tw1A)$ for all
$A,B\le(F^\times\to V)$.

Block maps. Let $\Gamma$ be finite and $A\in K^{\Lambda\times\Gamma}$ with $v\mapsto Av$ injective on $K^\Gamma$.
Then $\blk AV$ is injective: if $(\blk AV)\varphi=0$, applying a linear form $f$ of $V$ to the entries gives
$A(f\circ\varphi)=0$, so $f(\varphi(\gamma))=0$ for all $f$ and $\gamma$. Every entry of $(\blk AV)\varphi$ is a
linear combination of the values of $\varphi$, so $(\blk AV)(U^\Gamma)\le U^\Lambda$ for $U\le V$. If moreover
$\Lambda$ is finite, $V$ finite-dimensional and $\card\Lambda=\card\Gamma$, the dimensions
$\card\Gamma\dim U=\card\Lambda\dim U$ agree, so $(\blk AV)(U^\Gamma)=U^\Lambda$ and $\blk AV$ is onto; with the
formulas for products, for $W\colon\Gamma\to\Sub(V)$ and $U\le V$
\[
\dim\Bigl((\blk AV)\Bigl(\prod_\gamma W_\gamma\Bigr)\cap U^\Lambda\Bigr)
=\dim(\blk AV)\Bigl(\prod_\gamma(W_\gamma\cap U)\Bigr)=\sum_{\gamma\in\Gamma}\dim(W_\gamma\cap U).
\]
In the same way, for $B\in K^{\Gamma\times\Lambda}$ with $v\mapsto Bv$ injective and $\card\Gamma=\card\Lambda$, the
bijection $\blk BV$, which maps $U^\Lambda$ onto $U^\Gamma$, carries $(\blk BV)^{-1}\bigl(\prod_tR_t\bigr)\cap U^\Lambda$ onto $\prod_t(R_t\cap U)$, so
\[
\dim\Bigl((\blk BV)^{-1}\Bigl(\prod_tR_t\Bigr)\cap U^\Lambda\Bigr)=\sum_{t\in\Gamma}\dim(R_t\cap U)
\]
for $R\colon\Gamma\to\Sub(V)$. Finally, if $\card m=\card n$ and $v\mapsto A'v$ is injective for
$A'\in K^{m\times n}$, then it is onto, and $v\mapsto A'^{\mathsf T}v$ is injective: if $A'^{\mathsf T}u=0$, then
$u\cdot(A'c)=(A'^{\mathsf T}u)\cdot c=0$ for every $c$, and $A'c=e_x$ gives $u_x=0$.

Quotients. Let $Z\le U\le V$ and $\pi\colon V\to V/Z$ the quotient map. For $W\le V$,
$\pi(W)\cap\pi(U)=\pi(W\cap U)$. The inclusion $\pi(W\cap U)\subseteq\pi(W)\cap\pi(U)$ is immediate. For the
reverse inclusion, suppose that $\pi w=\pi u$ with $w\in W,u\in U$. Then $u-w\in Z\le U$, so $w\in W\cap U$.
If $V$ is finite-dimensional, rank and nullity for $\pi$, $\dim\pi(P)+\dim(P\cap Z)=\dim P$, applied to
$P=W\cap U$ (where $W\cap U\cap Z=W\cap Z$) and to $P=U$, give
\[
\dim(\pi W\cap\pi U)=\dim(W\cap U)-\dim(W\cap Z),\qquad \dim\pi U=\dim U-\dim Z,
\]
and hence, for a finite family $W\colon\iota\to\Sub(V)$ and $\pi W=(\pi W_i)_i$,
\[
\deg_{\pi W}(\pi U)=\deg_W(U)-\deg_W(Z),\qquad \deg_W(V)=\frac1{\card\iota}\sum_i\dim W_i .
\]

The character matrix. Let $F$ be finite. For an additive commutative monoid $A$ and $f\colon F\to A$ with $f(0)=0$, $\sum_{x\in F^\times}f(x)=\sum_{a\in F}f(a)$.
The restrictions of the multiplicative characters to $F^\times$ form an injective family of homomorphisms
$F^\times\to K^\times$, so for each $\gamma_0$ \cref{prop:coefficient-spaces}(a) gives $a\colon F^\times\to K$
with $\sum_xa(x)\gamma(x)=\ind{\gamma=\gamma_0}$; then $v_{\gamma_0}=\sum_xa(x)(\cmat v)_x$ for
$v\in K^{\MulChar(F,K)}$, and $v\mapsto\cmat v$ is injective. For $c\in F^\times$, $W,R\colon\MulChar(F,K)\to\Sub(Y)$,
\[
\scl c\Bigl((\blk\cmat Y)\Bigl(\prod_\gamma W_\gamma\Bigr)\Bigr)\le(\blk\cmat Y)\Bigl(\prod_\gamma W_\gamma\Bigr)
\]
and
\[
\scl c\Bigl((\blk{\cmat^{\mathsf T}}Y)^{-1}\Bigl(\prod_tR_t\Bigr)\Bigr)\le(\blk{\cmat^{\mathsf T}}Y)^{-1}\Bigl(\prod_tR_t\Bigr):
\]
$\scl c(\blk\cmat Y)\varphi=(\blk\cmat Y)\varphi'$ with $\varphi'(\gamma)=\gamma(c)\varphi(\gamma)$, since
$\gamma(cx)=\gamma(x)\gamma(c)$, and, reindexing by $y\mapsto cy$,
$\bigl((\blk{\cmat^{\mathsf T}}Y)\scl cv\bigr)(t)=\sum_yt(y)v(cy)=\sum_yt(c^{-1}y)v(y)
=t(c^{-1})\bigl((\blk{\cmat^{\mathsf T}}Y)v\bigr)(t)$, which lies in $R_t$ when $\bigl((\blk{\cmat^{\mathsf T}}Y)v\bigr)(t)$ does.

\subsection{Orbit sums against a Harder--Narasimhan filtration}

\begin{proposition}\label{prop:orbit-pairing}
Let $K$ be a field and $V$ a finite-dimensional vector space over $K$.
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be a finite group, $\Lambda$ a finite nonempty type and $\chi=(\chi_x)_{x\in\Lambda}$ an injective
  family of group homomorphisms $\chi_x\colon G\to K^\times$; write $tZ=\crep\chi(t)(Z)$ for $t\in G$ and
  $Z\le(\Lambda\to V)$. Let $\mathcal S$ be a set of permutations of $\Lambda$ such that for all
  $x,y\in\Lambda$ some $e\in\mathcal S$ has $e(x)=y$. Let $\iota$ be a finite type with
  $\card\iota=\card\Lambda$, $W\colon\iota\to\Sub(V)$, and $Y,H\le(\Lambda\to V)$ with $e^*(Y)\le Y$ for every
  $e\in\mathcal S$ and
  \[
  \dim(Y\cap U^\Lambda)=\sum_{i\in\iota}\dim(W_i\cap U)\qquad\text{for every }U\le V.
  \]
  Let $(P,s)$ be a Harder--Narasimhan filtration of $\deg_W$. Then
  \[
  \sum_{t\in G}\dim(tY\cap H)\le\card G\sum_{j=0}^{\dim V-1}s_{j+1}\bigl(\dim(H\cap P_{j+1}^\Lambda)
  -\dim(H\cap P_j^\Lambda)\bigr).
  \]
\item Let $F$ be a finite field with $q$ elements and $\psi\colon F\to K$ an additive character with
  $\psi\ne1$. Let $\iota$ and $\tau$ be finite types with $\card\iota=\card{F^\times}$, $W\colon\iota\to\Sub(V)$
  and $R\colon\tau\to\Sub(V)$. Let $Y,H\le(F^\times\to V)$ satisfy $\scl c(Y)\le Y$ and $\scl c(H)\le H$ for
  every $c\in F^\times$, and, for every $U\le V$,
  \[
  \dim(Y\cap U^{F^\times})=\sum_{i\in\iota}\dim(W_i\cap U),\qquad
  \dim(H\cap U^{F^\times})=\sum_{t\in\tau}\dim(R_t\cap U).
  \]
  Let $(P,s)$ be a Harder--Narasimhan filtration of $\deg_W$ and $b\in F$ with $b\ne0$. Then
  \[
  (q-1)\dim(\tw bY\cap H)\le q\sum_{t\in\tau}\pair{P,s}{R_t}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $\rho=\crep\chi$, $n=\dim V$ and $\widetilde P_j=P_j^\Lambda$. We apply \cref{prop:layered} to $\rho$, the
sequence $(\widetilde P_j)_{j\in\N}$, the slopes $s$ and $r=n$. Its hypotheses on the sequence hold: $\widetilde
P_0=0$ and $\widetilde P_n=V^\Lambda$ since $P_0=0$ and $P_n=V$, $j\mapsto\widetilde P_j$ is monotone, every
$\widetilde P_j$ is a product and so invariant, and $s_{j+1}\ge0$. Its conclusion is the claim, and it remains to
prove the layer inequality
\[
\dim(Y\cap R)-\dim(Y\cap\widetilde P_j)\le s_{j+1}\bigl(\dim R-\dim\widetilde P_j\bigr)
\]
for every $j$ and every invariant $R\ge\widetilde P_j$ (the bound $R\le\widetilde P_{j+1}$ is not needed).

Fix $j$, let $\mathcal L$ be the class of invariant $R\ge\widetilde P_j$, which contains $\widetilde P_j$ and is
closed under sums and intersections, and put $f(R)=\dim(Y\cap R)-s_{j+1}\dim R$. The set of values of $f$ is
finite, as it is the image of a function of two natural numbers bounded by $\dim(\Lambda\to V)$, and $f$ is
supermodular, since $\dim(Y\cap R)+\dim(Y\cap R')\le\dim(Y\cap(R+R'))+\dim(Y\cap R\cap R')$ (\cref{sec:orbit})
and $\dim(R+R')+\dim(R\cap R')=\dim R+\dim R'$. By the largest-maximiser argument of \cref{sec:orbit} there is
$R_*\in\mathcal L$ with $f(R)\le f(R_*)$ for every $R\in\mathcal L$ and $R\le R_*$ for every $R\in\mathcal L$
with $f(R)=f(R_*)$. By the formula for invariant subspaces among the preliminary formulas, $R_*=\prod_xB_x$ with $B_x=\{w : e_x\otimes w\in R_*\}$.

Let $e\in\mathcal S$. Then $e^*(Y)=Y$, as $e^*$ is an automorphism with $e^*(Y)\le Y$, and $e^*(R_*)=\prod_x
B_{e(x)}$ is a product containing $e^*(\widetilde P_j)=\widetilde P_j$, so $e^*(R_*)\in\mathcal L$. Since
$Y\cap e^*(R_*)=e^*(Y\cap R_*)$, $f(e^*(R_*))=f(R_*)$, and so $e^*(R_*)\le R_*$. For $x,y\in\Lambda$, $w\in B_x$
and $e\in\mathcal S$ with $e(y)=x$ this gives $e_y\otimes w=e^*(e_x\otimes w)\in R_*$, so $w\in B_y$. Hence all
$B_x$ equal one subspace $B$ ($\Lambda$ is nonempty) and $R_*=B^\Lambda$, with $P_j\le B$ because $\widetilde P_j\le R_*$.

The slope condition of $(P,s)$ at $B\ge P_j$, multiplied by $\card\iota=\card\Lambda>0$, reads
\[
\sum_i\dim(W_i\cap B)-\sum_i\dim(W_i\cap P_j)\le s_{j+1}\bigl(\card\Lambda\dim B-\card\Lambda\dim P_j\bigr).
\]
By the hypothesis on $Y$ the left side is $\dim(Y\cap B^\Lambda)-\dim(Y\cap\widetilde P_j)$, and the right side is
$s_{j+1}(\dim B^\Lambda-\dim\widetilde P_j)$. So $f(R_*)\le f(\widetilde P_j)$, and $f(R)\le f(R_*)\le
f(\widetilde P_j)$ for every $R\in\mathcal L$, which is the layer inequality.

(b) Apply (a) with $G$ the additive group of $F$ (\texttt{Multiplicative F}, of order $q$), $\Lambda=F^\times$,
$\chi=(\msc\psi x)_{x\in F^\times}$, which is injective since $\psi\ne1$, and $\mathcal S=\{x\mapsto cx :
c\in F^\times\}$, for which $e^*=\scl c$; given $x,y\in F^\times$, the permutation $z\mapsto(yx^{-1})z$ sends $x$
to $y$. Here $\crep\chi(a)=\tw a$. By the hypothesis on $H$ the right side of (a) is
$q\sum_js_{j+1}\sum_t\bigl(\dim(R_t\cap P_{j+1})-\dim(R_t\cap P_j)\bigr)=q\sum_t\pair{P,s}{R_t}$
(\cref{def:pairing}). On the left, for $a\ne0$ and $c=a^{-1}b$, the identity for twists and scalings among the preliminary formulas gives
$\dim(\tw aY\cap H)=\dim(\tw bY\cap H)$; there are $q-1$ such $a$, and the term $a=0$ is nonnegative.
\end{proof}

\subsection{A weighted bound}

\begin{proposition}\label{prop:weighted-gauss}
Let $F$ be a finite field with $q$ elements, $K$ a field with $\card{\MulChar(F,K)}=q\tm1$,
$\psi\colon F\to K$ an additive character with $\psi\ne1$, $X$ and $Y$ finite-dimensional vector spaces over
$K$ and $M\colon\MulChar(F,K)\to\Hom(X,Y)$. Put $N_t=\sum_\gamma\gs{t\gamma}\psi M_\gamma$ for
$t\in\MulChar(F,K)$, $S=\sum_\gamma\rk M_\gamma$ and $T=\sum_t\rk N_t$. If $a,b,L$ are positive real numbers with
$qL^2=4ab$, then
\[
L\,\nu(M)\le\frac{aS+bT}{q-1}.
\]
\end{proposition}

With $W_\gamma=\range M_\gamma$ and $R_t=\range N_t$, the pairing inequality \cref{prop:pairing-ineq} needs the
bound $a\deg_W(U)+b\deg_R(U)\le L\dim U$ for every subspace $U$, and the hypotheses give no such bound on $Y$. The proof therefore passes to the quotient $Y/Z$ by a maximiser $Z$
of $a\deg_W+b\deg_R-L\dim$: maximality turns the bound into a property of every subspace of $Y/Z$, and the
part of $\nu(M)$ that is lost, at most $\dim Z$, is paid for by the excess $a\deg_W(Z)+b\deg_R(Z)-L\dim Z\ge0$,
which the degrees of the quotient families no longer contain.

\begin{proof}
All sums over $\gamma$ and $t$ run over $\MulChar(F,K)$. Put $W_\gamma=\range M_\gamma$ and $R_t=\range N_t$. Since
$F$ is a field, $q\ge2$, so $\card{\MulChar(F,K)}=q-1=\card{F^\times}>0$.

The quotient. Let $f(A)=a\deg_W(A)+b\deg_R(A)-L\dim A$ for $A\le Y$. It takes finitely many values, because
$\deg_W$ and $\deg_R$ do (\cref{lem:hn-exist}(b)) and $\dim A\le\dim Y$, and it is supermodular,
$f(A)+f(A')\le f(A+A')+f(A\cap A')$, because $\deg_W$ and $\deg_R$ are (\cref{lem:hn-exist}(d)), $a,b\ge0$ and
$\dim(A+A')+\dim(A\cap A')=\dim A+\dim A'$. By the largest-maximiser argument of \cref{sec:orbit}, applied to
the class of all subspaces, there is $Z\le Y$ with $f(A)\le f(Z)$ for every $A$; in particular $f(Z)\ge f(0)=0$
(\cref{lem:hn-exist}(a)). Let $\pi\colon Y\to Y/Z$ be the quotient map, $W'_\gamma=\pi W_\gamma$ and
$R'_t=\pi R_t$. For $U'\le Y/Z$ and $U=\pi^{-1}(U')\ge Z$, the formulas for quotients and
$\dim U'=\dim U-\dim Z$ turn $f(U)\le f(Z)$ into
\[
a\deg_{W'}(U')+b\deg_{R'}(U')\le L\dim U'\qquad\text{for every }U'\le Y/Z,
\]
and for $U=Y$ they give
\[
\deg_{W'}(Y/Z)=\frac S{q-1}-\deg_W(Z),\qquad \deg_{R'}(Y/Z)=\frac T{q-1}-\deg_R(Z).
\]

The orbit comparison. By \cref{lem:hn-exist}(b),(c),(f), $\deg_{W'}$ and $\deg_{R'}$ have Harder--Narasimhan
filtrations $(P,s)$ and $(Q,u)$. In $F^\times\to Y/Z$ put
\[
Y_0=(\blk\cmat{Y/Z})\Bigl(\prod_\gamma W'_\gamma\Bigr),\qquad
H_0=(\blk{\cmat^{\mathsf T}}{Y/Z})^{-1}\Bigl(\prod_tR'_t\Bigr).
\]
The matrix $\cmat$ has injective action and $\card{F^\times}=\card{\MulChar(F,K)}$, so $\cmat^{\mathsf T}$ has
injective action. By the formulas for the character matrix both $Y_0$ and $H_0$ are $\scl c$-stable for every $c\in F^\times$,
and by the formulas for block maps, for every $U\le Y/Z$,
\[
\dim(Y_0\cap U^{F^\times})=\sum_\gamma\dim(W'_\gamma\cap U),\qquad
\dim(H_0\cap U^{F^\times})=\sum_t\dim(R'_t\cap U).
\]
Let $I=\dim(\tw1Y_0\cap H_0)$. \Cref{prop:orbit-pairing}(b) for $(W',R',Y_0,H_0,(P,s))$ and the element $1$ gives
$(q-1)I\le q\sum_t\pair{P,s}{R'_t}$; for $(R',W',H_0,Y_0,(Q,u))$ and the element $-1$ it gives
$(q-1)\dim(\tw{-1}H_0\cap Y_0)\le q\sum_\gamma\pair{Q,u}{W'_\gamma}$, and $\dim(\tw{-1}H_0\cap Y_0)=I$. Dividing
by $q(q-1)>0$, $J=I/q$ is at most both averages $\frac1{q-1}\sum_t\pair{P,s}{R'_t}$ and
$\frac1{q-1}\sum_\gamma\pair{Q,u}{W'_\gamma}$. \Cref{prop:pairing-ineq} on $Y/Z$ with $W'$, $R'$, $(P,s)$, $(Q,u)$,
$a$, $b$, $L$ and $J$ gives $4ab(I/q)\le L\bigl(a\deg_{W'}(Y/Z)+b\deg_{R'}(Y/Z)\bigr)$. Since $4ab=qL^2$, the left
side is $L^2I$; dividing by $L>0$,
\[
LI\le a\Bigl(\frac S{q-1}-\deg_W(Z)\Bigr)+b\Bigl(\frac T{q-1}-\deg_R(Z)\Bigr).
\]

The rank recovery. Let $c'\colon X\to(\MulChar(F,K)\to Y/Z)$, $c'(x)=(\pi M_\gamma x)_\gamma$. The map
$\tw1\circ(\blk\cmat{Y/Z})$ is injective, and it maps $\range c'$ into $\tw1Y_0\cap H_0$: $c'(x)\in\prod_\gamma
W'_\gamma$, and, since $\gs{t\gamma}\psi=\sum_{y\in F^\times}t(y)\psi(y)\gamma(y)$,
\[
\Bigl((\blk{\cmat^{\mathsf T}}{Y/Z})\,\tw1(\blk\cmat{Y/Z})\,c'(x)\Bigr)(t)
=\sum_{y\in F^\times}t(y)\psi(y)\sum_\gamma\gamma(y)\pi M_\gamma x=\pi N_tx\in R'_t.
\]
Hence $\rk c'\le I$. As $\sum_\gamma M_\gamma(\ker c')\le Z$, the definition of $\nu$ (\cref{def:ncrank}) at
$U=\ker c'$ and $\dim X=\rk c'+\dim\ker c'$ give $\nu(M)\le\rk c'+\dim Z\le I+\dim Z$. With the last display and
$f(Z)\ge0$,
\[
L\,\nu(M)\le L\dim Z+LI\le\frac{aS+bT}{q-1}-\bigl(a\deg_W(Z)+b\deg_R(Z)-L\dim Z\bigr)\le\frac{aS+bT}{q-1}.
\qedhere
\]
\end{proof}

\subsection{Proof of the Gauss-circulant bound}\label{sec:gauss-proof}

\begin{proof}[Proof of \cref{thm:gauss}]
Let $\nu=\nu(M)$, $N_t$, $S$ and $T$ be as in \cref{prop:weighted-gauss}; $S,T,\nu\ge0$ and $q\ge2$. If $S=0$,
then $\sum_\gamma\range M_\gamma=0$, so $\nu\le\dim\sum_\gamma\range M_\gamma=0$ (\cref{sec:ncrank}) and both sides
of the claim are $0$. If $S>0$ and $T=0$, \cref{prop:weighted-gauss} with $a=1$, $b=qS^2$ and $L=2S$ gives
$2S\nu\le S/(q-1)\le S$, so $\nu=0$, $\nu$ being a natural number, and both sides of the claim are $0$. If $S>0$ and $T>0$, let $L=2\sqrt{ST/q}$, so that
$qL^2=4ST$; \cref{prop:weighted-gauss} with $a=T$ and $b=S$ gives $(q-1)L\nu\le2ST$. Squaring both nonnegative sides, multiplying by
$q$ and using $qL^2=4ST$, $(q-1)^2\nu^2\cdot4TS\le qST\cdot4TS$, and dividing by $4TS>0$ gives
$(q-1)^2\nu^2\le qST$.
\end{proof}

If $F$ is a finite field, $K$ a field with $\card{\MulChar(F,K)}=1$ and $\psi\colon F\to K$
an additive character with $\psi\ne1$, then $\nu(M)^2=\bigl(\sum_\gamma\rk M_\gamma\bigr)\sum_t
\rk\bigl(\sum_\gamma\gs{t\gamma}\psi M_\gamma\bigr)$ for all finite-dimensional $X$, $Y$ and every family $M$ of
linear maps $X\to Y$ indexed by $\MulChar(F,K)$. Indeed the only character is $1$, $\gs1\psi=-1$, so both sums
have the single term $\rk M_1=\rk(-M_1)$, and $\nu(M)=\rk M_1$ for a family with one member.

The case $X=Y=K$ of \cref{thm:gauss} is a statement about scalar coefficients.

\begin{corollary}\label{cor:scalar-gauss}
Let $F$ be a finite field with $q$ elements, $K$ a field with $\card{\MulChar(F,K)}=q\tm1$ and
$\psi\colon F\to K$ an additive character with $\psi\ne1$. For $a\colon\MulChar(F,K)\to K$ write
$n_1(a)=\card{\{\gamma : a_\gamma\ne0\}}$ and
$n_2(a)=\card{\{t\in\MulChar(F,K) : \sum_\gamma\gs{t\gamma}\psi a_\gamma\ne0\}}$.
\begin{enumerate}[label=(\alph*)]
\item If $a\ne0$, then $(q-1)^2\le q\,n_1(a)\,n_2(a)$ in $\R$, and $q-1\le n_1(a)\,n_2(a)$ in $\N$.
\item For every $\gamma_0\in\MulChar(F,K)$ and $a_\gamma=\ind{\gamma=\gamma_0}$, $n_1(a)=1$, $n_2(a)=q-1$ and
  $q-1=n_1(a)\,n_2(a)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) For $X=Y=K^1$ and $M_\gamma=a_\gamma\cdot\id$, $\rk M_\gamma=\ind{a_\gamma\ne0}$, the combination
$\sum_\gamma\gs{t\gamma}\psi M_\gamma$ is $\bigl(\sum_\gamma\gs{t\gamma}\psi a_\gamma\bigr)\cdot\id$, and
$\nu(M)\ge1$ since $a\ne0$; so $(q-1)^2\le(q-1)^2\nu(M)^2$, and \cref{thm:gauss} bounds the right side by $q$ times
the two counts. If $n=n_1(a)n_2(a)\le q-2$, then $qn\le q(q-2)=(q-1)^2-1$, against the first inequality; so
$n\ge q-1$.

(b) The first count is $1$. Every Gauss sum is nonzero: $\gs1\psi=-1$, and for $\chi\ne1$,
$\gs\chi\psi\gs{\chi^{-1}}\psi=\chi(-1)q$, where $(q:K)\ne0$ because otherwise $\chr K=\chr F=p$ and
$(\psi(x)-1)^p=\psi(px)-1=0$ for every $x$, so $\psi=1$. Hence $\sum_\gamma\gs{t\gamma}\psi a_\gamma=\gs{t\gamma_0}\psi\ne0$
for every $t$, and the second count is $\card{\MulChar(F,K)}=q-1$.
\end{proof}

Over $\C$ the inequality of \cref{thm:gauss} also follows from \cref{thm:incoherent}, with the normalised Gauss
sums as random coefficients on the group of multiplicative characters.

\begin{corollary}\label{cor:gauss-complex}
Let $F$ be a finite field with $q$ elements, $\psi\colon F\to\C$ an additive character with $\psi\ne1$,
$k,l\in\N$ and $M=(M_\gamma)_{\gamma\in\MulChar(F,\C)}$ with $M_\gamma\in\C^{l\times k}$. Then
\[
(q-1)^2\,\nu(M)^2\le q\Bigl(\sum_\gamma\rk M_\gamma\Bigr)\sum_t\rk\Bigl(\sum_\gamma\gs{t\gamma}\psi M_\gamma\Bigr),
\]
where $t$ and $\gamma$ run over $\MulChar(F,\C)$.
\end{corollary}

\begin{proof}
Write $N=\card{\MulChar(F,\C)}$. Since $\C$ contains a primitive root of unity of every order, $N=q-1$.
Index the family by $\nset N$ through a bijection $\nset N\to\MulChar(F,\C)$; this changes neither
$\nu(M)$ nor the sums. Let $\Omega=\MulChar(F,\C)$ with the uniform probability measure and
$d_\gamma(t)=\gs{t\gamma}\psi/\sqrt q$.

Step 1: $\abs{d_\gamma}\le1$. For a nontrivial character $\chi$, $\gs\chi\psi\overline{\gs\chi\psi}=q$
because $\psi\ne1$, so $\abs{\gs\chi\psi}^2=q$; for the trivial character $\gs1\psi=-1$. Hence
$\abs{\gs\chi\psi}\le\sqrt q$ for every $\chi$.

Step 2: $\E\abs{d_\gamma}^2=1-1/q$. By Step 1, $\sum_u\abs{\gs u\psi}^2=(N-1)q+1=Nq+1-q$, and $t\mapsto t\gamma$
is a bijection of $\MulChar(F,\C)$, so $\E\abs{d_\gamma}^2=(Nq+1-q)/(Nq)=1-1/q$ as $N=q-1$.

Step 3: $\E d_\gamma\overline{d_{\gamma'}}=0$ for $\gamma\ne\gamma'$. Expanding both Gauss sums,
$\sum_t\gs{t\gamma}\psi\overline{\gs{t\gamma'}\psi}=\sum_{x,y}\gamma(x)\psi(x)\overline{\gamma'(y)\psi(y)}
\sum_tt(x)\overline{t(y)}$. The inner sum is $N$ if $x=y\ne0$ and $0$ otherwise. Since
$\psi(x)\overline{\psi(x)}=1$ and $\gamma(x)\overline{\gamma'(x)}=(\gamma\gamma'^{-1})(x)$, the whole sum is
$N\sum_x(\gamma\gamma'^{-1})(x)$, where the term $x=0$ vanishes, and this is $0$ because
$\gamma\gamma'^{-1}\ne1$.

Step 4. \Cref{thm:incoherent} with $\eta=1/q$ and $\mu=0$ gives
$(1-1/q)\nu(M)^2/S\le N^{-1}\sum_t\rk\sum_\gamma d_\gamma(t)M_\gamma$, where $S=\sum_\gamma\rk M_\gamma$, and
$\sum_\gamma d_\gamma(t)M_\gamma=q^{-1/2}\sum_\gamma\gs{t\gamma}\psi M_\gamma$ has the same rank as
$\sum_\gamma\gs{t\gamma}\psi M_\gamma$. If $S=0$, every $M_\gamma$ is $0$, so $\nu(M)=0$ (take $U=\C^k$ in
\cref{def:ncrank}) and the claim is $0\le0$. If $S>0$, multiplying by $NqS$ and using $(1-1/q)Nq=(q-1)^2$
gives the claim.
\end{proof}

Since $\card{\MulChar(F,\C)}=q-1$, \cref{cor:gauss-complex} is also \cref{thm:gauss} for $K=\C$, $X=\C^k$, $Y=\C^l$
and the maps $v\mapsto M_\gamma v$.

\section{The Heisenberg application}\label{sec:heisenberg}

This section proves \cref{thm:diagonal}. A Fourier transform in the first and the third coordinate of $F^3$
turns the convolution by $\hs cAB$ into a direct sum of $q^2$ operators on $F\to K^b$; those with frequency
$\lambda=0$ in the central coordinate and $\rho$ in the first are translation-invariant and are split by a second
Fourier transform into the $q$ matrices $1+\cs A(\rho)+\cs B(\sigma)$, $\sigma\in F$, and those with $\lambda\ne0$ are all conjugate to the fibre operator $\fib\lambda$. This gives an
exact formula for the rank (\cref{thm:rank-formula}), and \cref{sec:diagonal} bounds the kernels that it
contains.

\begin{definition}\label{def:heisenberg}
Let $F$ be a commutative ring and $K$ a commutative ring.
\begin{enumerate}[label=(\alph*)]
\item The \emph{Heisenberg product} and \emph{inverse} on $F^3=F\times F\times F$ are
  \[
  (r,s,t)(x,y,z)=(r+x,\ s+y,\ t+z+sx),\qquad (r,s,t)^{-1}=(-r,\ -s,\ -t+sr).
  \]
\item For $b\in\N$ and $f\colon F^3\to K^{b\times b}$, the \emph{convolution matrix} $\Tc f$ is the
  matrix indexed by $(F^3\times\nset b)\times(F^3\times\nset b)$ with entries
  \[
  (\Tc f)_{(h,i),(h',i')}=f(h^{-1}h')_{i,i'}\qquad(h,h'\in F^3,\ i,i'\in\nset b).
  \]
\item Let $b\in\N$, $c\colon\nset b\to F$ and
  $A,B\colon F\to K^{b\times b}$. The kernel $\hs cAB\colon F^3\to K^{b\times b}$ is
  \[
  \hs cAB(x,y,z)=\ind{x=0\wedge y=0}\diag_i\bigl(\ind{z=c_i}\bigr)+\ind{y=0\wedge z=0}A_x
  +\ind{x=0\wedge z=0}B_y,
  \]
  where $\ind p M$ is $M$ if $p$ holds and the zero matrix otherwise. At the identity $(0,0,0)$ all
  three terms are present, so $\hs cAB(0,0,0)=\diag_i(\ind{c_i=0})+A_0+B_0$.
\end{enumerate}
\end{definition}

From here on in this section $F$ is a finite field with $q$ elements, $K$ a field, $b\in\N$,
$c\colon\nset b\to F$, $A,B\colon F\to K^{b\times b}$ and $\psi\colon F\to K$ an additive character, and
$V=K^b$. A matrix in $K^{b\times b}$ standing where a linear map is meant acts by $v\mapsto Mv$.

\begin{definition}\label{def:heisenberg-parts}
\begin{enumerate}[label=(\alph*)]
\item The \emph{central part} at $t\in F$ is $\cpart ct=\diag_i\bigl(\ind{t=c_i}\bigr)\in K^{b\times b}$.
\item The \emph{character sum} of $A$ at $u\in F$ is $\cs A(u)=\sum_{x\in F}\psi(ux)A_x$, and
  likewise $\cs B(u)=\sum_{y\in F}\psi(uy)B_y$.
\item The \emph{central character} at $\lambda\in F$ is $\cchar\lambda=\diag_i\bigl(\psi(\lambda c_i)\bigr)$.
\item The \emph{fibre operator} at $\lambda\in F$ is the linear map $\fib\lambda$ on $F\to V$,
  \[
  (\fib\lambda\eta)(u)=\bigl(\cchar\lambda+\cs A(u)\bigr)\eta(u)+\sum_{y\in F}B_y\,\eta(u+\lambda y),
  \]
  and $z_\lambda=\rk\fib\lambda$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:graphs}
For a vector space $W$ over $K$ and a linear map $f\colon W\to W$, the \emph{graph} of $f$ is
$\gr f=\{(v,fv) : v\in W\}\le W\times W$, the range of $v\mapsto(v,fv)$. In the setting above,
\[
\gfam u=\gr{\cs A(u)}\quad(u\in F),\qquad
\sgr\lambda\sigma=\gr{-\bigl(\cchar\lambda+\cs B(\sigma)\bigr)}\quad(\lambda,\sigma\in F),
\]
subspaces of $V\times V$.
\end{definition}

\subsection{The rank of a Heisenberg convolution}

\begin{theorem}\label{thm:rank-formula}
Let $F$ be a finite field with $q$ elements, $K$ a field and $\psi\colon F\to K$ an additive character with
$\psi\ne1$ and $(q:K)\ne0$. For every $b\in\N$, $c\colon\nset b\to F$ and $A,B\colon F\to K^{b\times b}$,
with $\cs A$, $\cs B$ and $z_\lambda=\rk\fib\lambda$ formed with $\psi$ as in \cref{def:heisenberg-parts},
\[
\rk\Tc{\hs cAB}=\sum_{\rho\in F}\sum_{\sigma\in F}\rk\bigl(1+\cs A(\rho)+\cs B(\sigma)\bigr)
+q\sum_{\lambda\in F\setminus\{0\}}z_\lambda .
\]
\end{theorem}

\begin{proof}
Two facts on ranks are used throughout: composing a linear map with linear isomorphisms on either side does not
change its rank, and for finitely many linear maps $T_a$ the map $\bigoplus_aT_a\colon(v_a)_a\mapsto(T_av_a)_a$
has rank $\sum_a\rk T_a$, since its range is the product of the ranges. For finite $I$ and $P\in K^{J\times I}$,
$\blk PW$ is the block map of \cref{def:block-map}(a); $(\blk PW)(\blk QW)=\blk{(PQ)}W$ and $\blk1W=\id$, so
$\blk PW$ is a linear isomorphism with inverse $\blk QW$ when $PQ=1$ and $QP=1$.

From the matrix to an operator. Identify $K^{F^3\times\nset b}$ with $F^3\to V$, and let $f=\hs cAB$. Then $\Tc f$
becomes the operator $\mathcal C$ with $(\mathcal C\varphi)(h)=\sum_{h'}f(h^{-1}h')\varphi(h')=\sum_gf(g)\varphi(hg)$,
by the bijection $g\mapsto hg$, for which $h^{-1}(hg)=g$. The kernel $f$ is supported on the centre and the two
axes, and for $h=(r,s,t)$, $h(0,0,\tau)=(r,s,t+\tau)$, $h(x,0,0)=(r+x,s,t+sx)$ and $h(0,y,0)=(r,s+y,t)$; so
\[
(\mathcal C\varphi)(r,s,t)=\sum_{\tau\in F}\cpart c\tau\,\varphi(r,s,t+\tau)+\sum_{x\in F}A_x\,\varphi(r+x,s,t+sx)
+\sum_{y\in F}B_y\,\varphi(r,s+y,t),
\]
and $\rk\Tc f=\rk\mathcal C$.

Fourier matrices. Let $\mathcal F\in K^{F\times F}$, $\mathcal F_{\sigma s}=\psi(-\sigma s)$, and, since $(q:K)\ne0$,
$\mathcal F^-_{s\sigma}=(q:K)^{-1}\psi(\sigma s)$. For $a\ne0$ the sum $S=\sum_x\psi(xa)=\sum_x\psi(x)$, $x\mapsto xa$ being a bijection, satisfies
$\psi(x_0)S=\sum_x\psi(x_0+x)=S$ for an $x_0$ with $\psi(x_0)\ne1$, so
\begin{equation}\label{eq:fourier-sum}
\sum_{x\in F}\psi(xa)=(q:K)\,\ind{a=0}\qquad(a\in F),
\end{equation}
and therefore, the entries of the two products being $(q:K)^{-1}\sum_s\psi(s(\sigma'-\sigma))$ and
$(q:K)^{-1}\sum_\sigma\psi(\sigma(s-s'))$,
\begin{equation}\label{eq:fourier-inverse}
\mathcal F\mathcal F^-=1,\qquad\mathcal F^-\mathcal F=1 .
\end{equation}
For a vector space $W$, $M_0\in\End(W)$, $N\colon F\to\End(W)$ and $\mu\in F$, let $\Theta_{M_0,N,\mu}$ be the
operator $(\Theta_{M_0,N,\mu}\eta)(u)=M_0\eta(u)+\sum_yN_y\eta(u+\mu y)$ on $F\to W$. Substituting $u\mapsto u-\mu y$
and using $\mathcal F_{\sigma,u-\mu y}=\psi(\sigma\mu y)\mathcal F_{\sigma u}$,
\begin{equation}\label{eq:fourier-conj}
(\blk{\mathcal F}W)\circ\Theta_{M_0,N,\mu}=\Bigl(\bigoplus_{\sigma\in F}\Bigl(M_0+\sum_{y\in F}\psi(\sigma\mu y)N_y\Bigr)\Bigr)
\circ(\blk{\mathcal F}W),
\end{equation}
so, for finite-dimensional $W$, $\rk\Theta_{M_0,N,\mu}=\sum_\sigma\rk\bigl(M_0+\sum_y\psi(\sigma\mu y)N_y\bigr)$ by
\eqref{eq:fourier-inverse} and the facts on ranks.

The frequency calculation. Let $\mathcal F_3=\mathcal F\otimes(1\otimes\mathcal F)\in K^{F^3\times F^3}$, a Kronecker
product with entry $\mathcal F_{\rho r}\ind{s=s'}\mathcal F_{\lambda t}$ at $((\rho,s,\lambda),(r,s',t))$; by
\eqref{eq:fourier-inverse} it is invertible with inverse $\mathcal F^-\otimes(1\otimes\mathcal F^-)$, and
$\bigl((\blk{\mathcal F_3}V)\Phi\bigr)(\rho,s,\lambda)=\sum_r\sum_t\mathcal F_{\rho r}\mathcal F_{\lambda t}\Phi(r,s,t)$.
Apply this to the three terms of $\mathcal C\varphi$. In the central term the substitution $t\mapsto t-\tau$ gives the
factor $\psi(\lambda\tau)$, and $\sum_\tau\psi(\lambda\tau)\cpart c\tau=\cchar\lambda$. In the first axis term,
$r\mapsto r-x$ and $t\mapsto t-sx$ give the factor $\psi(\rho x)\psi(\lambda sx)=\psi((\rho+\lambda s)x)$, whose sum
against $A_x$ is $\cs A(\rho+\lambda s)$: the twist $t+sx$ of the Heisenberg product becomes the shift
$\rho\mapsto\rho+\lambda s$ of the frequency. The second axis term keeps its form. Hence
$(\blk{\mathcal F_3}V)\circ\mathcal C=\widetilde{\mathcal C}\circ(\blk{\mathcal F_3}V)$ and
$\rk\mathcal C=\rk\widetilde{\mathcal C}$, where
\[
(\widetilde{\mathcal C}\xi)(\rho,s,\lambda)=\bigl(\cchar\lambda+\cs A(\rho+\lambda s)\bigr)\xi(\rho,s,\lambda)
+\sum_{y\in F}B_y\,\xi(\rho,s+y,\lambda).
\]

The blocks. For fixed $(\rho,\lambda)$, $\widetilde{\mathcal C}$ acts on $s\mapsto\xi(\rho,s,\lambda)$ by the operator
$(\beta_{\rho,\lambda}\eta)(s)=\bigl(\cchar\lambda+\cs A(\rho+\lambda s)\bigr)\eta(s)+\sum_yB_y\eta(s+y)$ on
$F\to V$. Regrouping $F^3\to V$ as $F^2\to(F\to V)$, $\widetilde{\mathcal C}$ is conjugate to
$\bigoplus_{(\rho,\lambda)}\beta_{\rho,\lambda}$, so $\rk\widetilde{\mathcal C}=\sum_\rho\sum_\lambda\rk\beta_{\rho,\lambda}$.
For $\lambda=0$, $\cchar0=1$ since $\psi(0)=1$, so $\beta_{\rho,0}=\Theta_{1+\cs A(\rho),B,1}$, and
\eqref{eq:fourier-conj} gives $\rk\beta_{\rho,0}=\sum_\sigma\rk\bigl(1+\cs A(\rho)+\cs B(\sigma)\bigr)$. For
$\lambda\ne0$, $s\mapsto\rho+\lambda s$ is a bijection of $F$, and $R\zeta=\zeta(\rho+\lambda\,\cdot)$ is a linear
automorphism of $F\to V$ with $\beta_{\rho,\lambda}R=R\fib\lambda$, since $\rho+\lambda(s+y)=(\rho+\lambda s)+\lambda y$;
hence $\rk\beta_{\rho,\lambda}=z_\lambda$. So
$\sum_\lambda\rk\beta_{\rho,\lambda}=\sum_\sigma\rk\bigl(1+\cs A(\rho)+\cs B(\sigma)\bigr)+\sum_{\lambda\ne0}z_\lambda$
for every $\rho$, and summing over the $q$ values of $\rho$ gives the formula.
\end{proof}

\subsection{Diagonal central shifts}\label{sec:diagonal}
The rank formula expresses the nullity as
\[
\sum_{\rho,\sigma}\dim\ker\bigl(1+\cs A(\rho)+\cs B(\sigma)\bigr)+q\sum_{\lambda\ne0}\dim\ker\fib\lambda .
\]
We bound both contributions using the same filtration. Each kernel of the first kind has the dimension of the
intersection of a graph $\gfam\rho$ with a shifted graph $\sgr0\sigma$, and each $\dim\ker\fib\lambda$ is bounded by pairings of the
shifted graphs $\sgr\lambda\sigma$ with a Harder--Narasimhan filtration of the family $(\gfam u)_{u\in F}$
(\cref{prop:fiber-kernels}). When every shift $c_i$ is nonzero, a shear carries the shifted graphs
$\sgr\lambda\sigma$, $\lambda\in F$, to the images of the antidiagonal under a representation of the additive group
of $F$ whose invariant subspaces split (\cref{prop:antidiagonal}), and this bounds the total by one half.

For vector spaces $M,N$ and a linear map $f\colon M\to N$ we also write $\gr f=\{(v,fv):v\in M\}\le M\times N$, the range of $v\mapsto(v,fv)$.

\begin{theorem}\label{thm:diagonal-field}
Let $F$ be a finite field with $q$ elements, $K$ a field and $\psi\colon F\to K$ an additive character with
$\psi\ne1$ and $(q:K)\ne0$. For every $b\in\N$, every $c\colon\nset b\to F$ with $c_i\ne0$ for every $i$ and all
$A,B\colon F\to K^{b\times b}$,
\[
q^3b\le2\rk\Tc{\hs cAB} .
\]
\end{theorem}

The theorem is proved in \cref{sec:diagonal-proof}. It applies to every field whose characteristic differs from
that of $F$, after an extension of the field of coefficients.

\begin{corollary}\label{cor:half-any-characteristic}
Let $F$ be a finite field with $q$ elements and $K$ a field with $\chr K\ne\chr F$. For every $b\in\N$, every
$c\colon\nset b\to F$ with $c_i\ne0$ for every $i$ and all $A,B\colon F\to K^{b\times b}$,
\[
q^3b\le2\rk\Tc{\hs cAB} .
\]
\end{corollary}

\begin{proof}
Let $p=\chr F$, a prime. Since $\chr K\ne p$ and $\chr K$ is $0$ or a prime, $(p:K)\ne0$, and so $(q:K)\ne0$, as $q$
is a power of $p$. Mathlib provides, when $\chr K\ne\chr F$, a cyclotomic extension $L$ of $K$, with inclusion
$\phi\colon K\to L$, and an additive character $\psi\colon F\to L$ such that $x\mapsto\psi(ax)$ is not the constant
$1$ for any $a\ne0$ (\texttt{AddChar.FiniteField.primitiveChar}); for $a=1$ this says $\psi\ne1$, and
$(q:L)=\phi((q:K))\ne0$.

For a matrix $M$ over $K$ let $M^\phi$ be the matrix with entries $\phi(M_{ij})$. Then $\rk M^\phi=\rk M$ for every
square $M$: there are invertible $X,Y$ with $XMY$ diagonal with $\rk M$ entries $1$ and all others $0$; $X^\phi$ and
$Y^\phi$ are invertible, as $\det(X^\phi)=\phi(\det X)$, $(XMY)^\phi=X^\phi M^\phi Y^\phi$, and the injective $\phi$
keeps the number of nonzero diagonal entries. Moreover $(\hs cAB(g))^\phi=\hs c{A^\phi}{B^\phi}(g)$ for every
$g\in F^3$, with $A^\phi_x=(A_x)^\phi$ and $B^\phi_y=(B_y)^\phi$, since $\phi(0)=0$, $\phi(1)=1$ and $\phi$ is
additive; hence $(\Tc{\hs cAB})^\phi=\Tc{\hs c{A^\phi}{B^\phi}}$. By \cref{thm:diagonal-field} over $L$,
$q^3b\le2\rk\Tc{\hs c{A^\phi}{B^\phi}}=2\rk(\Tc{\hs cAB})^\phi=2\rk\Tc{\hs cAB}$.
\end{proof}

\subsubsection{Graphs and the antidiagonal}

Let $\varrho$ be the representation of the additive group of $F$ on $V\times V$ given by
$\varrho(a)(x_1,x_2)=(x_1,\cchar ax_2)$; it is a representation since $\cchar0=1$ and
$\cchar{a+a'}=\cchar a\cchar{a'}$. For $a\in F$ and $W\le V\times V$ we write $aW=\varrho(a)(W)$, and invariance
refers to $\varrho$. For $T\in\End(V)$ the shear $\mathrm{sh}_T$ is the linear automorphism $(x,y)\mapsto(x,y+Tx)$ of
$V\times V$, with inverse $(x,y)\mapsto(x,y-Tx)$.

\begin{proposition}\label{prop:antidiagonal}
Let $\Delta^-=\gr{-\id}=\{(v,-v):v\in V\}\le V\times V$ be the antidiagonal.
\begin{enumerate}[label=(\alph*)]
\item Let $\psi\ne1$, $(q:K)\ne0$ and $c_i\ne0$ for every $i$. If $R\le V\times V$ is invariant and
  $x=(x_1,x_2)\in R$, then $(x_1,0)\in R$.
\item Under the hypotheses of (a), $2\dim(\Delta^-\cap R)\le\dim R$ for every invariant $R\le V\times V$.
\item For every $B'\in K^{b\times b}$ and $\lambda\in F$,
  $\mathrm{sh}_{B'}\bigl(\gr{-(\cchar\lambda+B')}\bigr)=\lambda\,\Delta^-$.
\item Under the hypotheses of (a), for every $B'\in K^{b\times b}$ and every $W\le V\times V$,
  \[
  2\sum_{\lambda\in F}\dim\bigl(\gr{-(\cchar\lambda+B')}\cap W\bigr)\le q\dim W .
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Put $y=(q:K)^{-1}\sum_{a\in F}\varrho(a)x\in R$. Its first coordinate is $x_1$, and its second has the entry
$(q:K)^{-1}\bigl(\sum_a\psi(ac_i)\bigr)(x_2)_i=0$ at $i$, by \eqref{eq:fourier-sum} in the proof of
\cref{thm:rank-formula}, since $c_i\ne0$. Hence $y=(x_1,0)$.

(b) Let $R_1=R\cap(V\times0)$, $R_2=R\cap(0\times V)$ and $D=\Delta^-\cap R$. By (a), every $x\in R$ is
$(x_1,0)+(0,x_2)$ with both terms in $R$, so $R=R_1+R_2$; and $D\cap R_1=D\cap R_2=0$, since $(v,-v)$ lies in
$V\times0$ or $0\times V$ only for $v=0$. Hence $\dim D+\dim R_1\le\dim R$, $\dim D+\dim R_2\le\dim R$ and
$\dim R\le\dim R_1+\dim R_2$, and adding gives $2\dim D\le\dim R$.

(c) Both sides are ranges of maps $V\to V\times V$, of $v\mapsto\mathrm{sh}_{B'}(v,-(\cchar\lambda+B')v)$ and of
$v\mapsto\varrho(\lambda)(v,-v)$, and these agree: $-(\cchar\lambda+B')v+B'v=\cchar\lambda(-v)$.

(d) Write $\mathrm{sh}=\mathrm{sh}_{B'}$. \Cref{prop:one-slope} for $\varrho$, the subspaces $0$, $\Delta^-$,
$\mathrm{sh}(W)$ (in the roles of $B$, $A$, $H$) and $s=1/2$, whose hypothesis is (b), gives
$\sum_\lambda\dim\bigl(\lambda\Delta^-\cap\mathrm{sh}(W)\bigr)\le\frac q2\dim W$. By (c) and the injectivity of
$\mathrm{sh}$, $\dim\bigl(\gr{-(\cchar\lambda+B')}\cap W\bigr)=\dim\bigl(\lambda\Delta^-\cap\mathrm{sh}(W)\bigr)$ for
every $\lambda$.
\end{proof}

\subsubsection{Kernels of the fibre operators}

We write $\deg_\Gamma$ for the family degree of \cref{def:family-degree} of the family
$(\gfam u)_{u\in F}$ of subspaces of $V\times V$.

\begin{proposition}\label{prop:fiber-kernels}
Let $\psi\ne1$ and $(q:K)\ne0$, and let $(P,s)$ be a Harder--Narasimhan filtration of $\deg_\Gamma$. Then for
every $\lambda\in F$ with $\lambda\ne0$,
\[
\dim\ker\fib\lambda\le\sum_{\sigma\in F}\pair{P,s}{\sgr\lambda\sigma} .
\]
\end{proposition}

The proof compares two symmetries of $F\to V\times V$. The Fourier transform $e$ in the variable $u$ turns
multiplication by the characters $u\mapsto\psi(-tu)$, which preserves the product $Y_0=\prod_u\gfam u$ of graphs,
into the translations $\sigma\mapsto\sigma+t$ of the frequency, so $Y=e(Y_0)$ is stable under translations and
meets every constant product $U^F$ in the dimension $\sum_u\dim(\gfam u\cap U)$. The subspace $H$ of the
transformed fibre equation is a product over the frequencies, so it is stable under the characters
$\msc\psi\sigma$ acting coordinatewise. \Cref{prop:orbit-pairing}(a) needs these two properties of $Y$ and
none of $H$: it bounds the orbit sum of $Y$ against $H$ by pairings with the filtration of the graphs, and the
invariance of $H$ makes that orbit sum $q\dim(Y\cap H)$.

\begin{proof}
Let $e=\blk{\mathcal F}{(V\times V)}$; by \eqref{eq:fourier-inverse} in the proof of \cref{thm:rank-formula} it is a
linear automorphism of $F\to V\times V$, and it acts on the two coordinates separately: $(ex)(\sigma)$ is the pair of
the values at $\sigma$ of $\blk{\mathcal F}V$ applied to $u\mapsto x(u)_1$ and to $u\mapsto x(u)_2$. Put
\[
Y_0=\prod_{u\in F}\gfam u,\qquad Y=e(Y_0),\qquad H=\prod_{\sigma\in F}\sgr\lambda{\sigma\lambda},
\]
let $T=\Theta_{\cchar\lambda,B,\lambda}$ (as in the proof of \cref{thm:rank-formula}), so that
$(T\eta)(u)=\cchar\lambda\eta(u)+\sum_yB_y\eta(u+\lambda y)$, and define $\Phi,\Psi\colon(F\to V)\to(F\to V\times V)$
by $(\Phi\eta)(u)=(\eta(u),-(T\eta)(u))$ and $(\Psi\eta)(u)=(\eta(u),\cs A(u)\eta(u))$.

Step 1: $\Psi$ is injective and $\Psi(\ker\fib\lambda)\le Y_0\cap\range\Phi$. Injectivity is clear from the first
coordinate. For $\eta\in\ker\fib\lambda$, $(\Psi\eta)(u)\in\gfam u$ for every $u$, and
$0=(\fib\lambda\eta)(u)=(T\eta)(u)+\cs A(u)\eta(u)$, so $\Psi\eta=\Phi\eta$.

Step 2: $e(\range\Phi)\le H$. Let $\xi=(\blk{\mathcal F}V)\eta$. By \eqref{eq:fourier-conj},
$\bigl((\blk{\mathcal F}V)T\eta\bigr)(\sigma)=\bigl(\cchar\lambda+\sum_y\psi(\sigma\lambda y)B_y\bigr)\xi(\sigma)
=\bigl(\cchar\lambda+\cs B(\sigma\lambda)\bigr)\xi(\sigma)$, so
$(e\Phi\eta)(\sigma)=\bigl(\xi(\sigma),-(\cchar\lambda+\cs B(\sigma\lambda))\xi(\sigma)\bigr)\in\sgr\lambda{\sigma\lambda}$.

Step 3: $\dim\ker\fib\lambda\le\dim(Y\cap H)$. By Step 1, $\dim\ker\fib\lambda=\dim\Psi(\ker\fib\lambda)\le
\dim(Y_0\cap\range\Phi)=\dim e(Y_0\cap\range\Phi)$, and $e(Y_0\cap\range\Phi)\le Y\cap e(\range\Phi)\le Y\cap H$ by
Step 2.

Step 4: the orbit sum. We apply \cref{prop:orbit-pairing}(a) to the space $V\times V$, the additive group $G$ of $F$,
$\Lambda=F$, the characters $\chi_\sigma=\msc\psi\sigma$ ($\sigma\in F$), which are injective in $\sigma$ since
$\psi\ne1$ (\cref{sec:gauss}), the set $\mathcal S$ of translations $\sigma\mapsto\sigma+t$, which carries $x$ to $y$
for $t=y-x$, the index type $\iota=F$, the family $(\gfam u)_{u\in F}$, the subspaces $Y$ and $H$, and $(P,s)$. Its
two hypotheses hold:
\begin{itemize}
\item For the translation $e'$ by $t$ and $y\in Y_0$, $e'^*(ey)$ has the value
  $\sum_u\psi(-(\sigma+t)u)y(u)=\sum_u\mathcal F_{\sigma u}\psi(-tu)y(u)$ at $\sigma$, so
  $e'^*(ey)=e(y')$ with $y'(u)=\psi(-tu)y(u)$, and $y'\in Y_0$. Hence $e'^*(Y)\le Y$.
\item Let $U\le V\times V$. Every value of $ex$ is a linear combination of values of $x$, so $e(U^F)\le U^F$, and
  $e(U^F)=U^F$ since $e$ is an automorphism. Hence $Y\cap U^F=e(Y_0\cap U^F)$, and by the formulas for products
  in \cref{sec:gauss}, $\dim(Y\cap U^F)=\dim\prod_u(\gfam u\cap U)=\sum_u\dim(\gfam u\cap U)$.
\end{itemize}
The subspace $H$ is a product, hence invariant under $\crep\chi$, so $aY\cap H=a(Y\cap H)$ and the left side of the
conclusion of \cref{prop:orbit-pairing}(a) is $\sum_{a\in F}\dim(aY\cap H)=q\dim(Y\cap H)$. On the right side,
$H\cap P_j^F=\prod_\sigma(\sgr\lambda{\sigma\lambda}\cap P_j)$ has dimension
$\sum_\sigma\dim(\sgr\lambda{\sigma\lambda}\cap P_j)$; exchanging the sums over $j$ and $\sigma$, the right side is
$q\sum_\sigma\pair{P,s}{\sgr\lambda{\sigma\lambda}}$ (\cref{def:pairing}). Dividing by $q>0$,
\[
\dim(Y\cap H)\le\sum_{\sigma\in F}\pair{P,s}{\sgr\lambda{\sigma\lambda}}=\sum_{\sigma\in F}\pair{P,s}{\sgr\lambda\sigma},
\]
the last step because $\sigma\mapsto\sigma\lambda$ is a bijection of $F$. Step 3 completes the proof.
\end{proof}

\subsubsection{The half-rank bound}\label{sec:diagonal-proof}

\begin{proof}[Proof of \cref{thm:diagonal-field}]
The function $\deg_\Gamma$ takes finitely many values and is monotone (\cref{lem:hn-exist}(b) and (c)), so it has a
Harder--Narasimhan filtration $(P,s)$ (\cref{lem:hn-exist}(f)). All quantities below are real numbers. Write
$k_{\rho\sigma}=\dim(\gfam\rho\cap\sgr0\sigma)$ and $\pi_{\lambda\sigma}=\pair{P,s}{\sgr\lambda\sigma}$.

The graphs. For linear $f,g\colon V\to V$ the injective map $v\mapsto(v,fv)$ carries $\ker(f-g)$ onto
$\gr f\cap\gr g$. Hence $\dim\gfam u=b$, and, since $\cchar0=1$ (as $\psi(0)=1$) and
$\cs A(\rho)+\bigl(\cchar0+\cs B(\sigma)\bigr)=1+\cs A(\rho)+\cs B(\sigma)$,
$\dim\ker\bigl(1+\cs A(\rho)+\cs B(\sigma)\bigr)=k_{\rho\sigma}$.

The rank. By rank and nullity, $\rk\bigl(1+\cs A(\rho)+\cs B(\sigma)\bigr)=b-k_{\rho\sigma}$ and
$z_\lambda=qb-\dim\ker\fib\lambda$, $F\to V$ having dimension $qb$. With \cref{thm:rank-formula},
\[
\rk\Tc{\hs cAB}=\sum_\rho\sum_\sigma(b-k_{\rho\sigma})+q\sum_{\lambda\ne0}\bigl(qb-\dim\ker\fib\lambda\bigr)
=q^2b-\sum_\sigma\sum_\rho k_{\rho\sigma}+q(q-1)qb-q\sum_{\lambda\ne0}\dim\ker\fib\lambda .
\]

The term $\lambda=0$. For each $\sigma$, $\sum_\rho k_{\rho\sigma}=q\deg_\Gamma(\sgr0\sigma)\le q\pi_{0\sigma}$ by
\cref{def:family-degree} and \cref{lem:pairing}(d).

The terms $\lambda\ne0$. By \cref{prop:fiber-kernels}, $\dim\ker\fib\lambda\le\sum_\sigma\pi_{\lambda\sigma}$.

The total. By \cref{lem:pairing}(b), $\pair{P,s}{V\times V}=\deg_\Gamma(V\times V)=\frac1q\sum_u\dim\gfam u=b$. Fix
$\sigma$. Since $\sgr\lambda\sigma=\gr{-(\cchar\lambda+\cs B(\sigma))}$, \cref{prop:antidiagonal}(d) with
$B'=\cs B(\sigma)$ gives $\sum_\lambda\dim(\sgr\lambda\sigma\cap W)\le\frac q2\dim W$ for every $W\le V\times V$. By
\cref{lem:pairing}(c), $\pi_{\lambda\sigma}=\sum_jw_j\dim(\sgr\lambda\sigma\cap P_{j+1})$ and
$\pair{P,s}{V\times V}=\sum_jw_j\dim P_{j+1}$ with $w_j\ge0$; taking $W=P_{j+1}$, multiplying by $w_j$ and summing
over $j$ gives $\sum_\lambda\pi_{\lambda\sigma}\le\frac q2\pair{P,s}{V\times V}=\frac{qb}2$. Summing over $\sigma$,
$\sum_\lambda\sum_\sigma\pi_{\lambda\sigma}\le\frac{q^2b}2$.

Conclusion. Inserting the bounds on the terms $\lambda=0$ and $\lambda\ne0$ into the identity for the rank,
\[
\rk\Tc{\hs cAB}\ge q^2b+q^2(q-1)b-q\sum_\sigma\pi_{0\sigma}-q\sum_{\lambda\ne0}\sum_\sigma\pi_{\lambda\sigma}
=q^3b-q\sum_\lambda\sum_\sigma\pi_{\lambda\sigma}\ge q^3b-\frac{q^3b}2 ,
\]
which is the claim.
\end{proof}

\begin{proof}[Proof of part (a) of \cref{thm:diagonal}]
Let $K=\C$. Since $1\ne0$ in $F$, there is an additive character $\psi\colon F\to\C$ with $\psi(1)\ne1$ (the
characters of the finite abelian group $(F,+)$ separate its points), so $\psi\ne1$; and $(q:\C)\ne0$ since
$q\ne0$. \Cref{thm:diagonal-field} applies.
\end{proof}

\subsubsection{Sharpness in characteristic two}\label{sec:diagonal-sharp}

\begin{lemma}\label{lem:sign-character}
Let $F$ be a finite field with $\chr F=2$ and $K$ a field. There is an additive character $\psi\colon F\to K$ with
$\psi(1)=-1$ and $\psi(x)\in\{1,-1\}$ for every $x\in F$.
\end{lemma}

\begin{proof}
Since $\chr F=2$, $F$ is a vector space over $\mathbb F_2$, and some $\mathbb F_2$-linear $\phi\colon F\to\mathbb F_2$
has $\phi(1)\ne0$. Then $\psi=g\circ\phi$ with $g(0)=1$ and $g(1)=-1$ is the required character, since $g$ is a
homomorphism from the additive group of $\mathbb F_2$ to the multiplicative monoid of $K$ ($g(1+1)=g(0)=1=g(1)^2$).
\end{proof}

\begin{proof}[Proof of part (b) of \cref{thm:diagonal}]
Let $\chr F=2$ and $c\in F$ with $c\ne0$; put $b=1$, $c_0=c$, $A^0_x=-\ind{x=0}\in\C^{1\times1}$ and $B=0$. Let
$\psi\colon F\to\C$ be given by \cref{lem:sign-character}; then $\psi\ne1$ since $\psi(1)=-1\ne1$, and
$(q:\C)\ne0$. With $\psi$:
\begin{itemize}
\item $\cs{A^0}(\rho)=\sum_x\psi(\rho x)(-\ind{x=0})=-1$ and $\cs B(\sigma)=0$, so every matrix
  $1+\cs{A^0}(\rho)+\cs B(\sigma)$ is $0$ and has rank $0$;
\item $\cchar\lambda=\psi(\lambda c)$ and $(\fib\lambda\eta)(u)=(\psi(\lambda c)-1)\eta(u)$, so
  $\fib\lambda=(\psi(\lambda c)-1)\id$; hence $z_\lambda=0$ if $\psi(\lambda c)=1$, and $z_\lambda=\dim(F\to\C)=q$
  otherwise.
\end{itemize}
By \cref{thm:rank-formula}, $\rk\Tc f=q\sum_{\lambda\ne0}z_\lambda$ for $f=\hs c{A^0}0$, and since $z_0=0$ (as
$\psi(0)=1$) this is $q\cdot q\cdot m$ with $m$ the number of $\lambda\in F$ with $\psi(\lambda c)\ne1$. Now
$\psi\bigl((\lambda+c^{-1})c\bigr)=\psi(\lambda c)\psi(1)=-\psi(\lambda c)$, and the values of $\psi$ are $\pm1$; so
the translation $\lambda\mapsto\lambda+c^{-1}$ maps the set of $\lambda$ with $\psi(\lambda c)=1$ bijectively onto
the set of $\lambda$ with $\psi(\lambda c)=-1$, that is $\psi(\lambda c)\ne1$. The two sets partition $F$ and have
the same size, so $2m=q$ and $2\rk\Tc f=q^2\cdot2m=q^3$.
\end{proof}

Two kernels supported on the centre have ranks that can be computed directly, over every field and for every $F$.

\begin{proposition}\label{prop:central-kernels}
Let $F$ be a finite field with $q$ elements and $p=\chr F$, $K$ a field and $c\in F$ with $c\ne0$.
\begin{enumerate}[label=(\alph*)]
\item For $b=1$, $c_0=c$, $A^0_x=-\ind{x=0}\in K^{1\times1}$ ($x\in F$) and $B=0$,
  $\rk\Tc{\hs c{A^0}0}=q^3-q^3/p$.
\item For $b=2$, the shifts $c_0=c$ and $c_1=-c$, $A'_0=-\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, $A'_x=0$ for $x\ne0$ and
  $B=0$, $\rk\Tc{\hs{(c,-c)}{A'}0}=q^3$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $t\in F$, $z=(0,0,t)$ and $h,h'\in F^3$ we have $h^{-1}h'=z$ if and only if $h'=h+z$, the sum in the additive group $F^3$.
(a) Since $c\ne0$, $f=\hs c{A^0}0$ is $\delta_z-\delta_{(0,0,0)}$ with $z=(0,0,c)$, so
$(\Tc fv)(h)=v(h+z)-v(h)$ for $v\colon F^3\to K$. The kernel of $\Tc f$ consists of the functions that are constant on the
cosets of the subgroup of $(F^3,+)$ generated by $z$, which has order $p$; there are $q^3/p$ cosets, so the
nullity is $q^3/p$ and the rank is $q^3-q^3/p$.
(b) Put $z_0=(0,0,c)$ and $z_1=(0,0,-c)$, and read the indices $i\in\nset2$ modulo $2$. The entries of
$f=\hs{(c,-c)}{A'}0$ are $f(g)_{i,j}=\ind{g=z_i\wedge j=i}-\ind{g=(0,0,0)\wedge j=i+1}$, so
$(\Tc fv)(h,i)=v(h+z_i,i)-v(h,i+1)$ for $v\colon F^3\times\nset2\to K$. A function $v$ lies in the kernel if and
only if $v(h,1)=v(h+z_0,0)$ and $v(h,0)=v(h+z_1,1)$ for every $h$, and since $z_1+z_0=0$ the second condition
follows from the first. So $v\mapsto v(\cdot,0)$ is a linear isomorphism from the kernel onto the space of functions
$F^3\to K$, the nullity is $q^3$ and the rank is $2q^3-q^3=q^3$.
\end{proof}

For $p=2$ and $\chr K\ne2$, part~(a) gives $2\rk\Tc{\hs c{A^0}0}=q^3$, the equality of \cref{thm:diagonal}(b). Hence for $\chr F=2$ and
$\chr K\ne2$ the constant $2$ of \cref{cor:half-any-characteristic} cannot be replaced by a smaller one: for every
real $C<2$ there are $c\colon\nset1\to F$ with $c_0\ne0$ and $A,B\colon F\to K^{1\times1}$ with
$C\rk\Tc{\hs cAB}<q^3\cdot1$.
Part~(b) shows that the constant of \cref{thm:diagonal}(a) is optimal for every $F$.

\begin{corollary}\label{cor:half-optimal}
Let $F$ be a finite field with $q$ elements. The least element of the set of the numbers
$2\rk\Tc{\hs cAB}/(q^3b)$ over all $b\ge1$, all $c\colon\nset b\to F$ with $c_i\ne0$ for every $i$ and all
$A,B\colon F\to\C^{b\times b}$ is $1$.
\end{corollary}

\begin{proof}
Every element is at least $1$ by \cref{thm:diagonal}(a), and \cref{prop:central-kernels}(b) with $c=1$ gives an
element $2q^3/(2q^3)=1$.
\end{proof}

\section{Balanced factors and incoherent coefficients}\label{sec:incoherent}

This section proves \cref{thm:incoherent}. The family $M$ is first padded to a square family
$\widetilde M$ on a larger space with $\dim U\le\dim\sum_j\widetilde M_j(U)$ for every subspace $U$
(\cref{lem:square-extension}). Written as $\widetilde M_jQ_j^*$ with source projections $Q_j$, this
family has a balanced point in the closure of the orbit of a scaling action
(\cref{prop:balanced-point}). Rescaled, the balanced point gives two families $X$, $Y$ with
$\sum_jX_jX_j^*=I$, $\sum_jY_jY_j^*=I$ and $X_j^*X_j=Y_j^*Y_j$ (\cref{prop:balanced-extension}). On
the original indices the factors satisfy $\sum_i\fro{X_i}=\nu$. Their products $A_i=X_iY_i^*$ satisfy
$\sum_i\fro{A_i}\ge\nu^2/S$, and the rank of every combination of the products is at most the rank of
the corresponding original combination (\cref{prop:balanced-extension} and the proof of
\cref{thm:incoherent}). The theorem then follows by integrating a pointwise inequality
(\cref{sec:incoherent-proof}).

Throughout, all matrices are complex and all index types are finite unless said otherwise;
$\langle v,w\rangle$ and $A^*$ are as in \cref{sec:conventions}, and $I=I_n$ is the identity matrix of
$\C^{n\times n}$. For $v\in\C^n$ and $A\in\C^{m\times n}$ we write
\[
\fro v=\sum_{a\in n}\abs{v_a}^2,\qquad \fro A=\sum_{a\in m}\sum_{b\in n}\abs{A_{ab}}^2,
\]
so that $\fro A$ is the square of the Frobenius norm of $A$.
A matrix $A\in\C^{n\times n}$ is Hermitian if $A^*=A$; a Hermitian matrix has real eigenvalues
$\lambda_a$ ($a\in n$) and an orthonormal basis of eigenvectors, $\tr A=\sum_a\lambda_a$,
$\det A=\prod_a\lambda_a$, and $\rk A$ is the number of $a$ with $\lambda_a\ne0$ (the spectral theorem
for Hermitian matrices, as in Mathlib). Spaces of matrices carry the topology of entrywise
convergence.

The following standard facts are used throughout. For matrices $A$, $B$, $N$, $X$, $Y$ of
compatible sizes and vectors $v$, $w$: $\fro v\ge0$ and $\fro A\ge0$; $\tr(AA^*)=\tr(A^*A)=\fro A$,
so $\fro A=\re\tr(A^*A)$ and $\fro{A^*}=\fro A$; $\re\langle v,v\rangle=\fro v$ and
$\re\langle v,NN^*v\rangle=\fro{N^*v}$; $\re\langle v,w\rangle\le(\fro v+\fro w)/2$,
$\abs{\tr(AB)}\le(\fro A+\fro B)/2$, $\fro{XY^*}\le\fro X\fro Y$ and $\abs{A_{ab}}^2\le\fro A$. A
Hermitian matrix $H$ with $\re\langle v,Hv\rangle\le\fro v$ for every $v$ has $\re\tr H\le\rk H$; in
particular $\fro N\le\rk N$ when $\fro{N^*v}\le\fro v$ for every $v$, and $\re\tr G\le\rk G$ when $G$
is Hermitian, $G+G'=I$ and $\re\langle v,G'v\rangle\ge0$ for every $v$. A Hermitian matrix $\alpha$
satisfies $(\re\tr\alpha)^2\le\rk\alpha\cdot\fro\alpha$.

The rank can only drop in a limit: for every $r\in\N$ the set of matrices of rank at most $r$ is
closed, since a matrix $A$ of rank greater than $r$ has vectors $v_0,\dots,v_r$ with
$Av_0,\dots,Av_r$ linearly independent, and this stays true for all matrices near $A$. Hence a bound
$\rk f(z)\le r$ for a continuous matrix-valued function $f$ on a set $O$ holds on the closure of $O$,
and for measurable $d_i\colon\Omega\to\C$ the function $\omega\mapsto\rk(\sum_id_i(\omega)M_i)$ is
measurable, since $x\mapsto\rk(\sum_ix_iM_i)$ is lower semicontinuous.

\subsection{Balanced families}

The next lemma collects what is used about two families $X$, $Y$ with $\sum_jX_jX_j^*=I$ and
$\sum_jY_jY_j^*=I$; these are the families that \cref{prop:balanced-extension} produces.

\begin{lemma}\label{lem:balanced}
Let $n$, $n'$ and $p$ be finite types.
\begin{enumerate}[label=(\alph*)]
\item Let $J$ be a finite type, $X_j\in\C^{n\times p}$ and $Y_j\in\C^{n'\times p}$ ($j\in J$) with
$\sum_jX_jX_j^*=I$ and $\sum_jY_jY_j^*=I$, and $c\colon J\to\C$ with $\abs{c_j}\le1$ for every $j$. Then
$N=\sum_jc_jX_jY_j^*$ satisfies $\fro N\le\rk N$.
\item Let $\Lambda$ and $\Theta$ be finite types, $X_j\in\C^{n\times p}$ and $Y_j\in\C^{n'\times p}$
($j\in\Lambda\sqcup\Theta$) with $\sum_jX_jX_j^*=I$, $\sum_jY_jY_j^*=I$ and $X_j^*X_j=Y_j^*Y_j$ for
every $j$, and $A_i=X_iY_i^*$ for $i\in\Lambda$. Then
\[
\sum_{i\in\Lambda}\sum_{i'\in\Lambda}\abs{\tr(A_iA_{i'}^*)}\le\sum_{i\in\Lambda}\fro{X_i}.
\]
\item Let $\Lambda$ be a finite type and $X_i\in\C^{n\times p}$, $Y_i\in\C^{n'\times p}$ ($i\in\Lambda$)
with $X_i^*X_i=Y_i^*Y_i$ for every $i$. Then
\[
\Bigl(\sum_i\fro{X_i}\Bigr)^2\le\Bigl(\sum_i\rk(X_iY_i^*)\Bigr)\Bigl(\sum_i\fro{X_iY_i^*}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $v\in\C^n$, $\sum_j\fro{Y_j^*v}=\re\langle v,(\sum_jY_jY_j^*)v\rangle=\fro v$, and likewise for
$X$. For $z_j\in\C^p$ ($j\in J$) put $y=\sum_jY_jz_j$; then
$\fro y=\re\langle y,y\rangle=\sum_j\re\langle Y_j^*y,z_j\rangle\le\sum_j(\fro{Y_j^*y}+\fro{z_j})/2
=(\fro y+\sum_j\fro{z_j})/2$, so $\fro y\le\sum_j\fro{z_j}$. Since
$N^*v=\sum_jY_j(\overline{c_j}X_j^*v)$, this gives
\[
\fro{N^*v}\le\sum_j\abs{c_j}^2\fro{X_j^*v}\le\sum_j\fro{X_j^*v}=\fro v,
\]
and hence $\fro N\le\rk N$.

(b) For $i\in\Lambda\sqcup\Theta$,
$\sum_j\fro{X_i^*X_j}=\sum_j\tr(X_i^*X_jX_j^*X_i)=\tr(X_i^*X_i)=\fro{X_i}$, so for $i\in\Lambda$, as the
terms with $j\in\Theta$ are nonnegative, $\sum_{i'\in\Lambda}\fro{X_i^*X_{i'}}\le\fro{X_i}$; the same
holds for $Y$. For $i,i'\in\Lambda$,
$\tr(A_iA_{i'}^*)=\tr(X_iY_i^*Y_{i'}X_{i'}^*)=\tr\bigl((X_{i'}^*X_i)(Y_i^*Y_{i'})\bigr)$, so
$\abs{\tr(A_iA_{i'}^*)}\le(\fro{X_{i'}^*X_i}+\fro{Y_i^*Y_{i'}})/2$. Summing over $i,i'\in\Lambda$ gives
the bound $(\sum_{i\in\Lambda}\fro{X_i}+\sum_{i\in\Lambda}\fro{Y_i})/2$, and
$\fro{Y_i}=\re\tr(Y_i^*Y_i)=\re\tr(X_i^*X_i)=\fro{X_i}$.

(c) Let $X^*X=Y^*Y$. The matrix $X^*X$ is Hermitian, so $\rk(X^*X)=\rk((X^*X)(X^*X)^*)$, and
$(X^*X)(X^*X)^*=X^*X\,Y^*Y=X^*(XY^*)Y$ has rank at most $\rk(XY^*)$. Commuting the trace,
$\fro{XY^*}=\tr(YX^*XY^*)=\tr(X^*X\,Y^*Y)=\tr(X^*X\,X^*X)=\fro{X^*X}$. Applied to the Hermitian matrix
$X_i^*X_i$, with $\re\tr(X_i^*X_i)=\fro{X_i}$, the standard inequality for Hermitian matrices gives
$(\fro{X_i})^2\le\rk(X_i^*X_i)\fro{X_i^*X_i}\le\rk(X_iY_i^*)\fro{X_iY_i^*}$. The inequality
$(\sum_iu_i)^2\le(\sum_ir_i)(\sum_is_i)$ for $r_i,s_i\ge0$ with $u_i^2\le r_is_i$, a form of the
Cauchy--Schwarz inequality, gives the claim.
\end{proof}

\subsection{The square extension}

For square matrices, Garg, Gurvits, Oliveira and Wigderson pad a completely positive operator $\Phi$
of $\C^{n\times n}$ to the operator of $\C^{(n+c-1)\times(n+c-1)}$ that sends a block matrix
$(X_{jk})$ to the block diagonal matrix with blocks $\Phi(X_{11})+\tr(X_{22})I_n$ and
$\tr(X_{11})I_{c-1}$, and prove that it is completely positive and that it is rank-decreasing if and
only if $\Phi$ is $c$-rank-decreasing, for $c\le n$ \cite[Definition~2.5, p.~20, and Lemma~A.5,
pp.~61--62]{GargGurvitsOliveiraWigderson2020}. The scaling argument below needs a square family that
shrinks no subspace. The following construction produces one from a rectangular family $M$ whose
noncommutative rank is $\nu$, by adding $\card\alpha\card\tau+\card\beta\card\sigma$ matrix units that
fill the missing rows and columns.

\begin{lemma}\label{lem:square-extension}
Let $\Lambda$, $\sigma$, $\alpha$, $\tau$, $\beta$ be finite types,
$J=\Lambda\sqcup(\alpha\times\tau)\sqcup(\beta\times\sigma)$ and $M_i\in\C^{\tau\times\sigma}$ ($i\in\Lambda$).
Let $\mathrm{inl}_{\sigma,\alpha}\in\C^{(\sigma\sqcup\alpha)\times\sigma}$ and
$\mathrm{inr}_{\sigma,\alpha}\in\C^{(\sigma\sqcup\alpha)\times\alpha}$ be the block columns
\[
\mathrm{inl}_{\sigma,\alpha}=\begin{pmatrix}I_\sigma\\0\end{pmatrix},\qquad
\mathrm{inr}_{\sigma,\alpha}=\begin{pmatrix}0\\I_\alpha\end{pmatrix},
\]
and, for finite types $t$, $a$ and $x\in t$, $y\in a$, let $E_{xy}\in\C^{t\times a}$ be the matrix with
entry $1$ at $(x,y)$ and $0$ elsewhere. The \emph{square extension} of $M$ is the family
$\widetilde M_j\in\C^{(\tau\sqcup\beta)\times(\sigma\sqcup\alpha)}$ ($j\in J$),
\[
\widetilde M_i=\mathrm{inl}_{\tau,\beta}M_i(\mathrm{inl}_{\sigma,\alpha})^*,\qquad
\widetilde M_{(a,t)}=\mathrm{inl}_{\tau,\beta}E_{ta}(\mathrm{inr}_{\sigma,\alpha})^*,\qquad
\widetilde M_{(b,s)}=\mathrm{inr}_{\tau,\beta}E_{bs}(\mathrm{inl}_{\sigma,\alpha})^*
\]
for $i\in\Lambda$, $(a,t)\in\alpha\times\tau$, $(b,s)\in\beta\times\sigma$, and its \emph{source
projections} are $Q_j=\mathrm{inl}_{\sigma,\alpha}(\mathrm{inl}_{\sigma,\alpha})^*$ for $j\in\Lambda$ and for
$j\in\beta\times\sigma$, and $Q_j=\mathrm{inr}_{\sigma,\alpha}(\mathrm{inr}_{\sigma,\alpha})^*$ for
$j\in\alpha\times\tau$.
\begin{enumerate}[label=(\alph*)]
\item $\widetilde M_jQ_j^*=\widetilde M_j$ for every $j\in J$.
\item Let $\nu\in\N$ with $\nu+\dim U\le\card\sigma+\dim\sum_iM_i(U)$ for every $U\le\C^\sigma$,
$\card\alpha+\nu=\card\tau$ and $\card\beta+\nu=\card\sigma$. Then
$\dim U\le\dim\sum_{j\in J}\widetilde M_j(U)$ for every $U\le\C^{\sigma\sqcup\alpha}$.
\end{enumerate}
\end{lemma}

Thus $\widetilde M_i$ is $M_i$ in the block $\tau\times\sigma$, $\widetilde M_{(a,t)}$ sends the
$\alpha$-coordinate $a$ to the $\tau$-coordinate $t$, and $\widetilde M_{(b,s)}$ sends the
$\sigma$-coordinate $s$ to the $\beta$-coordinate $b$.

\begin{proof}
Write $\mathrm{inl}=\mathrm{inl}_{\sigma,\alpha}$ and $\mathrm{inr}=\mathrm{inr}_{\sigma,\alpha}$. Products of
block matrices give $\mathrm{inl}^*\mathrm{inl}=I_\sigma$, $\mathrm{inr}^*\mathrm{inr}=I_\alpha$,
$\mathrm{inl}^*\mathrm{inr}=0$ and $\mathrm{inl}\,\mathrm{inl}^*+\mathrm{inr}\,\mathrm{inr}^*=I$, so
$v=\mathrm{inl}(\mathrm{inl}^*v)+\mathrm{inr}(\mathrm{inr}^*v)$ for every $v$, the maps $v\mapsto\mathrm{inl}\,v$
and $v\mapsto\mathrm{inr}\,v$ are injective, and their ranges have dimensions $\card\sigma$ and
$\card\alpha$; the same holds for $\mathrm{inl}_{\tau,\beta}$ and $\mathrm{inr}_{\tau,\beta}$. Moreover
$E_{xy}w=w_y\,e_x$, where $e_x$ is the standard basis vector at $x$, and the range of a matrix lies in a
subspace $W$ as soon as all its columns do.

(a) For $j\in\Lambda$ and $j\in\beta\times\sigma$, $\widetilde M_j$ ends with the factor $\mathrm{inl}^*$ and
$Q_j^*=\mathrm{inl}\,\mathrm{inl}^*$, and $\mathrm{inl}^*\mathrm{inl}\,\mathrm{inl}^*=\mathrm{inl}^*$. For
$j\in\alpha\times\tau$ the same holds with $\mathrm{inr}$ in place of $\mathrm{inl}$.

(b) Let $U\le\C^{\sigma\sqcup\alpha}$ and $W=\sum_j\widetilde M_j(U)$. For $u\in\C^{\sigma\sqcup\alpha}$,
$\mathrm{inl}^*u$ and $\mathrm{inr}^*u$ are its $\sigma$-part and its $\alpha$-part, and
\[
\widetilde M_{(a,t)}u=(\mathrm{inr}^*u)_a\,\mathrm{inl}_{\tau,\beta}e_t,\qquad
\widetilde M_{(b,s)}u=(\mathrm{inl}^*u)_s\,\mathrm{inr}_{\tau,\beta}e_b.
\]
So if some $u\in U$ has $\mathrm{inr}^*u\ne0$, then $\mathrm{inl}_{\tau,\beta}e_t\in W$ for every $t$ and
$\range\mathrm{inl}_{\tau,\beta}\le W$; if some $u\in U$ has $\mathrm{inl}^*u\ne0$, then
$\range\mathrm{inr}_{\tau,\beta}\le W$. There are four cases.

If both happen, $W$ contains both ranges and hence every
$y=\mathrm{inl}_{\tau,\beta}(\mathrm{inl}_{\tau,\beta}^*y)+\mathrm{inr}_{\tau,\beta}(\mathrm{inr}_{\tau,\beta}^*y)$, so
$\dim W=\card\tau+\card\beta=\card\alpha+\nu+\card\beta=\dim\C^{\sigma\sqcup\alpha}\ge\dim U$.

If some $u\in U$ has $\mathrm{inr}^*u\ne0$ and $\mathrm{inl}^*u'=0$ for every $u'\in U$, then every
$u'\in U$ equals $\mathrm{inr}(\mathrm{inr}^*u')$, so $u'\mapsto\mathrm{inr}^*u'$ is injective on $U$ and
$\dim U\le\card\alpha\le\card\alpha+\nu=\card\tau=\dim\range\mathrm{inl}_{\tau,\beta}\le\dim W$.

If $\mathrm{inr}^*u=0$ for every $u\in U$ and some $u'\in U$ has $\mathrm{inl}^*u'\ne0$, then
$u\mapsto\mathrm{inl}^*u$ is injective on $U$, so $U_0=\mathrm{inl}^*(U)\le\C^\sigma$ has
$\dim U_0=\dim U$. Put $V=\sum_iM_i(U_0)$. Since
$\widetilde M_iu=\mathrm{inl}_{\tau,\beta}M_i(\mathrm{inl}^*u)$, $W$ contains $\mathrm{inl}_{\tau,\beta}(V)$ and
$\range\mathrm{inr}_{\tau,\beta}$. These meet in $0$, since applying $\mathrm{inl}_{\tau,\beta}^*$ to
$\mathrm{inl}_{\tau,\beta}v=\mathrm{inr}_{\tau,\beta}w$ gives $v=0$; as $\mathrm{inl}_{\tau,\beta}$ is
injective, $\dim W\ge\dim V+\card\beta$. The hypothesis at $U_0$ reads
$\nu+\dim U\le\card\sigma+\dim V=\card\beta+\nu+\dim V$, so $\dim U\le\card\beta+\dim V\le\dim W$.

If $\mathrm{inr}^*u=0$ and $\mathrm{inl}^*u=0$ for every $u\in U$, then $U=0$.
\end{proof}

\subsection{A balanced point of a scaling orbit}

A square matrix $A$ is \emph{unitary} if $A^*A=I$. For a square matrix $T$ we write $T^{-1}$ for its
inverse when $\det T\ne0$ and put $T^{-1}=0$ otherwise (the inverse of Mathlib); $T^{-*}=(T^{-1})^*$.
The next proposition produces the balanced factors. Its proof first bounds the sum of squared norms
from below on a scaling orbit, by Hall's marriage theorem (as proved in Mathlib), compactness of the
unitary group and a diagonalisation of $L^*L$ and $RR^*$; it then reads off the balance conditions from
the minimality of this sum at a point of the closure of the orbit.

\begin{proposition}\label{prop:balanced-point}
Let $n$, $p$, $J$ be finite types, $p$ nonempty with $\card p=\card n$, and
$\mathcal Z=(J\to\C^{n\times p})\times(J\to\C^{p\times p})$, with elements $z=(z_1,z_2)$. For
$L\in\C^{n\times n}$, $R\in\C^{p\times p}$ and $T\colon J\to\C^{p\times p}$ the \emph{scaling action} is
\[
(L,R,T)\cdot(z_1,z_2)=\bigl(j\mapsto Lz_{1,j}T_j,\ j\mapsto Rz_{2,j}T_j^{-*}\bigr).
\]
For $P\colon J\to\C^{n\times p}$ and $Q\colon J\to\C^{p\times p}$ the \emph{scaling orbit} $O(P,Q)$ is
the set of all $(L,R,T)\cdot(P,Q)$ with $\abs{\det L}=1$, $\abs{\det R}=1$ and $\det T_j\ne0$ for every
$j$. Let $P$ and $Q$ satisfy $\dim U\le\dim\sum_j(P_jQ_j^*)(U)$ for every $U\le\C^p$. Then there are
$z$ in the closure of $O(P,Q)$ and $c\in\R$ with $c>0$,
\[
\sum_jz_{1,j}z_{1,j}^*=cI_n,\qquad\sum_jz_{2,j}z_{2,j}^*=cI_p,\qquad
z_{1,j}^*z_{1,j}=z_{2,j}^*z_{2,j}\ \text{for every }j\in J.
\]
\end{proposition}

\begin{proof}
Put $\Psi(z)=\sum_j(\fro{z_{1,j}}+\fro{z_{2,j}})$ for $z\in\mathcal Z$ and $M_j=P_jQ_j^*$, so that
$\dim U\le\dim\sum_jM_j(U)$ for every $U\le\C^p$.

Step 1 (Hall's theorem). Let $A\in\C^{n\times n}$ and $B\in\C^{p\times p}$ be unitary; as $A$ is
square, $AA^*=I$. For $b\in p$ let $t(b)$ be the set of $a\in n$ with $(A^*M_jB)_{ab}\ne0$ for some $j$.
For $s\subseteq p$ the span $U$ of the columns $Be_b$, $b\in s$, has dimension $\card s$, since the
columns of a unitary matrix are linearly independent. As
$M_j(Be_b)=\sum_{a\in n}(A^*M_jB)_{ab}\,Ae_a$ and only $a\in t(b)$ contribute, $\sum_jM_j(U)$ lies in
the span of the $Ae_a$ with $a\in\bigcup_{b\in s}t(b)$, and the hypothesis gives
$\card s\le\card{\bigcup_{b\in s}t(b)}$. By Hall's marriage theorem there is an injective
$\pi\colon p\to n$ with $\pi(b)\in t(b)$ for every $b$; it is bijective as $\card p=\card n$, and
$\sum_j\abs{(A^*M_jB)_{\pi(b),b}}^2>0$ for every $b$.

Step 2 (compactness). The set of unitary matrices of $\C^{n\times n}$ is closed, as the preimage of
$\{I\}$ under $A\mapsto A^*A$, and bounded, as $\abs{A_{ab}}^2\le\fro A=\tr(A^*A)=\card n$; so it is
compact, and so is the set of pairs $(A,B)$ of unitary matrices. The function
$F(A,B)=\sum_\pi\prod_{b\in p}\sum_j\abs{(A^*M_jB)_{\pi(b),b}}^2$, the sum over all bijections
$\pi\colon p\to n$, is continuous and attains its minimum $c_0$ on this set. At a minimising pair the
term of the bijection of Step 1 is a product of positive numbers and the other terms are nonnegative,
so $c_0>0$.

Step 3 (capacity). Let $N>0$ be the number of bijections $p\to n$ and $c'=\min(1,c_0/N)$. Let $L$, $R$
satisfy $\abs{\det L}=\abs{\det R}=1$, and $W=\sum_j\fro{LM_jR}$. Write $L^*L=A\diag(g)A^*$ and
$RR^*=B\diag(h)B^*$ with $A$, $B$ unitary and $g$, $h$ the eigenvalues. For a unit eigenvector $e$ of
$L^*L$ with eigenvalue $g_a$, $g_a=\re\langle e,L^*Le\rangle=\fro{Le}\ge0$; likewise $h_b\ge0$, and
$\prod_ag_a=\det(L^*L)=\abs{\det L}^2=1$, $\prod_bh_b=1$. Commuting the trace,
$\fro{LMR}=\tr(M^*(L^*L)M(RR^*))=\sum_{a,b}g_ah_b\abs{(A^*MB)_{ab}}^2$ for every $M$, so with
$w_{ab}=\sum_j\abs{(A^*M_jB)_{ab}}^2$ we get $W=\sum_{a,b}g_ah_bw_{ab}$, a sum of nonnegative terms,
each at most $W$. For a bijection $\pi$, as $\prod_bg_{\pi(b)}=\prod_bh_b=1$,
\[
\prod_bw_{\pi(b),b}=\prod_b\bigl(g_{\pi(b)}h_bw_{\pi(b),b}\bigr)\le W^{\card p},
\]
so $c_0\le NW^{\card p}$ by Step 2. If $W\ge1$, then $c'\le1\le W$; if $W<1$, then $W^{\card p}\le W$
because $\card p\ge1$, and $c'\le c_0/N\le W$.

Step 4 (a lower bound on the orbit). Let $\kappa=\min(1,4c')$ and $z=(L,R,T)\cdot(P,Q)\in O(P,Q)$. Since
$T_jT_j^{-1}=I$, $z_{1,j}z_{2,j}^*=L(P_jQ_j^*)R^*$, and $\abs{\det R^*}=1$. With
$x=\sum_j\fro{z_{1,j}}$ and $y=\sum_j\fro{z_{2,j}}$, Step 3 and $\fro{XY^*}\le\fro X\fro Y$ give
$c'\le\sum_j\fro{z_{1,j}z_{2,j}^*}\le\sum_j\fro{z_{1,j}}\fro{z_{2,j}}\le xy$. As
$4xy\le(x+y)^2=\Psi(z)^2$: if $\Psi(z)\ge1$, then $\kappa\le\Psi(z)$; otherwise
$\kappa\le4c'\le\Psi(z)^2\le\Psi(z)$.

Step 5 (a minimiser in the closure). The action is given by products with fixed matrices and is
continuous, and $\Psi$ is continuous. The orbit contains $(P,Q)=(I,I,(I)_j)\cdot(P,Q)$. The set $C$ of
$w\in\overline{O(P,Q)}$ with $\Psi(w)\le\Psi(P,Q)$ is closed, and every entry $x$ of every $w_{1,j}$ or
$w_{2,j}$ with $w\in C$ satisfies $\abs x^2\le\Psi(w)\le\Psi(P,Q)$; so $C$ is compact and nonempty,
and $\Psi$ attains its minimum on $C$ at some $z$, which minimises $\Psi$ on $\overline{O(P,Q)}$. The
set $\{w:\kappa\le\Psi(w)\}$ is closed and contains $O(P,Q)$ by Step 4, so $\kappa\le\Psi(z)$.

Step 6 (invariance). For all $L_0$, $R_0$, $T_0$ and $w$,
$(L_0,R_0,T_0)\cdot((L,R,T)\cdot w)=(L_0L,R_0R,(T_jT_{0,j})_j)\cdot w$, since
$(T_jT_{0,j})^{-1}=T_{0,j}^{-1}T_j^{-1}$ for all square matrices with the convention above. If
$\abs{\det L_0}=\abs{\det R_0}=1$ and $\det T_{0,j}\ne0$ for every $j$, then
$\abs{\det(L_0L)}=\abs{\det(R_0R)}=1$ and $\det(T_jT_{0,j})\ne0$ whenever the same holds for $L$, $R$,
$T$; so the action of $(L_0,R_0,T_0)$ maps $O(P,Q)$ into itself, by continuity its closure into the
closure, and $\Psi(z)\le\Psi((L_0,R_0,T_0)\cdot z)$.

Step 7 (a scalar inequality). If $x,y\in\R$ and $x+y\le ux+y/u$ for every $u>0$, then $x=y$: the
hypothesis says $(u-1)(x-y/u)\ge0$, so $x\ge y/u$ for $u>1$ and $x\le y/u$ for $0<u<1$, and $u\to1$
gives $x=y$.

Step 8 (the two Gram sums). With $R=I$ and $T_j=I$ for every $j$,
$\Psi((L,I,T)\cdot z)-\Psi(z)=\sum_j\fro{Lz_{1,j}}-\sum_j\fro{z_{1,j}}$. As
$\re\tr(LZL^*)=\sum_j\fro{Lz_{1,j}}$ for the Hermitian matrix $Z=\sum_jz_{1,j}z_{1,j}^*$, Step 6 says
$\re\tr Z\le\re\tr(LZL^*)$ for every $L$ with $\abs{\det L}=1$. Write $Z=UD_eU^*$ with $U$ unitary and
$D_e=\diag(e)$ for the real eigenvalues $e$. For $a\ne b$ in $n$ and $u>0$ let $s_a=\sqrt u$,
$s_b=1/\sqrt u$ and $s_c=1$ for the other $c$, and $L=D_sU^*$; then $\abs{\det L}=1$, since
$\abs{\det U}=1$ for unitary $U$, and $LZL^*=D_sD_eD_s$. Since
$\re\tr(D_sWD_s)=\sum_cs_c^2\re W_{cc}$, the inequality reads $e_a+e_b\le ue_a+e_b/u$, so $e_a=e_b$ by
Step 7. As $n$ is nonempty ($\card n=\card p$), all $e_c$ equal one number $c_1\in\R$, and
$Z=UD_eU^*=c_1I_n$. In the same way, with $L=I$, $T_j=I$ and $R$ varying,
$\sum_jz_{2,j}z_{2,j}^*=c_2I_p$ for some $c_2\in\R$.

Step 9 (the balance of each index). Fix $i\in J$ and $S$ with $\det S\ne0$, and let $T_i=S$ and $T_j=I$
for $j\ne i$. Only the term of $i$ changes, and with $\fro X=\re\tr(X^*X)$, Step 6 gives
\[
\re\tr\alpha+\re\tr\beta\le\re\tr(S^*\alpha S)+\re\tr(S^{-1}\beta S^{-*}),\qquad
\alpha=z_{1,i}^*z_{1,i},\ \beta=z_{2,i}^*z_{2,i}.
\]
Write $\alpha-\beta=UD_eU^*$ with $U$ unitary and $e$ real, and put $\alpha'=U^*\alpha U$,
$\beta'=U^*\beta U$. For $a\in p$ and $u>0$ let $s_a=\sqrt u$, $s'_a=1/\sqrt u$ and $s_c=s'_c=1$ for
$c\ne a$. Then $S=UD_sU^*$ has inverse $UD_{s'}U^*$, $S^*\alpha S=UD_s\alpha'D_sU^*$ and
$S^{-1}\beta S^{-*}=UD_{s'}\beta'D_{s'}U^*$, and the inequality becomes
$\re\alpha'_{aa}+\re\beta'_{aa}\le u\re\alpha'_{aa}+\re\beta'_{aa}/u$. By Step 7,
$\re\alpha'_{aa}=\re\beta'_{aa}$, so $e_a=\re\alpha'_{aa}-\re\beta'_{aa}=0$. Thus $\alpha=\beta$.

Step 10 (the constant). By Step 8, $\sum_j\fro{z_{1,j}}=\re\tr(c_1I_n)=c_1\card n$ and
$\sum_j\fro{z_{2,j}}=c_2\card p$. By Step 9,
$\fro{z_{1,j}}=\re\tr(z_{1,j}^*z_{1,j})=\re\tr(z_{2,j}^*z_{2,j})=\fro{z_{2,j}}$ for every $j$, so
$c_1\card n=c_2\card p$ and, as $\card n=\card p>0$, $c_1=c_2$. Finally
$0<\kappa\le\Psi(z)=2c_1\card p$ by Step 5, so $c=c_1>0$.
\end{proof}

\subsection{A normalised balanced extension}

Applied to the square extension of \cref{lem:square-extension} with its source projections, the
balanced point of \cref{prop:balanced-point}, rescaled, gives the factors of the proof of
\cref{thm:incoherent}.

\begin{proposition}\label{prop:balanced-extension}
Let $\Lambda$, $\sigma$, $\alpha$, $\tau$, $\beta$ be finite types with $\sigma$ nonempty,
$J=\Lambda\sqcup(\alpha\times\tau)\sqcup(\beta\times\sigma)$, $M_i\in\C^{\tau\times\sigma}$ ($i\in\Lambda$) and
$\nu\in\N$ with $\nu+\dim U\le\card\sigma+\dim\sum_iM_i(U)$ for every $U\le\C^\sigma$,
$\card\alpha+\nu=\card\tau$ and $\card\beta+\nu=\card\sigma$. Then there are
$X\colon J\to\C^{(\tau\sqcup\beta)\times(\sigma\sqcup\alpha)}$ and
$Y\colon J\to\C^{(\sigma\sqcup\alpha)\times(\sigma\sqcup\alpha)}$ such that
\begin{enumerate}[label=(\alph*)]
\item $\sum_jX_jX_j^*=I$;
\item $\sum_jY_jY_j^*=I$;
\item $X_j^*X_j=Y_j^*Y_j$ for every $j\in J$;
\item $\rk\bigl(\sum_{i\in\Lambda}x_iX_iY_i^*\bigr)\le\rk\bigl(\sum_{i\in\Lambda}x_iM_i\bigr)$ for every
$x\colon\Lambda\to\C$;
\item $\sum_{i\in\Lambda}\fro{X_i}=\nu$.
\end{enumerate}
\end{proposition}

Taking traces, the balance conditions (a) to (c) give the total mass
$\sum_{j\in J}\fro{X_j}=\card\tau+\card\beta=\card\sigma+\card\alpha$; the mass on $\Lambda$ comes from the
shape of the padding. On the orbit, the second factors of the indices in $\alpha\times\tau$ factor through
the block $\alpha$ of the source, those of the indices in $\Lambda$ and $\beta\times\sigma$ through the block
$\sigma$, and the first factors of the indices in $\beta\times\sigma$, and of those in $\Lambda$ and
$\alpha\times\tau$, through the blocks $\beta$ and $\tau$ of the target. So each of the four corresponding
partial Gram sums has rank at most the size of one block, and since rank bounds are closed conditions, the
same holds at the balanced point. Each of these four Gram sums is a part of the identity, so the mass it
carries is at most the size of its block. These four marginal constraints and the two expressions of the
total mass have a single solution, and it puts the mass $\card\sigma-\card\beta=\nu$ on $\Lambda$.

\begin{proof}
Let $\widetilde M$ and $Q$ be the square extension and its source projections, and
$O=O(\widetilde M,Q)$. Then
$\card(\sigma\sqcup\alpha)=\card\sigma+\card\alpha=\card\beta+\nu+\card\alpha=\card(\tau\sqcup\beta)$, the
type $\sigma\sqcup\alpha$ is nonempty, and by \cref{lem:square-extension}(a),(b)
$\dim U\le\dim\sum_j(\widetilde M_jQ_j^*)(U)=\dim\sum_j\widetilde M_j(U)$ for every
$U\le\C^{\sigma\sqcup\alpha}$. \Cref{prop:balanced-point} with $P=\widetilde M$ gives $z\in\overline O$ and
$c>0$ with $\sum_jz_{1,j}z_{1,j}^*=cI$, $\sum_jz_{2,j}z_{2,j}^*=cI$ and
$z_{1,j}^*z_{1,j}=z_{2,j}^*z_{2,j}$. Put $r=1/\sqrt c$, $X_j=rz_{1,j}$ and $Y_j=rz_{2,j}$. As $r$ is
real, $(rA)(rB)^*=r^2AB^*$ and $(rA)^*(rA)=r^2A^*A$, which gives (a), (b) and (c).

Rank bounds on the orbit. Write $\mathrm{inl}$, $\mathrm{inr}$ for $\mathrm{inl}_{\sigma,\alpha}$,
$\mathrm{inr}_{\sigma,\alpha}$, and let $\zeta=(L,R,T)\cdot(\widetilde M,Q)\in O$. Since $T_jT_j^{-1}=I$ and
by \cref{lem:square-extension}(a),
$\zeta_{1,j}\zeta_{2,j}^*=L\widetilde M_jT_jT_j^{-1}Q_j^*R^*=L\widetilde M_jR^*$, so for $c\colon\Lambda\to\C$
\[
\sum_ic_i\zeta_{1,i}\zeta_{2,i}^*=L\,\mathrm{inl}_{\tau,\beta}\Bigl(\sum_ic_iM_i\Bigr)\mathrm{inl}^*R^*,
\]
whose rank is at most $\rk(\sum_ic_iM_i)$. Next, $\zeta_{2,j}=RQ_jT_j^{-*}$, so
$\zeta_{2,j}=(R\,\mathrm{inr})(\mathrm{inr}^*T_j^{-*})$ for $j\in\alpha\times\tau$ and
$\zeta_{2,j}=(R\,\mathrm{inl})(\mathrm{inl}^*T_j^{-*})$ for $j\in\Lambda$ and $j\in\beta\times\sigma$; the factors
$R\,\mathrm{inr}$ and $R\,\mathrm{inl}$ have $\card\alpha$ and $\card\sigma$ columns. Further
$\zeta_{1,j}=L\widetilde M_jT_j$, so
$\zeta_{1,(b,s)}=(L\,\mathrm{inr}_{\tau,\beta})(E_{bs}\mathrm{inl}^*T_{(b,s)})$, with a factor of
$\card\beta$ columns, while $\zeta_{1,i}=(L\,\mathrm{inl}_{\tau,\beta})(M_i\,\mathrm{inl}^*T_i)$ and
$\zeta_{1,(a,t)}=(L\,\mathrm{inl}_{\tau,\beta})(E_{ta}\mathrm{inr}^*T_{(a,t)})$, with a common factor of
$\card\tau$ columns. If $F_j=GH_j$ for every $j$ in a finite family and $G$ has $w$ columns, then
$\sum_jF_jF_j^*=G\sum_jH_jF_j^*$ has rank at most $w$. Hence
\begin{align*}
\rk\Bigl(\sum_{\alpha\times\tau}\zeta_{2,j}\zeta_{2,j}^*\Bigr)&\le\card\alpha, &
\rk\Bigl(\sum_{\Lambda}\zeta_{2,j}\zeta_{2,j}^*+\sum_{\beta\times\sigma}\zeta_{2,j}\zeta_{2,j}^*\Bigr)&\le\card\sigma,\\
\rk\Bigl(\sum_{\beta\times\sigma}\zeta_{1,j}\zeta_{1,j}^*\Bigr)&\le\card\beta, &
\rk\Bigl(\sum_\Lambda \zeta_{1,j}\zeta_{1,j}^*+\sum_{\alpha\times\tau}\zeta_{1,j}\zeta_{1,j}^*\Bigr)&\le\card\tau.
\end{align*}

Passage to the closure. The combination $\sum_ic_i\zeta_{1,i}\zeta_{2,i}^*$ and the four Gram sums are
continuous functions of $\zeta$, being built from coordinate projections by products, conjugate
transposes, scalar multiples and finite sums. A rank bound for a continuous matrix-valued function on
$O$ holds on $\overline O$ (see the beginning of this section), so all five bounds hold at $z$. Since
$\rk(r^2B)\le\rk B$ and $\sum_ix_iX_iY_i^*=r^2\sum_ix_iz_{1,i}z_{2,i}^*$, this gives (d), and the four
Gram sums of $X$ and $Y$, which are $r^2$ times those of $z_1$ and $z_2$, satisfy the four bounds above.

Mass recovery. By (c), $\fro{Y_j}=\re\tr(Y_j^*Y_j)=\re\tr(X_j^*X_j)=\fro{X_j}$. Let $a_\Lambda$, $a_A$,
$a_B$ be the sums of $\fro{X_j}$ over $j\in\Lambda$, $j\in\alpha\times\tau$ and $j\in\beta\times\sigma$.
Split the sums (a) and (b) over the three parts of $J$. For each of the four Gram sums $G$ of $X$ or $Y$
above, $G$ is Hermitian, the sum $G'$ of the remaining terms of (a) or (b) satisfies
$\re\langle v,G'v\rangle=\sum\fro{Z^*v}\ge0$ (the sum over its terms $ZZ^*$), and $G+G'=I$. So
$\re\tr G\le\rk G$, and as $\re\tr\sum_jZ_jZ_j^*=\sum_j\fro{Z_j}$ and $\fro{Y_j}=\fro{X_j}$,
\[
a_A\le\card\alpha,\qquad a_\Lambda+a_B\le\card\sigma,\qquad a_B\le\card\beta,\qquad a_\Lambda+a_A\le\card\tau.
\]
Taking the real part of the trace of (a) and of (b),
\[
a_\Lambda+a_A+a_B=\card\tau+\card\beta,\qquad a_\Lambda+a_A+a_B=\card\sigma+\card\alpha.
\]
The second identity and the first two inequalities force $a_A=\card\alpha$ and
$a_\Lambda+a_B=\card\sigma$; the first identity and the last two inequalities force $a_B=\card\beta$. Hence
$a_\Lambda=\card\sigma-\card\beta=\nu$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:incoherent}}{the theorem}}\label{sec:incoherent-proof}

\begin{proof}[Proof of \cref{thm:incoherent}]
Let $k$, $l$, $m$, $M$, $(\Omega,P)$, $d$, $\eta$ and $\mu$ be as in the theorem, $\nu=\nu(M)$ the
noncommutative rank of the maps $v\mapsto M_iv$ from $\C^k$ to $\C^l$, and $S=\sum_i\rk M_i$. The
function $\omega\mapsto\rk(\sum_id_i(\omega)M_i)$ is measurable (see the beginning of this section)
and takes values between $0$ and $k$, so $E=\int\rk(\sum_id_i(\omega)M_i)\,dP(\omega)$ is defined and
nonnegative; also $\mu\nu\ge0$.

If $1-\eta<0$, or $S=0$, or $\nu=0$, then $(1-\eta)\nu^2/S\le0$ (in the second case by the convention
$x/0=0$), so the left side is at most $0\le E$.

Assume now $1-\eta\ge0$, $S>0$ and $\nu\ge1$. By the definition of $\nu$ (\cref{def:ncrank}),
$\nu\le(k-\dim U)+\dim\sum_iM_i(U)$ for every $U\le\C^k$; at $U=0$ this gives $\nu\le k$, and since
$\dim U\le k$ it gives $\nu+\dim U\le k+\dim\sum_iM_i(U)$ for every $U$. Moreover
$\nu(M)\le\dim\sum_i\range M_i\le l$ (\cref{sec:ncrank}). Since $k\ge\nu\ge1$, the type $\nset k$ is
nonempty. Apply \cref{prop:balanced-extension} with $\Lambda=\nset m$, $\sigma=\nset k$,
$\tau=\nset l$, $\alpha=\nset{l-\nu}$ and $\beta=\nset{k-\nu}$, so that $\card\alpha+\nu=l$ and
$\card\beta+\nu=k$. It gives $X$, $Y$ with properties (a) to (e) there. Put $A_i=X_iY_i^*$ for
$i\in\nset m$.

Pointwise bound. Let $x\colon\nset m\to\C$ with $\abs{x_i}\le1$ for every $i$, and extend it by $0$ to a
function $c$ on $J$. By \cref{lem:balanced}(a),
$\fro{\sum_ix_iA_i}=\fro{\sum_jc_jX_jY_j^*}\le\rk(\sum_ix_iA_i)$, and by
\cref{prop:balanced-extension}(d) this is at most $\rk(\sum_ix_iM_i)$.

Expectation. Put $t_{ij}=\tr(A_iA_j^*)$. Since $\fro B=\tr(BB^*)$ for every matrix $B$,
$\fro{\sum_ix_iA_i}=\sum_{i,j}\re(x_i\overline{x_j}t_{ij})$ for every $x\in\C^m$, and the pointwise
bound at $x_i=d_i(\omega)$ gives, for every $\omega$,
\[
\sum_{i,j}\re\bigl(d_i(\omega)\overline{d_j(\omega)}\,t_{ij}\bigr)\le\rk\Bigl(\sum_id_i(\omega)M_i\Bigr).
\]
Each function $\omega\mapsto d_i(\omega)\overline{d_j(\omega)}\,t_{ij}$ is measurable and bounded by
$\abs{t_{ij}}$, hence integrable on the probability space, and the integral commutes with the real
part. Integrating, with $w_{ij}=\int d_i\overline{d_j}\,dP$,
$\sum_{i,j}\re(w_{ij}t_{ij})\le E$. For $i=j$, $w_{ii}=\int\abs{d_i}^2\,dP\ge1-\eta$ and
$t_{ii}=\fro{A_i}\ge0$, so the term is at least
$(1-\eta)\fro{A_i}\ge(1-\eta)\fro{A_i}-\mu\abs{t_{ii}}$. For $i\ne j$,
$\re(w_{ij}t_{ij})\ge-\abs{w_{ij}}\abs{t_{ij}}\ge-\mu\abs{t_{ij}}$. Summing,
\[
(1-\eta)\sum_i\fro{A_i}-\mu\sum_i\sum_{i'}\abs{\tr(A_iA_{i'}^*)}\le E,
\]
where the double sum includes the terms with $i=i'$.

Cross terms. By \cref{lem:balanced}(b) and \cref{prop:balanced-extension}(e),
$\sum_i\sum_{i'}\abs{\tr(A_iA_{i'}^*)}\le\sum_i\fro{X_i}=\nu$.

Diagonal terms. By \cref{prop:balanced-extension}(d) with $x$ the indicator of $i$,
$\rk A_i\le\rk M_i$ for every $i$. By \cref{lem:balanced}(c) and \cref{prop:balanced-extension}(e),
\[
\nu^2=\Bigl(\sum_i\fro{X_i}\Bigr)^2\le\Bigl(\sum_i\rk A_i\Bigr)\Bigl(\sum_i\fro{A_i}\Bigr)
\le S\sum_i\fro{A_i},
\]
using $\sum_i\fro{A_i}\ge0$. As $S>0$ and $1-\eta\ge0$, this gives
$(1-\eta)\nu^2/S\le(1-\eta)\sum_i\fro{A_i}$.

Combining, with $\mu\ge0$,
\[
(1-\eta)\frac{\nu^2}{S}-\mu\nu\le(1-\eta)\sum_i\fro{A_i}-\mu\sum_i\sum_{i'}\abs{\tr(A_iA_{i'}^*)}\le E.
\qedhere
\]
\end{proof}

Leaving out the terms $i=i'$ of the double sum in the step ``Expectation'' improves the bound.

\begin{proposition}\label{prop:incoherent-refined}
Under the hypotheses of \cref{thm:incoherent}, with $x/0=0$,
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\frac{(1-\eta+\mu)\nu^2}S-\mu\nu\le\E\rk\Bigl(\sum_{i\in\nset m}d_iM_i\Bigr)$;
\item $\displaystyle\frac{(1-\eta)\nu^2}S-\Bigl(1-\frac1m\Bigr)\mu\nu\le\E\rk\Bigl(\sum_{i\in\nset m}d_iM_i\Bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $E$ be the right side. If $S=0$ the left side is $-\mu\nu\le0\le E$, if $1-\eta+\mu<0$ it is at most
$0$, and if $\nu=0$ it is $0$. Otherwise take $A_i$ as in the proof of \cref{thm:incoherent}. The step
``Expectation'' there, with the terms $i=j$ bounded below by $(1-\eta)\fro{A_i}$ only, gives
$(1-\eta)\sum_i\fro{A_i}-\mu\sum_{i\ne i'}\abs{\tr(A_iA_{i'}^*)}\le E$. Since $\tr(A_iA_i^*)=\fro{A_i}\ge0$, the step
``Cross terms'' gives $\sum_{i\ne i'}\abs{\tr(A_iA_{i'}^*)}\le\nu-\sum_i\fro{A_i}$, so
$(1-\eta+\mu)\sum_i\fro{A_i}-\mu\nu\le E$, and the step ``Diagonal terms'' with $1-\eta+\mu\ge0$ gives (a).

(b) Each $\rk M_i$ is at most $\nu$: for every $U$, $(k-\dim U)+\dim\sum_jM_j(U)\ge(k-\dim U)+\dim M_i(U)
\ge k-\dim\ker M_i$. So $S\le m\nu$. If $S=0$, every $M_i$ is $0$, $\nu=0$ and the left side is $0$. If $S>0$, then
$\nu^2/S\ge\nu/m$, and (a) gives
$E\ge(1-\eta)\nu^2/S+\mu(\nu^2/S-\nu)\ge(1-\eta)\nu^2/S-(1-1/m)\mu\nu$.
\end{proof}

The coefficient $1-1/m$ of part~(b) is optimal, and part~(a) is an equality on the rows of the Fourier matrix.
For $m\ge2$ let $\zeta=\exp(2\pi\mathrm i/m)$, $\Omega_m=\nset m\sqcup\{*\}$ and $d_i(k)=\zeta^{ki}$, $d_i(*)=0$ for
$i,k\in\nset m$; for $a,\mu\in\R$ let $P_{a,\mu}=\sum_{\omega\in\Omega_m}w(\omega)\delta_\omega$ with
$w(0)=(a-(m-1)\mu)/m$, $w(k)=(a+\mu)/m$ for $k\ne0$ and $w(*)=1-a$.

\begin{proposition}\label{prop:fourier-rows}
Let $m\ge2$.
\begin{enumerate}[label=(\alph*)]
\item Let $r\in\N$, $a,\mu\in\R$ with $0\le a\le1$, $\mu\ge0$ and $(m-1)\mu\le a$, and $M_i=I_r$ for
  $i\in\nset m$. Then $P_{a,\mu}$ is a probability measure, every $d_i$ is measurable with $\abs{d_i}\le1$,
  $\E\abs{d_i}^2\ge1-(1-a)$ for every $i$, $\abs{\E d_i\overline{d_j}}\le\mu$ for $i\ne j$, and
  \[
  \E\rk\Bigl(\sum_id_iM_i\Bigr)=\frac{(a-(m-1)\mu)r}m=\frac{(1-(1-a)+\mu)\nu(M)^2}{S}-\mu\nu(M),
  \]
  where $S=\sum_i\rk M_i$ and $x/0=0$.
\item For every real $c<1-1/m$ there are a probability measure $P$ on $\Omega_m$, $d\colon\nset m\to(\Omega_m\to\C)$
  and $\eta,\mu\in\R$ that satisfy the hypotheses of \cref{thm:incoherent} for $M_i=I_1$ ($i\in\nset m$) and
  $\E\rk\bigl(\sum_id_iM_i\bigr)<(1-\eta)\nu(M)^2/S-c\mu\nu(M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The weights are nonnegative by the hypotheses and sum to $1$, and $\abs{\zeta}=1$. Since $\abs{d_i(k)}=1$,
$\E\abs{d_i}^2=\sum_kw(k)=a$. For $i\ne j$, $\zeta^{i-j}\ne1$ is an $m$-th root of unity, so
$\sum_k\zeta^{k(i-j)}=0$, and $w(k)=(a+\mu)/m-\mu\ind{k=0}$ gives $\E d_i\overline{d_j}=-\mu$. The matrix
$\sum_id_i(\omega)I_r$ is $mI_r$ at $\omega=0$ and $0$ at the other points, so the expectation of its rank is
$w(0)r$. Finally $\nu(M)=r$ and $S=mr$, so the right side is $(a+\mu)r/m-\mu r=w(0)r$ (both sides are $0$ if
$r=0$).

(b) Take (a) with $r=1$, $a=1$, $\mu=1/m$ and $\eta=0$. Then $\E\rk=1/m^2$, while $\nu=1$ and $S=m$ give the right
side $(1-c)/m$, which is larger than $1/m^2$ since $c<1-1/m$.
\end{proof}

\subsection{Random signs and phases}

Independent signs and independent uniform phases have $\eta=\mu=0$, which gives the following.

\begin{corollary}\label{cor:random-signs}
Let $k,l,m\in\N$, $M=(M_i)_{i\in\nset m}$ with $M_i\in\C^{l\times k}$, $\nu=\nu(M)$ and $S=\sum_i\rk M_i$.
\begin{enumerate}[label=(\alph*)]
\item There is $\varepsilon\colon\nset m\to\C$ with $\varepsilon_i\in\{1,-1\}$ for every $i$ and
  $\nu^2/S\le\rk\sum_i\varepsilon_iM_i$.
\item Let $T>0$, let $\theta=(\theta_i)_{i\in\nset m}$ be distributed on $(\R/T\Z)^m$ according to the
  product of the Haar probability measures, and let $e(x)=\exp(2\pi\mathrm ix/T)$. Then
  $\nu^2/S\le\E_\theta\rk\sum_ie(\theta_i)M_i$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $\Omega=\{\mathrm{true},\mathrm{false}\}^m$ with the uniform probability measure and
$d_i(\omega)=1$ if $\omega_i=\mathrm{true}$, $d_i(\omega)=-1$ otherwise. Then $\abs{d_i}=1$, so
$\E\abs{d_i}^2=1$. For $i\ne j$ the involution of $\Omega$ that changes the coordinate $i$ changes the sign
of $d_i\overline{d_j}$, so $\sum_\omega d_i(\omega)\overline{d_j(\omega)}=0$. \Cref{thm:incoherent} with
$\eta=\mu=0$ gives $\nu^2/S\le\E\rk\sum_id_iM_i$, and on a finite probability space a function is at
least its mean at a point where it attains its maximum; at such a point $\omega$ put
$\varepsilon_i=d_i(\omega)$.

(b) Put $d_i(\theta)=e(\theta_i)$, which is continuous and has $\abs{d_i}=1$. For $i\ne j$ the function
$d_i\overline{d_j}$ is the product over $n\in\nset m$ of functions of $\theta_n$, namely $e$ for $n=i$,
$\overline e$ for $n=j$ and $1$ otherwise; the integral of such a product against the product measure is
the product of the integrals, and the factor for $n=i$ is the integral of $e$ against the Haar
probability measure, the Fourier coefficient of index $-1$ of the constant $1$, which is $0$. So
$\E d_i\overline{d_j}=0$, and \cref{thm:incoherent} with $\eta=\mu=0$ is the claim.
\end{proof}

\section{Remaining questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Let $F$ be a finite field of odd order $q$. Is the infimum of $2\rk\Tc{\hs cAB}/(q^3b)$ over all
$b\ge1$, all constant $c\colon\nset b\to F\setminus\{0\}$ and all $A,B\colon F\to\C^{b\times b}$ equal
to $1$?
\item For a finite field $F$ of odd order $q$, what is the minimum of $2\rk\Tc{\hs cAB}/q^3$ over all
$c\colon\nset1\to F\setminus\{0\}$ and all $A,B\colon F\to\C^{1\times1}$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of batch \texttt{B0120} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0041/lean} of \cite{li2026math}.
The main theorems of \cref{sec:intro} are restated in the Lake project from the corresponding
theorems of the batch; the statements whose rows name a file of the Lake project are proved there
from declarations of the batch and of Mathlib; the other numbered statements are definitions and
declarations of the batch, or conjunctions of the declarations in their rows.

A path such as \texttt{B0120/Statements/Main.lean} denotes the file
\path{batches/B0120/B0120/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0120}, and the names in it are relative to the namespace \texttt{B0120}. A path such as
\texttt{P0041/Theorems.lean} denotes the file \path{papers/P0041/lean/P0041/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0041}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:characters}] \path{Statements.RankUncertaintyCharacters}, \path{Statements.RankUncertaintyCharactersBound}, \path{Statements.RankUncertaintyCharactersSharp}, \path{rankUncertaintyCharactersBound}, \path{rankUncertaintyCharactersSharp}, \path{rankUncertaintyCharacters}, \path{R0287}, \path{thm_characters}, in \path{B0120/Statements/Main.lean}, \path{B0120/CharacterBound.lean}, \path{B0120/CharacterSharpness.lean}, \path{B0120/Verify.lean}, \path{P0041/Theorems.lean}
\item[\cref{thm:incoherent}] \path{Statements.RankUncertaintyIncoherent}, \path{rankUncertaintyIncoherent}, \path{R0286}, \path{thm_incoherent}, in \path{B0120/Statements/Main.lean}, \path{B0120/Incoherent/RankBound.lean}, \path{B0120/Verify.lean}, \path{P0041/Theorems.lean}
\item[\cref{thm:orbit}] \path{Statements.OrbitIntersection}, \path{Statements.OrbitIntersectionBound}, \path{Statements.OrbitIntersectionDisjoint}, \path{Statements.OrbitIntersectionSemistable}, \path{orbitIntersectionBound}, \path{orbitIntersectionDisjoint}, \path{orbitIntersectionSemistable}, \path{orbitIntersection}, \path{R0289}, \path{thm_orbit}, in \path{B0120/Statements/Main.lean}, \path{B0120/OrbitIntersection.lean}, \path{B0120/Verify.lean}, \path{P0041/Theorems.lean}
\item[\cref{thm:gauss}] \path{Statements.GaussCirculantRankBound}, \path{gaussCirculantRankBound}, \path{R0288}, \path{thm_gauss}, in \path{B0120/Statements/Main.lean}, \path{B0120/GaussCirculant/RankBound.lean}, \path{B0120/Verify.lean}, \path{P0041/Theorems.lean}
\item[\cref{thm:diagonal}] \path{Statements.HeisenbergDiagonalShiftRank}, \path{Statements.HeisenbergDiagonalShift}, \path{Statements.HeisenbergDiagonalShiftSharp}, \path{heisenbergDiagonalShift}, \path{heisenbergDiagonalShiftSharp}, \path{heisenbergDiagonalShiftRank}, \path{R0290}, \path{thm_diagonal}, in \path{B0120/Statements/Main.lean}, \path{B0120/Heisenberg/DiagonalShift.lean}, \path{B0120/Heisenberg/DiagonalShiftSharpness.lean}, \path{B0120/Verify.lean}, \path{P0041/Theorems.lean}
\item[\cref{def:ncrank}] \path{ncRank}, in \path{B0120/Statements/Main.lean}
\item[\cref{prop:skew-three}] \path{skew3}, \path{skew3_mulVec}, \path{two_le_finrank_of_pair}, \path{two_le_finrank_skew3}, \path{skew3_ncRank}, \path{skew3_rank_le}, \path{skew3_ncRank_gt_rank}, in \path{P0041/Skew.lean}
\item[\cref{lem:restrict-quotient}] \path{finrank_range_sum_le}, \path{finrank_range_restrict_add_mapQ_le}, \path{mem_iSup_map}, \path{restrict_sum}, \path{mapQ_sum}, in \path{B0120/NoncommutativeRank.lean}
\item[\cref{prop:split}] \path{ncRank_restrict}, \path{ncRank_mapQ}, \path{mem_iSup_map}, in \path{B0120/NoncommutativeRank.lean}
\item[\cref{prop:one-slope}] \path{sum_finrank_inf_le}, \path{finite_image_of_eq}, \path{exists_largest_maximiser}, \path{finrank_inf_add_finrank_inf_le}, in \path{B0120/OrbitIntersection.lean}, \path{B0120/Lattice/Maximiser.lean}
\item[\cref{prop:layered}] \path{sum_finrank_inf_le_layers}, \path{finrank_inf_sub_le_layer}, \path{finrank_layer_eq}, \path{sum_finrank_inf_le}, in \path{B0120/Lattice/GroupAverage.lean}, \path{B0120/OrbitIntersection.lean}
\item[\cref{prop:slope-filtration}] \path{orbit_bound}, \path{orbit_bound_top}, \path{sum_finrank_inf_le}, \path{finite_image_of_eq}, \path{finrank_sup_inf_of_le}, in \path{B0120/OrbitIntersection.lean}, \path{B0120/Lattice/Maximiser.lean}
\item[\cref{cor:irreducible}] \path{cor_irreducible}, \path{R0289}, in \path{P0041/Orbit.lean}, \path{B0120/Verify.lean}
\item[\cref{def:block-model}] \path{productMap}, \path{sumMap}, \path{diagonalRepresentation}, in \path{B0120/Characters.lean}
\item[\cref{prop:coefficient-spaces}] \path{exists_dual_coefficients}, \path{diagonalRepresentation_apply}, \path{sumMap_single}, \path{sumMap_comp}, \path{single_mem_of_invariant}, \path{finrank_blocks}, \path{invariant_bound}, \path{finrank_range_combination}, \path{sum_finrank_range_eq}, \path{sum_finrank_inf_le_mul}, \path{ncRank_le_finrank_range}, \path{finrank_map_representation}, in \path{B0120/Characters.lean}, \path{B0120/CharacterBound.lean}, \path{B0120/OrbitIntersection.lean}
\item[\cref{lem:source-full}] \path{character_bound_of_ncRank_eq}, \path{character_bound_of_target}, \path{sum_finrank_map_inf_comm}, in \path{B0120/CharacterBound.lean}
\item[\cref{lem:gluing}] \path{sq_add_le_mul}, in \path{B0120/CharacterBound.lean}
\item[\cref{cor:additive-convolution}] \path{cor_additive}, \path{translationOperator_apply}, \path{finrank_range_translationOperator}, \path{mulShiftChar}, \path{mulShiftChar_injective}, \path{rankUncertaintyCharactersBound}, in \path{P0041/Cyclic.lean}, \path{B0120/Heisenberg/Fourier.lean}, \path{B0120/GaussCirculant/TwistIntersection.lean}, \path{B0120/CharacterBound.lean}
\item[\cref{def:family-degree}] \path{familyDegree}, in \path{B0120/Lattice/HarderNarasimhan.lean}
\item[\cref{def:filtration}] \path{IsFiltration}, \path{IsHarderNarasimhanFiltration}, in \path{B0120/Lattice/HarderNarasimhan.lean}
\item[\cref{def:pairing}] \path{chainPairing}, \path{chainNormSq}, in \path{B0120/Lattice/HarderNarasimhan.lean}
\item[\cref{lem:hn-exist}] \path{familyDegree_bot}, \path{familyDegree_range_finite}, \path{familyDegree_mono}, \path{exists_harderNarasimhan_from}, \path{exists_harderNarasimhanFiltration}, \path{familyDegree_add_le}, \path{finrank_inf_add_finrank_inf_le}, in \path{B0120/Lattice/HarderNarasimhan.lean}, \path{B0120/GaussCirculant/Gauss.lean}, \path{B0120/Lattice/Maximiser.lean}
\item[\cref{lem:pairing}] \path{sum_range_mul_sub_eq}, \path{IsHarderNarasimhanFiltration.average_pairing}, \path{IsHarderNarasimhanFiltration.pairing_top}, \path{IsFiltration.pairing_eq}, \path{IsFiltration.average_pairing_eq}, \path{IsHarderNarasimhanFiltration.familyDegree_le}, \path{sq_sum_pairing_le}, \path{chainNormSq_nonneg}, \path{finrank_inf_le_sub}, \path{finrank_sup_inf_add}, \path{finrank_inf_add_finrank_inf_le_of_le}, in \path{B0120/Lattice/HarderNarasimhan.lean}
\item[\cref{prop:pairing-ineq}] \path{four_mul_le_of_semistable}, \path{two_mul_le_add_of_sq_le}, in \path{B0120/Lattice/HarderNarasimhan.lean}
\item[\cref{def:character-rep}] \path{characterRepresentation}, in \path{B0120/GaussCirculant/OrbitAverage.lean}
\item[\cref{def:twist}] \path{mulShiftChar}, \path{mulShiftUnitChar}, \path{twistMap}, \path{scaling}, in \path{B0120/GaussCirculant/TwistIntersection.lean}
\item[\cref{def:block-map}] \path{blockMap}, \path{characterMatrix}, in \path{B0120/GaussCirculant/BlockMap.lean}, \path{B0120/GaussCirculant/Gauss.lean}
\item[\cref{prop:orbit-pairing}] \path{sum_finrank_orbit_le_pairing}, \path{finrank_twist_inf_le_chainPairing}, \path{finite_image_of_eq}, \path{exists_largest_maximiser}, \path{finrank_inf_add_finrank_inf_le}, in \path{B0120/GaussCirculant/OrbitAverage.lean}, \path{B0120/GaussCirculant/TwistIntersection.lean}, \path{B0120/Lattice/Maximiser.lean}
\item[\cref{prop:weighted-gauss}] \path{gaussCirculant_le_weighted}, \path{exists_largest_maximiser}, \path{ncRank_le}, in \path{B0120/GaussCirculant/Gauss.lean}, \path{B0120/Lattice/Maximiser.lean}, \path{B0120/NoncommutativeRank.lean}
\item[\cref{cor:scalar-gauss}] \path{cor_gauss_scalar}, \path{finrank_range_smul_id_fin_one}, \path{one_le_ncRank_smul_id}, \path{sum_ite_eq_card_filter}, \path{cor_gauss_scalar_nat}, \path{cor_gauss_scalar_eq}, \path{natCast_card_ne_zero_of_addChar}, \path{gaussSum_ne_zero}, \path{gaussCirculantRankBound}, in \path{P0041/Characters.lean}, \path{B0120/GaussCirculant/RankBound.lean}
\item[\cref{cor:gauss-complex}] \path{cor_gauss_complex}, \path{ncRank_comp_equiv}, \path{norm_sq_gaussSum}, \path{norm_gaussSum_le}, \path{sum_mulChar_mul_star}, \path{sum_norm_sq_gaussSum}, \path{sum_gaussSum_mul_star_eq_zero}, \path{ncRank_eq_zero_of_rank_eq_zero}, \path{isProbabilityMeasure_uniform}, \path{integral_uniform}, \path{R0286}, in \path{P0041/GaussComplex.lean}, \path{P0041/Uniform.lean}, \path{B0120/Verify.lean}
\item[\cref{def:heisenberg}] \path{heisenbergMul}, \path{heisenbergInv}, \path{convolutionMatrix}, \path{heisenbergSum}, in \path{B0120/Statements/Main.lean}
\item[\cref{def:heisenberg-parts}] \path{centralPart}, \path{characterSum}, \path{centralCharacter}, \path{fiberOperator}, in \path{B0120/Heisenberg/Decomposition.lean}, \path{B0120/Heisenberg/RankFormula.lean}
\item[\cref{def:graphs}] \path{graphFamily}, \path{shiftedGraph}, in \path{B0120/Heisenberg/DiagonalShift.lean}
\item[\cref{thm:rank-formula}] \path{rank_convolutionMatrix_eq}, \path{fiberOperator_apply}, \path{centralCharacter_zero}, \path{blockOperator_zero}, \path{finrank_range_blockOperator_zero}, \path{affineEquiv}, \path{finrank_range_blockOperator_ne_zero}, \path{cor_rank_formula}, \path{matrixAction}, \path{matrixAction_apply}, \path{matrixAction_mul}, \path{matrixAction_one}, \path{matrixActionEquiv}, \path{finrank_range_equiv_comp}, \path{finrank_range_piMap}, \path{sum_addChar_mul}, \path{fourierMatrix}, \path{inverseFourierMatrix}, \path{fourierMatrix_mul_inverse}, \path{inverseFourierMatrix_mul}, \path{translationOperator}, \path{translationOperator_apply}, \path{fourier_translationOperator}, \path{finrank_range_translationOperator}, \path{convolutionOperator}, \path{convolutionOperator_apply}, \path{heisenbergMul_inv_mul}, \path{heisenbergMul_mul_inv}, \path{heisenbergLeftMul}, \path{sum_heisenbergSum_mulVec}, \path{convolutionOperator_apply_eq_sum}, \path{rank_convolutionMatrix}, \texttt{fourierMatrix\textsubscript{3}}, \texttt{inverseFourierMatrix\textsubscript{3}}, \texttt{fourierMatrix\textsubscript{3}\_mul\_inverse}, \texttt{inverseFourierMatrix\textsubscript{3}\_mul}, \texttt{matrixAction\_fourierMatrix\textsubscript{3}}, \path{fourierMatrix_sub}, \path{centralCharacter_eq_sum}, \path{fourierConvolutionOperator}, \path{fourierConvolutionOperator_apply}, \path{central_term}, \path{axis_term}, \path{second_axis_term}, \path{fourier_convolutionOperator}, \path{blockOperator}, \path{blockOperator_apply}, \path{blockLinearEquiv}, \path{fourierConvolutionOperator_eq}, \path{finrank_range_fourierConvolutionOperator}, in \path{B0120/Heisenberg/RankFormula.lean}, \path{P0041/Heisenberg.lean}, \path{B0120/Heisenberg/Operators.lean}, \path{B0120/Heisenberg/Fourier.lean}, \path{B0120/Heisenberg/Decomposition.lean}, \path{B0120/Heisenberg/BlockDecomposition.lean}
\item[\cref{thm:diagonal-field}] \path{diagonalShift_rank}, \path{sum_chainPairing_le}, \path{finrank_graphFamily}, \path{finrank_ker_zero}, \path{cor_diagonal_field}, \path{rank_add_finrank_ker}, \path{map_ker_sub_eq}, \path{finrank_range_prod_inf}, \path{finrank_range_prod}, in \path{B0120/Heisenberg/DiagonalShift.lean}, \path{P0041/Heisenberg.lean}, \path{B0120/Heisenberg/Eigenvalues.lean}, \path{B0120/Heisenberg/GraphSubspaces.lean}
\item[\cref{cor:half-any-characteristic}] \path{rank_map_ringHom}, \path{heisenbergSum_map}, \path{convolutionMatrix_heisenbergSum_map}, \path{cor_half_char}, in \path{P0041/FieldChange.lean}
\item[\cref{prop:antidiagonal}] \path{mem_of_invariant}, \path{two_mul_finrank_inf_le}, \path{map_shear_graph}, \path{two_mul_sum_finrank_inf_le}, \path{shearEquiv}, \path{shearEquiv_apply}, \path{centralRepresentation}, \path{centralRepresentation_apply}, \path{two_mul_finrank_le_of_split}, \path{finrank_map_of_injective}, in \path{B0120/Heisenberg/GraphSubspaces.lean}
\item[\cref{prop:fiber-kernels}] \path{matrixAction_prod}, \path{graphFamily}, \path{shiftedGraph}, \path{finrank_ker_fiberOperator_le}, \path{fourierMatrix_mul_inverse}, \path{inverseFourierMatrix_mul}, \path{translationOperator_apply}, \path{fourier_translationOperator}, \path{finrank_map_of_injective}, \path{mulShiftChar_injective}, \path{map_equiv_eq_of_le}, \path{pi_inf_pi}, \path{finrank_pi_univ}, \path{pi_invariant}, \path{sum_finrank_orbit_le_pairing}, \path{sum_finrank_map_inf_invariant}, in \path{B0120/Heisenberg/DiagonalShift.lean}, \path{B0120/Heisenberg/Fourier.lean}, \path{B0120/Heisenberg/GraphSubspaces.lean}, \path{B0120/GaussCirculant/TwistIntersection.lean}, \path{B0120/GaussCirculant/OrbitAverage.lean}, \path{B0120/OrbitIntersection.lean}
\item[\cref{lem:sign-character}] \path{exists_sign_character}, in \path{B0120/Heisenberg/CommonShift.lean}
\item[\cref{prop:central-kernels}] \path{heisenbergMul_inv_eq}, \path{eq_of_add_invariant}, \path{rank_eq_of_shift}, \path{heisenbergSum_scalarDifference_apply}, \path{scalarDifference_entry}, \path{scalar_difference_rank}, \path{rank_eq_of_pair}, \path{heisenbergSum_oppositePair_apply}, \path{oppositePair_entry}, \path{opposite_pair_rank}, in \path{P0041/Shift.lean}
\item[\cref{cor:half-optimal}] \path{half_optimal}, \path{opposite_pair_rank}, \path{thm_diagonal}, in \path{P0041/Shift.lean}, \path{P0041/Theorems.lean}
\item[\cref{lem:balanced}] \path{frobeniusSq_le_rank_of_sum_eq_one}, \path{sum_vectorNormSq_conjTranspose_mulVec}, \path{vectorNormSq_sum_mulVec_le}, \path{sum_frobeniusSq_conjTranspose_mul}, \path{rank_conjTranspose_mul_le_of_eq}, \path{sum_norm_trace_le}, \path{sum_sum_frobeniusSq_conjTranspose_mul_le}, \path{sq_sum_frobeniusSq_le}, \path{frobeniusSq_conjTranspose_mul_self_eq}, in \path{B0120/Incoherent/Frobenius.lean}, \path{B0120/Incoherent/TraceBounds.lean}
\item[\cref{lem:square-extension}] \path{inlMatrix}, \path{inrMatrix}, \path{squareExtension}, \path{sourceProjection}, \path{conjTranspose_inlMatrix_mul_inlMatrix}, \path{conjTranspose_inrMatrix_mul_inrMatrix}, \path{conjTranspose_inlMatrix_mul_inrMatrix}, \path{inlMatrix_mul_conjTranspose_add}, \path{inlMatrix_mulVec_add}, \path{injective_mulVec_inlMatrix}, \path{injective_mulVec_inrMatrix}, \path{finrank_range_inlMatrix}, \path{finrank_range_inrMatrix}, \path{single_one_mulVec}, \path{range_mulVecLin_le_of_forall}, \path{squareExtension_mul_conjTranspose}, \path{finrank_le_finrank_iSup_squareExtension}, in \path{B0120/Incoherent/Extension.lean}
\item[\cref{prop:balanced-point}] \path{exists_balanced_mem_closure}, \path{frobeniusSq_eq_re_trace}, \path{isHermitian_sum_mul_conjTranspose}, \path{re_trace_mul_sum_mul_conjTranspose}, \path{re_trace_sum_mul_conjTranspose}, \path{re_trace_smul_one}, \path{scalingAction}, \path{scalingOrbit}, \path{pairFrobeniusSq}, \path{scalingAction_scalingAction}, \path{mapsTo_scalingAction}, \path{continuous_scalingAction}, \path{continuous_frobeniusSq}, \path{continuous_pairFrobeniusSq}, \path{frobeniusSq_fst_le_pairFrobeniusSq}, \path{frobeniusSq_snd_le_pairFrobeniusSq}, \path{exists_isMinOn_closure_pairFrobeniusSq}, \path{frobeniusSq_mul_conjTranspose_le}, \path{exists_pos_le_pairFrobeniusSq}, \path{le_of_forall_add_le_mul_add_div}, \path{eq_of_forall_add_le_mul_add_div}, \path{conjTranspose_diagonal_ofReal}, \path{re_trace_diagonal_mul_mul_diagonal}, \path{norm_det_eq_one_of_conjTranspose_mul_self}, \path{exists_eq_smul_one_of_forall_norm_det}, \path{eq_of_forall_isUnit_det}, \path{norm_sq_le_frobeniusSq}, \path{isCompact_setOf_conjTranspose_mul_self_eq_one}, \path{linearIndependent_col_of_conjTranspose_mul_self_eq_one}, \path{frobeniusSq_mul_mul_eq}, \path{exists_equiv_sum_norm_sq_pos}, \path{exists_pos_le_sum_prod}, \path{exists_pos_le_sum_frobeniusSq}, \path{trace_conjTranspose_mul}, \path{re_dotProduct_mulVec_mul_conjTranspose}, in \path{B0120/Incoherent/Balanced.lean}, \path{B0120/Incoherent/Scaling.lean}, \path{B0120/Incoherent/Capacity.lean}, \path{B0120/Incoherent/Frobenius.lean}
\item[\cref{prop:balanced-extension}] \path{exists_balanced_extension}, \path{smul_mul_conjTranspose_smul}, \path{conjTranspose_smul_mul_smul}, \path{re_trace_le_rank_of_add_eq_one}, \path{re_dotProduct_sum_mulVec_nonneg}, \path{re_dotProduct_add_sum_mulVec_nonneg}, \path{continuous_sum_fst_mul_conjTranspose}, \path{continuous_sum_snd_mul_conjTranspose}, \path{continuous_add_sum_fst_mul_conjTranspose}, \path{continuous_add_sum_snd_mul_conjTranspose}, \path{continuous_sum_smul_mul_conjTranspose}, \path{mul_conjTranspose_scalingAction}, \path{rank_le_of_mem_closure}, \path{rank_sum_smul_le_of_mem_closure}, \path{rank_le_card_of_mem_closure}, \path{rank_smul_le}, \path{rank_sum_mul_conjTranspose_le}, \path{rank_add_sum_mul_conjTranspose_le}, \path{re_dotProduct_sum_mulVec}, \path{frobeniusSq_eq_re_trace}, \path{isHermitian_sum_mul_conjTranspose}, \path{re_trace_sum_mul_conjTranspose}, \path{re_trace_smul_one}, in \path{B0120/Incoherent/RankBound.lean}, \path{B0120/Incoherent/OrbitClosure.lean}, \path{B0120/Incoherent/TraceBounds.lean}, \path{B0120/Incoherent/Balanced.lean}
\item[\cref{prop:incoherent-refined}] \path{sum_ite_eq_sub}, \path{le_integral_rank_offdiag}, \path{rankUncertaintyIncoherent_sharp}, \path{incoherent_fixed_m}, \path{finrank_range_le_ncRank}, \path{ncRank_eq_zero_of_rank_eq_zero}, in \path{P0041/Incoherent.lean}, \path{P0041/Characters.lean}, \path{P0041/GaussComplex.lean}
\item[\cref{prop:fourier-rows}] \path{integral_weighted}, \path{isProbabilityMeasure_weighted}, \path{sum_fin_succ_ite}, \path{sum_pow_succ_eq_neg_one}, \path{measurableSingletonClass_fin_sum_unit}, \path{fourierWeight}, \path{fourierRow}, \path{fourierMeasure}, \path{rank_smul_one_matrix}, \path{fourierRows_eq}, \path{incoherent_fixed_m_sharp}, in \path{P0041/Fourier.lean}
\item[\cref{cor:random-signs}] \path{cor_signs}, \path{sum_sign_mul_star_eq_zero}, \path{cor_phases}, \path{integral_fourier_one}, \path{isProbabilityMeasure_uniform}, \path{integral_uniform}, \path{exists_le_of_le_integral}, \path{R0286}, in \path{P0041/Random.lean}, \path{P0041/Uniform.lean}, \path{B0120/Verify.lean}
\end{itemize}
\end{small}

\end{document}